\documentclass[11pt,twoside]{article}
\usepackage[a4paper,width=148mm,top=33mm,bottom=34mm,headheight=14pt,
            headsep=7mm,footskip=13mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=black,linkcolor=black,citecolor=black,urlcolor=black,filecolor=black,pdfborder={0 0 0},
 pdftitle={Uniform Decidability of First-Order and Group-Base Quantifier Alternation Hierarchies on Omega-Words},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Covering, separation and comparison trees for regular languages of infinite words},
 bookmarksnumbered=true,bookmarksopen=false}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\Gsol}{\mathbf{G}_{\mathrm{sol}}}
\newcommand{\Gnil}{\mathbf{G}_{\mathrm{nil}}}
\newcommand{\Gp}{\mathbf{G}_p}
\newcommand{\Gall}{\mathbf{G}}
\newcommand{\Ab}{\mathbf{Ab}}
\newcommand{\MOD}{\mathrm{MOD}}
\newcommand{\Ntest}{\mathcal N_{\mathcal G}}
\newcommand{\Triv}{\mathbf{1}}
\newcommand{\BS}{\mathcal B\Sigma}
\newcommand{\br}{\operatorname{Br}}
\newcommand{\rooted}{\operatorname{Root}}
\newcommand{\dem}{\operatorname{Dem}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\sects}[2]{Sections~\ref{#1}--\ref{#2}}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\itshape Quantifier alternation on omega-words\hfil\normalfont\small\thepage}%
  \def\@evenhead{\small\thepage\hfil\itshape Qian Peng and Peiwei Wu}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{\Large\bfseries Uniform Decidability of First-Order and\\[2pt]
 Group-Base Quantifier Alternation Hierarchies\\[2pt] on Omega-Words}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{abstract}
We study quantifier alternation in first-order logic on infinite words.
Given B\"uchi automata and $k\ge1$, we decide covering, separation and
membership for $\Sigma_k[<]$ and its Boolean closure. We allow group
predicates on prefixes provided one can decide whether every admissible
morphism maps some word of a given regular language to the identity.
This yields unconditional algorithms for length congruences, explicit
finite bases, finite abelian groups, finite $p$-groups uniformly in
$p$, finite nilpotent groups and all finite groups.

Our proof uses trees of comparisons between infinite words. All branches
leaving a vertex must share a source. We construct a common period by comparing
products at a lower level while retaining their factors at higher levels.
We compute finitely many positive tests preserving the realizability of
every finite labeled tree of comparisons and agreements in the compact space
of regular truth vectors. The result holds for levels $1$ and $k$ together
and allows successor with or without a first-position predicate. We also
compute minimum covers, the least sufficient modulus for length congruences
and the minimum number of positive inputs to a Boolean separator.

For the basis of all finite solvable groups, Boolean level-one membership
for binary safety languages is decidable if and only if one can compute
prosolvable closures of finitely generated subgroups of free groups. We
decide the obstruction over all abelian refinements of a fixed solvable
quotient. The unrestricted closure problem remains open.
\end{abstract}

\section{Introduction}\label{intro}

Over the alphabet $\{a,b\}$, the infinite word $x=(ab)^\infty$
contains infinitely many occurrences of $b$. Can a Boolean combination
of scattered subword tests distinguish it from \emph{all} infinite
words with only finitely many $b$'s? For any one such word, a
single test suffices. A sufficiently long sequence of $b$'s is a
scattered subword of $x$ alone. On the other hand, the word
\[
                   y_m=(ab)^m a^\infty
\]
contains every binary word of length at most $m$ as a scattered
subword, since we may read each letter in a fresh pair. Hence no
finite family of such tests separates the two languages.

Let $L$ be the language of all the competing streams. With positions ordered as
the natural numbers, one alternation suffices to define this language by
\[
               \exists z\,\forall t\, (t\le z\ \lor\ a(t)).
\]
The negation separates $\{x\}$ from $L$ in the Boolean closure at level two.
No existential-universal sentence separates in this direction. Indeed, if
such a sentence holds with witnesses in the first $m$ pairs of $x$, deleting
all subsequent $b$'s yields $y_m$. The embedding of the remaining positions
in $x$ preserves every atomic fact about the witnesses and any universal
tuple. Thus the sentence still holds with the same witnesses.

Parity of positions already changes what we can express. Numbering
positions from zero, we can ask with one variable whether some
$b$ has an even number of predecessors. This distinguishes
$(ba)^\infty$ from $(ab)^\infty$, although the two words have
exactly the same scattered subwords. They differ only by a shift
of one letter in a period of even length. We shall see why such
shifts matter when finite intervals carry group values.

\subsection{The decision problem}

Let $A$ be a finite alphabet. We denote by $A^\omega$ the set of infinite
words over this alphabet, also called streams, and by $\varepsilon$ the
empty finite word. Sentences of the positive fragment $\Sigma_k[<]$ have at
most $k$ alternating blocks of quantifiers, beginning with an existential
block. We allow empty blocks. The atomic predicates are equality, order
and unary letter tests. We denote the Boolean closure by $\BS_k[<]$. A
group predicate tests the value in a given finite group of the prefix
strictly preceding a variable. Over a fixed finite alphabet, cancellation
then allows us to test the product of the open interval between two named
positions. These predicates belong to the signature. They involve neither
set quantification nor counting assignments to a variable.

Let $\mathcal C$ be a family of languages and let
$K,L_1,\ldots,L_d\subseteq A^\omega$ be regular input languages. A
\emph{cover} is a finite list $C_1,\ldots,C_t\in\mathcal C$ such that
\[
       K\subseteq\bigcup_{h=1}^t C_h,\qquad
       \forall h\le t\ \exists i\le d\quad C_h\cap L_i=\varnothing .
\]
Both lists are indexed from one and either may be empty. If the class
contains the constants and is closed under finite union, taking the union
of the cover gives the usual separation problem for a single obstacle.
With $A^\omega\setminus K$ as obstacle we obtain membership.

With several obstacles, different members of a cover may avoid
different obstacles. For instance, the set of all binary streams
meets both $\{a^\infty\}$ and $\{b^\infty\}$. Yet the two tests for
the occurrence of $a$ and of $b$ cover this set, and each avoids one
obstacle. To rule out a cover, we need a single source that meets the
requirements imposed by \emph{all} the obstacles. The same difficulty
arises at internal vertices of a tree. In the following example each
arrow stands for inclusion of the sets of scattered subwords.
\[
\begin{array}{ccccc}
 &&c^\infty&&\\
 &&\downarrow&&\\
 &&\{(ca)^\infty,(cb)^\infty\}&&\\
 &\swarrow&&\searrow&\\
 (ca)^\infty&&&&(cb)^\infty
\end{array}
\]
Each path is feasible, but the two paths are incompatible. The left leaf
rules out the word containing $b$ at the middle vertex, whereas the right
leaf rules out the one containing $a$. Such a vertex arises naturally when
we cut an infinite word in a comparison. Its suffix is again an infinite
word and may have to serve as the common source of several comparisons.

\subsection{Bases and uniformity}

A \emph{group basis} $\mathcal G$ is a Boolean algebra of languages
over $A^*$ closed under left and right word quotients. Each member
must be recognized by a finite group. A \emph{coordinate} is a
morphism $\eta:A^*\to H$ into a finite group with all fibers in
$\mathcal G$. We take the image as codomain. A finite family of
coordinates thus yields a joint coordinate by taking the product
and restricting to the image. We assume only that one can decide
the following predicate on regular languages $V\subseteq A^*$.
\begin{equation}\label{eq:neutral}
 \Ntest(V)\quad\Longleftrightarrow\quad
 \forall\,\text{coordinates }\eta\ \ \exists v\in V\quad\eta(v)=1.
\end{equation}
The order of the quantifiers matters. For instance, the language of unary
words of odd length passes the test for all finite $3$-groups, since the
image of the letter has odd order. Yet no odd length is divisible by every
power of three. The witness may therefore depend on the coordinate.

On streams, we denote by $P_i=\Sigma_i(\mathcal G)$ the positive fragment
with these prefix predicates and by $B_i=\mathcal B\Sigma_i(\mathcal G)$
its Boolean closure. In Section~\ref{logic} we give an equivalent
definition in terms of marked products, together with the auxiliary
classes on finite words. The trivial basis $\Triv=\{\varnothing,A^*\}$
yields the ordinary first-order fragments. For $\MOD$, one may test
the length of a prefix modulo any positive integer. We also consider
$P_i,B_i$ with binary successor $S$, or with both $S$ and the unary
first-position predicate $\min$. We specify the signature in each case.

A labeling maps streams to a finite set $N$. Its fibers are given by
B\"uchi automata and we call any union of fibers a region. The comparison
$x\le_i y$ means that every $P_i$ test true at $x$ is true at $y$, and
agreement $x\sim_i y$ means that both comparisons hold. We consider
finite trees of these constraints, with edges directed from parent to
child. Each vertex must receive a single point of its prescribed label
in the compact closure $X$ of the regular truth vectors of streams.
For each fixed tree, finite satisfiability on ordinary streams is
equivalent to satisfiability in $X$. We call a finite family of tests
\emph{exact} if replacing comparison and agreement by inclusion and
equality of test vectors preserves precisely the solvable labeled trees.
This requirement concerns the labels. The individual vectors in a finite
solution need not lift to a solution of the full constraints.

\begin{theorem}[Uniform decision and synthesis]\label{thm:transfer}
Given a decision procedure for \eqref{eq:neutral}, a labeling and
$k\ge1$, one algorithm computes an exact finite family of positive
level-$k$ tests for all finite rooted trees at that level, and all
realized pairs of a label and a test vector. It decides covering
for $P_k$ and $B_k$ for arbitrary regions and returns a smallest cover
by sentences in every affirmative case.
In particular it synthesizes
separators and definitions whenever they exist.

The conclusions hold for order alone, for order with successor, and
for order with successor and the first position, in each case with
the specified group predicates. The level, alphabet and input
automata are unrestricted finite inputs.
\end{theorem}

\begin{cor}[Effective bases]\label{cor:effective}
These conclusions hold unconditionally for $\Triv$, an explicit
finite joint table, $\MOD$, all finite abelian groups $\Ab$, all
finite $p$-groups $\Gp$ uniformly in the prime $p$, all finite
nilpotent groups $\Gnil$, and all finite groups $\Gall$.
\end{cor}

A class of groups allows all assignments of letters to elements of
any of its members. A finite table specifies a single assignment,
and we allow only this assignment and the coordinates that factor
through it. Even for cyclic groups the distinction matters.

\begin{theorem}[Mixed comparisons and optimal tests]\label{thm:mixed}
Under the hypothesis of Theorem~\ref{thm:transfer}, in each fixed
signature one can compute simultaneous exact families for trees with
levels $1$ and $k$ in arbitrary order. For an explicit finite joint
coordinate, including the trivial one, the same holds for levels
$1,2,3$ together.

For any of these problems one can compute a sufficient coordinate
of minimum group order, and for $\MOD$ a least sufficient positive
modulus in the single-level and $\{1,k\}$ problems. With a fixed finite
coordinate one can compute the least common bound on the total number
of quantifiers per prenex test. For any effective basis as above,
one can compute the minimum number of positive level-$k$ inputs to
a Boolean separator of two regions, with value $\infty$ if none exists.
\end{theorem}

A coordinate is sufficient if it preserves the language of feasible
trees for the given labeling, levels and signature. The bound
on the number of quantifiers applies to each test separately.
Combining several tests into a single sentence may increase its
length. We make no claim of an elementary time bound.

The case of all finite solvable groups $\Gsol$ leads to seven equivalent
algorithmic problems (Theorem~\ref{thm:solvable}). Already Boolean level-one
membership for binary safety languages suffices to compute prosolvable
closures in finitely generated free groups. Conversely, an algorithm for
these closures would yield decision procedures for the entire hierarchy,
including successor. In Theorem~\ref{theorem:refinement} we eliminate the
quantifier over abelian refinements of any \emph{fixed} finite solvable
quotient. The quotient itself still varies in the density criterion.
Finally, Theorem~\ref{thm:negative} separates decidable basis membership
from level-one stream membership both for selected prime cycles on two
letters and for a full metabelian group basis on five letters.

\subsection{Relation to the two preprints and to earlier work}

This monograph brings together and extends two preprints of the
authors. The order-only paper~\cite{Order}, first released on
2026-12-30 (\doi{10.5281/zenodo.25857952}), treats ordinary first-order
alternation, successor, selected mixtures of levels and optimal Boolean
test counts. The group-base paper~\cite{Group}, first released on
2026-12-31 (\doi{10.5281/zenodo.25825903}), introduces group traces and
rotation with group predicates and gives the solvable equivalence and
the two undecidability constructions. Here we give a single proof of
the common decision theorem. Ordered lifts of normalized cuts replace
a uniqueness argument specific to aperiodic monoids. This allows us
to extend both the two-level construction and the optimization to
group predicates. The same exact family yields a minimum cover via
a single finite hitting set problem. Letting the expansion exponent
depend on the finite set of predicates extends the successor transfer
to the same generality. We also give an algorithm for minimizing the
coordinate and a family showing that the modulus bound is sharp.

For ordinary first-order logic, the description by marked products goes
back to Perrin and Pin~\cite{PP}. On infinite words, Pierron, Place
and Zeitoun~\cite{PPZ} decided $\Sigma_2$- and $\Sigma_3$-separation
and $\BS_2$-membership. Kufleitner and Walter~\cite{KW} obtained a
characterization at level two by means of the alphabetic topology. Place
and Zeitoun~\cite[Remark~7.9]{Succ} discuss covering and separation
at low levels with successor. Kufleitner and Lauser~\cite{KL} study
the first Boolean level with successor and endpoints. Henriksson and
Kufleitner~\cite{HK} consider alternation with two variables. Here the
width of the blocks is unrestricted. First-order separation without an
alternation bound~\cite{Unbounded} and first-order covering over countable
ordinals~\cite{CGM} differ from our problems in that the separating or
covering formulas themselves determine the number of blocks.

A chain in the sense of~\cite{PPZ} records the successive labels
along a path of comparisons. Since every nonempty subsequence of
a chain is again a chain, the language of chains over a finite
alphabet is regular. The question of computing an automaton for
this language was left open in~\cite[Remark~5.6 of the extended
text]{PPZ}. In \sect{costs} we construct one automaton for all positive
lengths. As the three-letter example above shows, even the collection of
all paths can lose the common witness at a branching vertex. Common sources
also occur in Place's comparison trees on finite words~\cite{Place}.

On finite words, Place and Zeitoun~\cite[Theorem~8]{PZ} solve separation
and covering through level $3/2$ for group bases with decidable
separation. The half-level algorithm of~\cite{L} uses comparison
trees and two precisions for lifting cuts. It applies to finite bases
and to group bases with decidable separation. Wu and Zhao~\cite{W}
study the integer levels of dot-depth by means of pointlike sets.
Our earlier work on finite words~\cite{PW,F} develops grades and regular traces.
The finite-word theorem we prove here allows a cut to disappear at
low indices while requiring comparisons at higher indices to respect
it. We assume no decision theorem from these preprints.

On the group side we follow the inverse-automaton approach
of~\cite{MSW} and prove the required product property along
the lines of~\cite{RZ,RZp,AS}. For nilpotent groups we
use the prime decomposition of Almeida, Shahzamanian and
Steinberg~\cite{Nil}. Marion, Silva and Tracey~\cite{Sup}
decide density for finite \emph{supersolvable} images. The
solvable case in Steinberg's question~\cite{MO} allows more
quotients. The extension problems of Etedadialiabadi and
Gao~\cite{EG} also relate partial permutations to free groups.
Our reduction uses two letters to test for a return to a
distinguished vertex under an unknown finite solvable action.

\subsection{How the proof is organized}

The proof separates the construction of a common period on infinite
words from the finite-word computations on which it depends.
\begin{center}
\small
\begin{tabular}{@{}L{.19\linewidth}L{.76\linewidth}@{}}
\toprule
Sections & Main construction\\
\midrule
\ref{logic}--\ref{rotation} & Two sorts of tests, cuts in a periodic
tail and alignment of two products per exit.\\[3pt]
\ref{profiles}--\ref{costs} & One common period for a finite list of
branches, an exact stopping criterion and optimal tests.\\[3pt]
\ref{table}--\ref{construct} & A finite table for regular families
of finite-word demands, its soundness and its existence.\\[3pt]
\ref{mixtures}--\ref{successor} & Several comparison levels at one
vertex and one coding for all its incident edges.\\[3pt]
\ref{bases}--\ref{negative} & Implementations of the group test,
the solvable equivalence, density and the limits of a membership oracle.\\
\bottomrule
\end{tabular}
\end{center}

The main proofs end in \sect{conclusion}. Lemma~\ref{lemma:stop}
turns a finite cover by certified tree languages into exact tests.
Its four applications are Proposition~\ref{prop:finitetests} for
finite words, \sect{exactstream} for one stream level and
Propositions~\ref{prop:two} and~\ref{prop:three} for mixtures.
Lemma~\ref{lemma:code} transfers exactness along a code.
The subsequent proofs supply the finite checker in
\sects{table}{construct}, the mixed constructions in \sect{mixtures}
and the two successor translations in \sect{successor}.
Only Corollary~\ref{cor:effective} needs the group algorithms of
\sect{bases}.

To see why the position of a cut matters, consider an exit at
$k\ge3$. The two products must agree at level $k-2$, whereas we
still need the individual factors at levels $k-1$ and $k$. Requiring
each factor of each product to be neutral would already exclude a
cut of an even-length block into two odd pieces. Thus parity alone
forces us to distinguish a movable cut from a fixed one.

\section{From first-order tests to marked products}\label{logic}

Until we introduce successor in \sect{successor}, all comparisons refer
to order and the chosen group predicates. If the alphabet is empty,
there are no streams. The empty structure and the empty cover then
suffice, and the sentence false defines the empty language. Henceforth
we assume $A\ne\varnothing$ whenever we consider streams.

\subsection{A finite computation on coordinates}

Every language in the basis is recognized by some coordinate. Indeed,
its syntactic congruence identifies words interchangeable in every
two-sided context. The classes are Boolean combinations of the finitely
many distinct two-sided quotients. The syntactic monoid is a quotient of
the image of any recognizing morphism, hence a group here. In particular,
separation for $\mathcal G$ suffices to decide \eqref{eq:neutral}.
The test fails exactly when $\{\varepsilon\}$ is separable from $V$ in
the basis. Any separator contains the identity fiber of its syntactic
morphism, and any disjoint identity fiber is itself a separator.

We can even enumerate all coordinates using only \eqref{eq:neutral}.
For each finite group table and generating tuple, let $\theta$ be the
corresponding morphism. We retain it if and only if \eqref{eq:neutral} fails
on $A^*\setminus\theta^{-1}(1)$. If the morphism is a coordinate, $\theta$
itself witnesses failure. Conversely, failure gives a coordinate $\eta$
with $\ker\eta\subseteq\ker\theta$, where kernels denote identity fibers. If
$\eta(u)=\eta(v)$, we can append to both words the same word mapping to the
inverse of their common value. Kernel inclusion now gives $\theta(u)=\theta(v)$.
Thus $\theta$ factors through $\eta$ and all its fibers belong to the basis.
Our other applications of the test concern regular languages recording the
group values of words subject to several simultaneous constraints. Even
for comparisons with two marked slots, all queries are over $A$.

For $\Triv$, the test \eqref{eq:neutral} reduces to nonemptiness.
Every coordinate then has one state, so all group computations
disappear, even from the finite-word table. For a general
basis, the enumeration of coordinates allows us to enumerate
the positive tests once we know their syntax, since each
expression uses only finitely many coordinates.

\subsection{The two sorts}

On $A^*$ we set $P_0=B_0=\mathcal G$. On $A^\omega$ both classes
at level zero consist of the constants, since there is no last
cut at which to read a total product. In either sort, $P_i$ for
$i>0$ consists of the finite unions of marked products
\begin{equation}\label{eq:grammar}
 U_0 a_1 U_1 \cdots a_m U_m,\qquad
 m\ge0,\quad a_b\in A,\quad U_b\in B_{i-1}.
\end{equation}
We let $B_i=\operatorname{Bool}(P_i)$. On streams only the last gap is
infinite. We allow the empty union and products without markers. In the
usual indexing of concatenation hierarchies, $P_i$ is the half-level
$i-\tfrac12$ and $B_i$ is level $i$. We call both a language in one
of these classes and an expression defining it a test.

\begin{prop}[Logical interpretation]\label{prop:logic}
On streams \eqref{eq:grammar} gives precisely the first-order
classes of \sect{intro}. There are effective translations in both
directions. For a single joint coordinate $\eta:A^*\to H$ one
may work on the alphabet $H\times A$ with just order and letters,
using the decoration
\[
  \delta_\eta(x)(i)=\bigl(\eta(x[0,i)),x(i)\bigr).
\]
On finite words one also records the total product. On streams
substitution of a decorated letter predicate back into a sentence
costs no quantifiers.
\end{prop}

\begin{proof}
We first justify the decoration directly on marked products.
To start a finite or infinite block in state $g$, we multiply
every decoration on the left by $g$. A finite gap starting at
$g$ and ending at $h$ has product $g^{-1}h$. Reading the letter
$a$ in state $h$ leads to $h\eta(a)$. For each fixed initial
state, a positive finite-word test using this coordinate is a
finite union of conjunctions. Each conjunction specifies the
total product and a positive test over the trivial basis on the
decorated block. On streams the decorated test alone suffices.

At level zero this is just the definition. For a marked product, we
enumerate the states immediately preceding the markers and, on finite
words, the final state as well. These states determine the product of
each finite gap and the initial state of every gap. Once the endpoints
are fixed, Boolean combinations of the preceding tests become Boolean
combinations of tests on decorated gaps. The markers carry the enumerated
states. Conversely, a decorated marker prescribes its state. We therefore
impose the corresponding finite gap product and translate the gap test
recursively. Changing the initial state merely permutes the decorated
alphabet, and we can take complements separately in each fiber of the
total product. This proves both directions by induction. If several
coordinates occur, we first replace them by their joint coordinate.

It remains to treat order alone. Here empty intervals require some care.
On finite domains we start with all quantifier-free formulas in the
available names. At each step we take the positive lattice generated
by existential tuples over the dual of the preceding lattice, allowing
tuples of size zero. The dual consists of the complements. On nonempty
domains, renaming variables and merging blocks of the same polarity
gives the stated prenex form. On an empty gap, however, padding a block
could introduce an existential witness into a universal test.

Once the order, equalities and letters of an existential tuple are fixed,
its distinct positions serve as markers. The domain is then an ordered
sum of gaps and named singletons. On this sum the remaining formula
defines a finite union of boxes of local tests with the same remaining
polarity. Indeed, once each free name is assigned to a piece, atoms
involving different pieces have fixed truth values and all other atoms
are local. Intersections distribute over unions. Negating a box gives a
union of boxes in the dual lattices, and De Morgan's laws handle finite
unions. For an existential tuple we enumerate the pieces containing its
variables, distribute over the boxes and project the variables in each
piece separately. This proves the assertion by induction, including the
dual step. Since the singletons are fixed, we obtain marked products
with gaps in the dual of the preceding positive lattice.

Conversely, we quantify the markers existentially in their prescribed
order and relativize each dual test to its gap. The condition that
a variable lies in a given interval is quantifier-free. We conjoin
this guard at an existential quantifier and use it as the premise of
an implication at a universal quantifier. This preserves the required
polarity and level even on empty intervals. The polynomial closure
identity \eqref{eq:coPol}, proved below directly from the grammar,
allows us to pass from dual gaps to Boolean gaps and conversely. Thus
the two inductions yield precisely \eqref{eq:grammar}. On streams we
express a decorated letter $(g,a)$ by the letter $a$ and the prefix
predicate for $g$. All these enumerations and substitutions are finite.
\end{proof}

For instance, a level-one expression over $\eta$ on streams
is a finite union of tests for scattered subwords of decorated
letters. For the pattern $(g_1,a_1)\cdots(g_m,a_m)$ the first
gap must have product $g_1$ and the intervening gaps must have
products $(g_i\eta(a_i))^{-1}g_{i+1}$. The final infinite gap is
unrestricted. On finite words the additional test of the total
product also determines the last gap product. In a noncommutative
group, reversing either factor in this formula can change the test.

\subsection{Lattice and product laws}\label{laws}

To prove compatibility with products, we decompose tests on a product into tests
on its factors. Let $\operatorname{Pol}$ denote the operation of forming finite
unions of marked products as in \eqref{eq:grammar}. Suppose we have a lattice
of regular languages containing the constants for each sort. We assume closure
under left quotients by finite words in both sorts and right quotients by finite
words in the finite sort. Suppose also that each stream test on $u x$ is a finite
union of boxes given by a finite-word test and a stream test in the respective
lattices. For finite products this follows from finiteness of the sets of left
and right quotients. More generally, let a relation on finitely many pieces
have only finitely many sections in each variable, all in the given lattices. We
partition each variable by its truth vector on the sections. For a successful
tuple of cells we intersect in each variable the sections true on its cell.
The product of these intersections is a box containing the tuple. Changing one
coordinate at a time preserves success, which proves the box property. Regular
tests have finitely many sections by their finite label systems.

These properties hold at the base and are preserved by polynomial closure. Indeed,
in a quotient by a letter, the letter either lies in the outer gap or consumes
the outer marker if the adjacent gap admits the empty word. For a cut into two
pieces, we distribute the markers between them and decompose the crossing gap
into boxes. Fixing a word in one piece gives the required sections.

For intersection we interleave the two lists of markers, allowing markers with equal
letters to coincide. Each original gap is a product of new gaps and intervening
fixed letters. Repeated decomposition into boxes expresses its condition as a finite
union of local tests, which we intersect on each new gap. Boolean closure preserves
the properties as well, since the complement of a box is a union of boxes with
complementary factors. This proves the assertions by induction. Taking complements
of positive boxes also gives the box property for the dual lattices. In particular,
positive comparisons on ordinary words are compatible with products.

Distributing unions flattens nested marked products of positive
languages. For ordinary concatenation at $i>0$ we single out the last
letter of a nonempty left factor and take its right quotient by that
letter. We add the empty-left case whenever permitted. Moreover,
\begin{equation}\label{eq:coPol}
         P_i=\operatorname{Pol}(\operatorname{co}P_{i-1}),
\end{equation}
where $\operatorname{co}$ denotes complementation in each sort. The identity is immediate
for $i=1$. For $i>1$, the gap lattice on the right contains $B_{i-2}$, so its polynomial
closure contains $P_{i-1}$ and its complements. Closure under lattice operations and the
preceding distributivity argument give the inclusion from left to right. The reverse inclusion
follows from the gap classes. In particular, $x\le_i y$ implies $x\sim_{i-1} y$.

Thus at any prescribed finite precision we can refine the
recognition of the factors by finitely many tests that suffice
to determine the product tests in question. A comparison such
as $x\le_i y$, however, involves all precisions at once. We now
give a compact representation of the resulting constraints.

\section{Finite labels and the two compact spaces}\label{compact}

Since a block may occur infinitely often in a stream, its label must
record visits to accepting states. We construct the labels from the
input automata. They will also yield continuous operations on the
two compact spaces in which we seek comparison witnesses.

\subsection{Reading a stream in finite blocks}

For each B\"uchi automaton we record a relation on each finite block. A
triple $(q,b,q')$ records a run segment from $q$ to $q'$, with $b=1$ if
some arrival state is accepting and $b=0$ otherwise. The initial state
contributes no visit. We retain both bits when different runs give different
answers. Composition joins endpoints and takes the disjunction of the
bits. We also record the alphabet of the block, with union as product, and
a nonemptiness bit, so that only the empty word has the identity label.
Let $\mu:A^*\to M$ be the resulting finite monoid morphism.

We run the automata for all external fibers in parallel, temporarily denoting
the refined label map and label set by $\nu$ and $N$. The label of a stream
records acceptance from each state. Finite labels act on these vectors by
existential reachability, since finitely many visits do not affect acceptance.
For a nonempty label $m$, let $\operatorname{Inf}(m)$ be the vector for an
infinite sequence of blocks of label $m$. In each component we test whether
the graph of triples for $m$ has a reachable cycle containing a positive edge.
Indeed, a path with infinitely many positive edges traverses some such edge
infinitely often. Conversely, one can repeat the cycle, and compatible paths
concatenate to runs even when the blocks vary. This gives the finite product,
mixed product and infinite iteration of the recognizing two-sorted algebra.

For any finite product of label systems, the label of the intervening block
colors each pair of boundaries of a stream. There is an infinite homogeneous
subsequence. Indeed, we successively fix a position and restrict the remaining
infinite set to one outgoing color. Infinitely many of the fixed positions
have the same color. The common label $e$ satisfies $e^2=e$. Absorbing one
such block into the stem gives $se=s$. Hence the languages
\begin{equation}\label{eq:linked}
 \mu^{-1}(s)\big(\mu^{-1}(e)\big)^\omega,\qquad se=s,\quad e^2=e,\quad
 e\text{ nonempty},
\end{equation}
cover all streams. Each has vector $s\operatorname{Inf}(e)$, and the power
of a language allows successive blocks to vary. A B\"uchi automaton for each
language in \eqref{eq:linked} guesses the boundaries and requires infinitely
many completed blocks. Since the vector determines acceptance, the union
over the rejecting pairs gives the complement. Disjoint choice gives union,
guessing a cut gives concatenation with a regular language of finite words on
the left, and reachable-cycle detection decides emptiness. Thus intersection
and inclusion are also effective, as is every test in \eqref{eq:grammar}.

\paragraph{Algebraic input.} The same construction works for a finite recognizing
$\omega$-semigroup or the corresponding Wilke tables for finite products, mixed
action and iteration of nonempty elements. After adjoining the empty-word identity and
retaining the nonemptiness bit, each stream fiber is the union of \eqref{eq:linked}
over the linked pairs evaluating to its label. For an $\omega$-semigroup this
follows by grouping the factors into a stem and successive loop blocks. For finite
Wilke tables we verify directly that the rule is well defined.

Indeed, given two infinite factorizations with linked labels $(s,e),(t,f)$, we
can find strictly interlaced subsequences of boundaries with constant cross-labels
$a,b$ by a finite coloring of pairs. More precisely, let $i_r<j_r<i_{r+1}$ be
boundaries from the respective sets. We color $r<r'$ by the labels from $i_r$ to
$j_{r'}$ and from $j_r$ to $i_{r'}$. Taking alternate indices of a homogeneous
subsequence for the two kinds of boundaries gives successive cross-labels
$a,b$. Thus $sa=t$, $tb=s$, $ab=e$ and $ba=f$. By the Wilke rotation identity,
$s\operatorname{Inf}(ab)=sa\operatorname{Inf}(ba)=t\operatorname{Inf}(f)$. This proves
independence of the factorization and makes the construction by \eqref{eq:linked}
effective. To retain prescribed external labels, we include all their fiber automata in the
simultaneous input and project the resulting finite truth structure back to these labels.

This also explains the constants at level zero. If the images of nonempty finite
words form a group, its identity is the only possible idempotent loop label. For
any image $s$ there are nonempty blocks with images $s$ and $s^{-1}$. Rotating
their product gives $s\operatorname{Inf}(1)=\operatorname{Inf}(1)$. Thus a
pure group recognizer gives all streams the same label. On finite intervals,
\eqref{eq:grammar} still allows us to test every prescribed group coordinate.

\subsection{Limits, cuts and iteration}

We denote by $W$ the closure of the finite words in the product of all finite monoid
quotients. Let $X$ be the closure of streams in the truth coordinates of all regular
stream languages. Both sets of coordinates are countable up to renaming. Diagonal
subsequences give compact metrizable spaces with clopen bases. Ordinary words embed
since we can test individual finite words and prescribed finite prefixes. Each
regular language extends to a clopen set, denoted by the same name. Conversely,
compactness expresses each clopen set as a finite union of cylinders.

We denote by $\gamma:W\to H_{\mathcal G}$ the simultaneous map into all group
coordinates, with its compact image as codomain. This image is a group since inverses
are limits of positive powers. For every regular language $V$ we have
\begin{equation}\label{eq:compactN}
         \Ntest(V)\ \Longleftrightarrow\
            1\in\gamma(\overline V).
\end{equation}
Indeed, the product coordinate tests any finite collection of the closed conditions
$\eta(w)=1$ on $\overline V$. Compactness gives the forward implication. Conversely,
a fiber meeting $\overline V$ also meets $V$, since the fiber is clopen.

The computations on labels show that multiplication on $W$, the action
$W\times X\to X$ and iteration $w\mapsto w^\infty$ on $W\setminus\{\varepsilon\}$
are continuous. We reserve $w^\infty$ for stream iteration and denote by
$w^\omega$ the \emph{finite-sort} limit of $w^{r!}$. This limit is idempotent
by eventual periodicity in each finite coordinate. In particular,
\[
 w^\omega w^\infty=w^\infty,\qquad (w^\omega)^\infty=w^\infty,\qquad
 (uv)^\infty=u(vu)^\infty\quad(uv\ne\varepsilon).
\]
These identities follow by grouping and rotating ordinary blocks and then passing to the limit.

Every $x\in X$ admits a representation $s p^\infty$ with $p^2=p\ne\varepsilon$,
$sp=s$ in $W$. Indeed, at any finite precision there is an ordinary stream
agreeing with $x$ on the chosen tests. By \eqref{eq:linked} we may replace its
tail by repetitions of a single loop without changing any answer. We replace
each such loop by its factorial power and absorb it into the stem before passing
to a subsequential limit. The nonemptiness bit persists in the limit.

Products of clopen sets of compatible sorts are clopen. Indeed, by compactness
and density they are closures of ordinary products, which are regular. Hence
any prescribed finite factorization of a limit lifts along its approximants,
with all factors converging. For any choice of clopen neighborhoods of
the factors, the approximants eventually lie in their product. We take
successively smaller neighborhoods, increasing the precision only after the
corresponding threshold. Finitely many factorizations can be lifted along
the same approximants. In particular, two cuts of a finite-sort word are
comparable. If $xy=uv$, then either $u=xz,\ y=zv$ or $x=uz,\ v=zy$ for some
$z\in W$. Indeed, we lift both cuts to ordinary words, pass to a subsequence
with fixed order and take a limit of the intervening factors.

\subsection{Positive preorders and factorization}

We write $x\le_i y$ if every $P_i$ test true at the first point is true at the
second in the appropriate sort, and $x\sim_i y$ if both comparisons hold. At
level zero this amounts to equality of $\gamma$ on $W$ and the universal relation
on $X$. The preorders are closed. Their classes form a compact metrizable
space of truth vectors with the closed order given by inclusion.

By continuity and density of ordinary pairs, the box descriptions
of \sect{laws} extend to the compact sorts. Thus comparisons
respect both finite multiplication and the action on streams.
We interpret each expression in \eqref{eq:grammar} by taking the
same products of its clopen factors. In particular, a marker
occurs in a limit precisely when the limit admits a factorization
with the specified letter as one of its factors.

\begin{lemma}[Lifting cuts]\label{lemma:cut}
For $i>0$, if $xy\le_i z$ there is a factorization $z=x'y'$ with $x\le_i x'$ and
$y\le_i y'$. The same holds for $xay$ keeping the marked letter $a$.
\end{lemma}
\begin{proof}
By compactness it suffices to meet any finite lists of true tests on the factors. Concatenating their
conjunctions, with the marker if specified, gives a positive test. Thus the closed conditions on cuts
of $z$ have the finite intersection property. Iteration gives any finite number of cuts.
\end{proof}

Two consequences for atoms will be used repeatedly. At level one, the
successors of $\varepsilon$ are exactly the words of group value one, and the
successors of $a$ are precisely the words $xay$ with $\gamma(x)=\gamma(y)=1$.
For the first assertion, a union of marked products holds at the empty
word only if some term with no markers holds there. Such terms test the
total product. For the second assertion, necessity follows by lifting
the marked cut of $\varepsilon a\varepsilon$, and sufficiency follows
from compatibility with products. At higher indices each atom is its own
unique successor. Indeed, $B_1$ can test the absence of letters and of
two marked positions and can thus isolate each of these words.

\begin{lemma}[Insertion]\label{lemma:insert}
For $i>0$ on $W$,
\begin{equation}\label{eq:insertion}
       v\le_{i-1}w\quad\Longrightarrow\quad
       w^{\omega+1}\le_i w^\omega v w^\omega .
\end{equation}
\end{lemma}
\begin{proof}
The insertion will take place in an unmarked copy. Suppose a product in
\eqref{eq:coPol} with $m$ marks holds at $w^{\omega+1}$. Let $d$ be a common
idempotent exponent of a finite recognizer of the entire product. The product
also holds at $w^{(m+2)d+1}$. Among the copies in positions $ad+1$, $1\le a\le
m+1$, at least one contains no mark. For limit words we lift to ordinary repeated
blocks and pass to a subsequence with the same copy and gap and with convergent pieces.
If the copies are empty there are no markers, so we use the unique gap. Replacing
the chosen copy by $v$ preserves its gap by downward closure and compatibility. Both
outside exponents are positive multiples of $d$, proving \eqref{eq:insertion}.
\end{proof}

\subsection{A common source in the compact space}\label{obstruction}

\begin{prop}[Obstruction to covering]\label{prop:star}
For the clopen extensions of the input languages, positive covering
fails exactly when
\begin{equation}\label{eq:star}
    \exists x\in K\quad
       \forall i\in\{1,\ldots,d\}\quad
       \exists y_i\in L_i\quad x\le_k y_i .
\end{equation}
For Boolean covering replace $\le_k$ by $\sim_k$.
\end{prop}
\begin{proof}
Suppose first that a finite cover exists. By density, both the covering and
the disjointness assertions extend to the clopen sets. A member containing
the proposed $x$ would contain all its targets, by comparison in the
positive case and agreement in the Boolean case. Conversely, suppose no such
tuple exists. At each point of the compact product $K\times\prod_i L_i$,
a single positive test witnesses failure of some edge. These failures
are open conditions, so finitely many suffice to cover the product. For
each truth vector attained in $K$ we form the conjunction of the tests
in this finite family that are true on the vector. In the Boolean case
we include the negations of the false tests as well. If the resulting
language met every obstacle, the chosen source and one point from each
intersection would realize all the selected comparisons, contrary to
the choice of the family. These languages cover $K$. When there are no
obstacles the formula asserts $K\ne\varnothing$, as required.
\end{proof}

The example of $x=(ab)^\infty$ in \sect{intro} illustrates why
we need compactness here. The sequence $y_{r!}$ converges to
$(ab)^\omega a^\infty$ in $X$. The limit belongs to the clopen
extension of the language of streams with finitely many $b$'s
and agrees with $x$ on every ordinary scattered subword test. Yet
no ordinary stream in that language agrees with $x$ on all the
tests for $b^n$. Restricting the quantifiers in \eqref{eq:star}
to ordinary streams could therefore reverse the answer. We next
study what happens when several successors must share one source.

\section{Comparing periods with a group coordinate}\label{rotation}

When a comparison changes an infinite tail, its new boundary may
fall inside the old period. We first complete several cuts at a common
block boundary. Group values alone do not determine the intervening pieces.

\begin{lemma}[Completion of cuts]\label{lemma:completion}
Suppose $p^2=p\ne\varepsilon$ and consider a finite or countable sequence of
successive finite-sort cuts in $p^\infty$, with cumulative prefixes $u_i$, remainders
$z_i$ and coherent intervening products $t_{ij}$ for $i<j$. Thus $u_j=u_it_{ij}$,
$z_i=t_{ij}z_j$ and $t_{ij}t_{jh}=t_{ih}$ for $i<j<h$. There are completions $r_i$
such that
\begin{equation}\label{eq:complete}
 u_i r_i=p,\qquad r_i p=r_i,\qquad z_i=r_i p^\infty,\qquad r_i=t_{ij}r_j.
\end{equation}
\end{lemma}
\begin{proof}
For finitely many cuts we approximate $p$ by ordinary nonempty blocks with
idempotent images at increasing finite precisions. We lift the cuts to their
infinite repetitions and end all completions at a common block boundary at least one
full block beyond the last cut. At the chosen precision the entire prefix has the
idempotent block label. Each completion ends in a full block, so appending another
copy leaves its label unchanged. Passing to the limit gives \eqref{eq:complete}.
The countable case follows by the finite intersection property.
\end{proof}

\begin{lemma}[The last gap]\label{lemma:last}
If $p^2=p\ne\varepsilon$, $i>0$, $p\le_i d$ and $z\le_{i-1}p^\infty$, then
\begin{equation}\label{eq:last}
               p^\infty\le_i d z.
\end{equation}
\end{lemma}
\begin{proof}
Suppose a product in \eqref{eq:coPol} holds at the source. By \eqref{eq:complete} applied
just after the last marker, all markers fit into $p$ and the last gap is $r p^\infty$.
Replacing it by $r z$ preserves its test by downward closure. With no markers we use $p
p^\infty=p^\infty$ directly. Thus $p^\infty\le_i pz\le_i dz$.
\end{proof}

\begin{lemma}[Iteration and neutral powers]\label{lemma:power}
For every $i\ge0$, the following implications hold.
\begin{equation}\label{eq:powers}
 \begin{split}
 w\sim_i v,\ w,v\ne\varepsilon &\Longrightarrow w^\infty\sim_i v^\infty,\\
 \gamma(w)=1 &\Longrightarrow w^\omega w\sim_i w^\omega .
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
Put $p=w^\omega$ and $g=pw$. Then $g^\omega=p$ by
$(pw)^{r!}=p w^{r!}$, and $pgp=g$. If $\gamma(w)=1$, then $g\sim_0 p$.
Given $g\sim_{i-1}p$, inserting $p$ into powers of $g$ by
\eqref{eq:insertion} gives
$g\le_i ppp=p$. Interchanging them gives $p\le_i pgp=g$.

For nonempty $w\sim_i v$, multiplication and closedness give
$w^\omega\sim_i v^\omega$. At level zero all streams agree. At $i>0$
induction gives $v^\infty\le_{i-1}w^\infty$, so \eqref{eq:last} yields
$w^\infty\le_i v^\omega v^\infty=v^\infty$. Interchanging $w,v$
gives the reverse comparison.
\end{proof}
The hypothesis on the group value is essential. For a letter of odd length in the
parity coordinate, $w^\omega w$ and $w^\omega$ already differ at level zero.

\begin{example}[Two exits above one source]
Over the trivial basis take $p=(ab)^\omega$. At level one both
$a^\infty$ and $b^\infty$ are below $p^\infty$, so the last-gap
lemma gives
\[
          p^\infty\le_2 p\,a^\infty,\qquad
          p^\infty\le_2 p\,b^\infty .
\]
In particular the limit used in \sect{obstruction} preserves
every positive level-two truth of the source. This recovers the
asymmetry from \sect{intro}. For deeper trees one must find a
tail that can itself serve all its children. The two exits may
then need different cuts of the same period.
\end{example}

In our application, the comparison reverses direction one level down.
Lifting a cut in this direction may place it inside a turn of the period.
We need to compare with a whole turn beginning at the lifted cut.

\begin{lemma}[Rotation]\label{lemma:rotation}
If $p,f$ are nonempty idempotents, $bf=b$ and $b f^\infty\le_i p^\infty$ with $i>0$,
there exist $u,r$ with
\begin{equation}\label{eq:rotate}
        ur=p,\quad rp=r,\quad b\le_i u,\quad f\le_i q=ru.
\end{equation}
\end{lemma}
\begin{proof}
We lift the cut after $b$ and then successive copies of $f$, retaining the comparison
with $f^\infty$ on the remainder. Equation~\eqref{eq:complete} gives coherent completions.
Along a subsequence the prefixes and completions converge to $u,r$. We apply the
homogeneous subsequence argument of \sect{compact} at each finite precision and then
take a diagonal subsequence. The products between any two sufficiently late selected
boundaries converge to a single idempotent $t$. Passing to the limit gives
\[
 ur=p,\quad rp=r,\quad ut=u,\quad tr=r,\quad b\le_i u,\quad
 f\le_i t,\quad f^\infty\le_i r p^\infty.
\]
Indeed, $bf^a=b$ and $f^a=f$ for $a>0$. Hence $q^2=q$ and $tq=qt=q$. Since $t$ may
cover only part of a turn, it remains to pass from $f\le_i t$ to $f\le_i q$.

To do so, let $d=i-1$. If $d=0$, then $q\le_0 f$ since idempotents have group value
one. If $d>0$, then $q$ is a prefix of $r p^\infty\le_d f^\infty$. The cut rule and
\eqref{eq:complete} yield $q\le_d v$ with $f=v c$. Retaining the prefix $v$ allows us
to dispense with global aperiodicity. Since $t\sim_d f$, we obtain $q\sim_d f q f$.
In the monoid modulo $\sim_{d-1}$, let $E=[f]$, $Q=[q]=[v]$. Then
\[
          E=Q[c],\quad Q=E Q E,\quad E^2=E,\quad Q^2=Q.
\]
It follows that $Q=QE=Q^2[c]=E$ and $E[c]=E$. By \eqref{eq:insertion} applied to $f
c\le_{d-1} f$ we get $f\le_d f c f$. Consequently,
\[
 q\sim_d f q f\ \le_d\ f q f c f\ \sim_d\ f q c f
      \ \le_d\ f v c f=f .
\]
The middle equivalence follows from $q f\sim_d q$. We have thus proved $q\le_{i-1} f$ in both
cases. By \eqref{eq:insertion}, $f\le_i f q f\le_i t q t=q$, as required in \eqref{eq:rotate}.
For the completion we used only $rp=r$. In particular, we made no assumption that $pu=u$.
\end{proof}

\begin{example}[An unabsorbed prefix]
Let $p=(ab)^\omega$, $u=a$ and
$r=\lim_{d\to\infty} b(ab)^{d!-1}$. Eventual periodicity in
each finite monoid gives the limit. Then $ur=p$ and $rp=r$,
but $pu$ contains $b$ and $u$ does not. Even the full rotation
hypotheses need not enforce left absorption. Over the trivial
basis at level one take $f=b_0=u=a^\omega$ and
$p=r=(a^\omega c)^\omega$ with $c\ne a$. Then $up=p$,
$b_0 f=b_0$, $b_0 f^\infty\le_1 p^\infty$ and $f\le_1 ru$,
while $pu$ contains $c$.
\end{example}

\subsection{Aligning the two pieces of a period}\label{alignment}

In this subsection we assume $k\ge3$. Let $\ell=k-1$, $j=k-2$, and denote
$\sim_j$ classes by brackets. A cut of an idempotent $p$ is normalized if
$p=uv$ with $pu=u,\ vp=v$. Its opposite product $vu$ is idempotent. Any cut
$p=ab$ gives a normalized cut $(pa,bp)$ with opposite product $(ba)^2$.

Rotating a period does not change its set of rotations. Indeed, if $q=vu=cd$ with
normalized cuts, comparability gives either $v=cz,\ d=zu$ or $c=vz,\ u=zd$. In the first
case $p=(uc)z$ and $dc=zuc$, and in the second $p=z(dv)$ and $dc=dvz$. Normalizing these
cuts preserves the idempotent $dc$. Conversely, the cut $q=vu$ rotates back to $p$.

The rotation classes of $p$ form a compact set. A sum of the positive
truth bits with strictly positive summable weights is continuous and
strictly increasing on comparable distinct classes. A maximizer $e$ is
therefore maximal. Rotating the corresponding initial piece into the
stem and absorbing one turn, we may assume $[p]=e$. If another nonempty
idempotent $p^\prime$ has the same class, every rotation of $p'$ is
dominated by a rotation of $p$ at $j$. Indeed, we lift a normalized cut
and normalize it on the receiving side. Multiplication on the outside by
the receiving idempotent preserves the inequalities since the original
factors were normalized. Thus $e$ remains maximal for every such $p'$.

Even in the group of order two, $(1,1)$ and $(g,g)$ with $g\ne1$
give the same products in both orders. To recover the factors we need
the inequalities supplied by the lift.

\begin{lemma}[Alignment at a maximal rotation]\label{lemma:alignment}
Let $k\ge3$, $\ell=k-1$, $j=k-2$. Suppose $p,f$ are nonempty
idempotents, $[p]=e$ is maximal among its rotations at $j$, $bf=b$
and $bf^\infty\le_\ell p^\infty$. There are $u,r,q$ as in
\eqref{eq:rotate} with $uqr=p$, a normalized cut $f=\alpha\beta$
with $g=\beta\alpha$, and a cut of $q$ satisfying
\begin{equation}\label{eq:align}
              [\alpha]=[r],\qquad [\beta]=[pu].
\end{equation}
\begin{equation}\label{eq:phase}
 \begin{gathered}
 q=t_1 t_2 t_3,\quad \alpha \le_\ell t_1,\quad g\le_\ell t_2,\quad \beta \le_\ell t_3,\\
 [b\alpha]=[t_3 r]=[g]=e.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:rotate} we have $uqr=(ur)^2=p$ and $q=r(pu)$
is a normalized cut with opposite product $p$. Since $q\sim_j f$,
lift this cut to $f$ at $j$ and normalize, obtaining
$[r]\le[\alpha]$ and $[pu]\le[\beta]$. Thus $[g]\ge e$.
Lifting back bounds $[g]$ above by a rotation of $q$, hence of $p$.
Maximality forces $[g]=e$.
To prove \eqref{eq:align}, let $a=[r], b_0=[pu], c=[\alpha], d_0=[\beta]$.
Since $a\le c,\ b_0\le d_0$, $a b_0=c d_0=[q]$ and $b_0 a=d_0 c=e$, we have
\[
  [q]=a b_0\le a d_0\le c d_0=[q],\qquad
  e=b_0 a\le b_0 c\le d_0 c=e .
\]
Normalization now yields $a=a e=a d_0 c=[q]c=c$ and
$b_0=b_0[q]=b_0 c d_0=e d_0=d_0$. Both chains of
inequalities depend on the order provided by the lift.

Finally, lift $f=\alpha g\beta\le_\ell q$ at $\ell$ to get the
three factors in \eqref{eq:phase}. Since $b\sim_j u$ and
$t_3\sim_j\beta$, we have $[b\alpha]=[ur]=e$ and $[t_3r]=[pur]=e$.
\end{proof}

The lower comparison concerns the products $b\alpha,t_3r$ and the
higher ones their individual factors. For $k=2$ we use \eqref{eq:rotate}
directly, since a level-zero comparison need not lift finite cuts.

\section{One finite word for a family of comparisons}\label{profiles}

To realize the two comparisons of \sect{alignment} at once, we let
the cut move at lower indices and require higher ones to respect it.

Fix a finite set $I$ of positive indices. A comparison tree is a finite
rooted tree with labeled vertices and edges directed from parent to child.
An $i$-edge requires $\le_i$, $i\in I$. For now indices are nondecreasing
on each path. One point per vertex must serve all its incident edges.
In the finite sort we use $W$ with a finite monoid labeling, on streams
$X$ with labels in $N$. An $i$-branch consists of a subtree together
with its incoming $i$-edge. The root of the whole tree has no incoming edge.

We order siblings for the encoding. A regular language of finite trees is
recognized from the leaves upwards by finite states with regular conditions
on the lists of child states. We can also perform all the operations below
on the binary encoding by first child and next sibling, with null leaves.
Guessing finite markings gives projection, and the subset construction gives
complementation on valid encodings. Closing the state set under transitions
from the leaves decides emptiness. Thus we can compute synchronous products
by guessing several labelings of the same tree, and decide inclusion.

\begin{lemma}[Finite comparison trees]\label{lemma:finite}
Given a procedure for \eqref{eq:neutral}, a finite label morphism and any regular
family of finite-sort comparison trees with indices in $1,\ldots,n$, the assertion
that every member has a realization has a recursively enumerable system of finite
certificates, with decidable checks relative to \eqref{eq:neutral}. The same holds
with two consecutive slots, finite labels of both slots including emptiness, and a
fixed $j\ge1$. At indices $\le j$ compare the concatenations with the cut erased. At
indices $>j$ compare the two slots separately.
\end{lemma}

We prove the lemma in \sects{table}{construct}. Failure is semidecidable
by enumerating trees in the family and finite lists of tests. Automata
compute joint cells by erasure or projection, and compactness detects
failure on some finite list.

\subsection{Profiles and compact selection}

Write $\rooted(m,(Y_i)_{i\in J})$ for trees with root label $m$
and arbitrary finite lists of outgoing $i$-branches from $Y_i$, $i\in J$,
in any sibling order. A finite-word \emph{profile} $P$ on $I$ specifies
a root label $m_P$ and regular permissions $\br_i(P)$ for each incoming
index $i\in I$. Its rooted demands with outgoing indices in $J\subseteq I$ are
\[
 \dem_J(P)=\rooted(m_P,(\br_i(P))_{i\in J}).
\]
The restriction $P|_J$ keeps the label and requires every index
throughout a branch to lie in $J$.
The full profile $H_I(w)$ has the label of $w$ and permits exactly
the branches feasible above $w$ using $I$. Thus $H_I(w)|_J=H_J(w)$.
Write $P\subseteq Q$ for equal labels and inclusion of all permissions.
A realizer of $P$ is a word $w$ with $P\subseteq H_I(w)$. Feasibility
at a specified root is closed by compact projection. Hence realizers
form a compact set, nonempty if every demand in $\dem_I(P)$ is feasible,
since finitely many demands combine at one root.

Products synchronize shapes and internal indices, multiplying labels
pointwise (using the action on $N$ for a final stream factor). A branch
times rooted trees retains its incoming edge. Profiles multiply their
root labels and corresponding branch languages. Restriction commutes
with this product since it tests only indices. Splitting at the root and
lifting the same cut to each child, recursively by Lemma~\ref{lemma:cut},
gives one inclusion in
\begin{equation}\label{eq:profiles}
               H_I(vw)=H_I(v)H_I(w).
\end{equation}
Compatibility gives the other. If $a\in I$ and $Q$ uses indices
$J\subseteq I\cap[a,\infty)$, write $P\to_a Q$ when attaching an
incoming $a$-edge to any demand in $\dem_J(Q)$ gives a branch in
$\br_a(P)$. Thus $v\le_a w$ implies $H_I(v)\to_a H_J(w)$.
Conversely, for \emph{each} realizer $v$ of $P$, the arrow gives
\emph{some} realizer $w$ of $Q$ with $v\le_a w$. Combine finitely
many demands at a single child and use compactness of the closed
set of possible children.

A well-quasi-order will allow us to pass from individual realizers to finitely many
states. A quasiorder is a well-quasi-order (wqo) if every infinite sequence has a
nondecreasing pair in sequence order. The homogeneous subsequence argument then gives
infinite nondecreasing subsequences. Every upset has a finite basis, since otherwise
we could keep choosing elements outside the preceding upper cones. Finite products
and finite disjoint sums preserve wqo, as do the following operations.

\begin{itemize}
\item \emph{Finite sets.} We order sets by requiring each element of the first to be
dominated by some element of the second. In a bad sequence, that is, one with no increasing
pair, some element of the first set is missed by infinitely many later sets. Restricting
to these sets and iterating gives a bad sequence of elements, a contradiction.
\item \emph{Finite nonempty rooted trees under weak maps.} The root may map anywhere,
a child may map to its parent's image or a descendant, and labels may increase.
Suppose a bad sequence exists. At each step we minimize the size of the next tree
among the choices admitting a bad continuation. The immediate child subtrees of
the resulting sequence form a wqo. Otherwise we could extract a bad sequence of
such subtrees with strictly increasing parent indices, since finitely many parents
contribute only finitely many subtrees. Substituting this sequence from the first
such parent onwards still gives a bad sequence. Indeed, an earlier tree mapping
into a substitute would map into its parent. But the first substitute is smaller
than its parent, contradicting minimality. Comparing root labels and finite sets
of child subtrees now gives an increasing pair of original trees.
\end{itemize}

For an $i$-branch we consider the skeleton of its $i$-edges. At each vertex we record
the label, ordered by equality, and the finite sets of branches of larger index,
compared recursively by the same rule. Repeated branches may use the same witnesses. By
descending induction on the indices, the two operations above yield a wqo on branches.
Reflexivity and transitivity make feasibility above a given word downward closed.
For a finite forbidden basis we can record, from the leaves upwards, which forbidden
subtrees map at or below each vertex, checking the higher markings recursively. This
proves regularity of the full profiles without requiring us to compute a forbidden
basis from a word. The same argument applies to all indices in the finite tree lemma
and to the language $Y(x)$ of stream branches feasible above a fixed $x\in X$.

Each root has a neighborhood in which the label stays fixed and all branch languages are
contained in the corresponding languages of the root. Indeed, closedness of feasibility
allows us to exclude the finitely many forbidden generators. On a compact set of tuples
of roots we intersect these neighborhoods for each tuple and extract a finite subcover.
Thus \emph{finitely many actual tuples dominate the whole set coordinatewise}. The same
conclusion holds for roots given by continuous maps on the parameter space.

\subsection{From increasing trees to unrestricted edge orders}\label{normalize}

The following argument removes the restriction on index order
both for finite words and for streams.
Let $Y$ be a compact space with a finite clopen labeling. At
each index in a finite linearly ordered set $I$, comparison
is given by preservation of a countable family of clopen
tests. We assume that a higher comparison implies agreement
at every lower level. To ensure the same implication for
finite approximations, we include each lower test \emph{and
its complement} at all higher levels. When passing from the
erased product to separate slots, we use finite decompositions
into boxes on the two factors, as described below.

\begin{lemma}[Order of the edges]\label{lemma:normalize}
Suppose a finite approximation preserves exactly the realizability
of all comparison trees with nondecreasing indices in $I$. Then
it also preserves realizability of all trees with arbitrary indices
in $I$ and with agreement edges allowed.
\end{lemma}
\begin{proof}
The first step is to order the edges. Let $i$ be the lowest index.
Removing the $i$-edges leaves connected components whose vertices agree
at $i$. We move the ends of each removed edge to the top vertices of
their respective components, preserving its orientation and kind. Since
the quotient on components is a tree, we again obtain a rooted tree
with exactly the same constraints on assignments. For instance,
\[
       x\xrightarrow{\ k\ }y\xrightarrow{\ 1\ }z
       \quad\longmapsto\quad
       y\xleftarrow{\ k\ }x\xrightarrow{\ 1\ }z
                \qquad(k>1).
\]
Recursing within each component makes the indices weakly
increasing along every path. This operation preserves solutions
both in $Y$ and in the prescribed finite approximation.

It remains to eliminate agreement edges. Suppose we have a solution
in the finite approximation, and fix any list of $b$ full tests over
the levels. We expand the tree starting at the lowest level. Its
$i$-skeleton consists of all edges at $i$ and their vertices, with
the root included even if there are no such edges. At each skeleton
vertex there is a possibly trivial higher tree. We contract each
connected component of $i$-agreements on the skeleton and replace
it by a chain listing all its original vertices $b+1$ times, with
the top vertex first in each listing. Each occurrence carries its
own copy of the higher tree at that vertex. The chain edges are all
$i$-comparisons. Each comparison between components goes from the
last occurrence in the parent chain to the first in the child chain.

We repeat this construction in each higher copy. At a vertex
shared with a lower skeleton we attach all lower edges to the first
occurrence of the vertex in the new chain. The recursion terminates
since the number of levels decreases. Copying the finite solution
gives a solution of the resulting nondecreasing comparison tree.
By hypothesis the expanded tree thus has a solution in $Y$.

At level $i$ each chosen bit can increase at most once along a
chain. Hence in each component there is a complete listing on
which all chosen tests of that level are constant. We keep this
listing together with its higher copies. Transitivity preserves the
comparisons between components. We then restore the higher trees in
the same way. If the representative of an attachment changes along
a higher chain, the old and new points agree on \emph{all} lower
tests. Thus every condition already restored is preserved. This
realizes the chosen finite list on the original tree. Since the
conditions are closed in the product over its vertices, compactness
gives a solution in $Y$. The converse follows by projection.
\end{proof}

\begin{lemma}[Stopping at an exact family]\label{lemma:stop}
In the compact setting of Lemma~\ref{lemma:normalize}, assume
computable nested finite lists exhausting each level, enforcing lower
agreement at higher indices, with computable joint cells and labels.
Let $U$ consist of the realizable nondecreasing comparison trees.
Then $U$ is regular. Suppose also we can enumerate checked regular
languages $L_\sigma\subseteq U$ with some finite union equal to $U$.
Then we can compute exact
families and their joint cells for arbitrary edge orders and agreements.
\end{lemma}
\begin{proof}
At precision $s$ compute the regular language $U_s$ of nondecreasing
trees feasible in the cells. From the leaves up, retain each joint vector
of the given label for which every child admits a retained vector including
the parent's bits at that edge index. Accept if the root retains a vector.

Order trees by equality of root labels and domination of the outgoing
branch sets at each index. This is a wqo by the skeleton argument above.
Assignments for $U$ and $U_s$ pull back under these maps by reflexivity
and transitivity. Each generator of the forbidden upset for $U$ fails
at some precision, since otherwise compactness on its finitely many
vertices would realize it. Finitely many generators suffice, so eventually
$U_s=U$ and in particular $U$ is regular.

Enumerate precisions and finite collections of certificates by total
encoding length, including all side certificates so that each check
terminates. Stop at the first verified inclusion
\[
                  U_s\subseteq\bigcup_\sigma L_\sigma .
\]
The finite cover hypothesis guarantees success. Since
$\bigcup_\sigma L_\sigma\subseteq U\subseteq U_s$, equality follows.
Lemma~\ref{lemma:normalize} now applies. We need no effective forbidden
basis, and equality of successive approximations alone would not suffice.
\end{proof}

\begin{prop}[Exact finite-sort families]\label{prop:finitetests}
Under the hypothesis of Lemma~\ref{lemma:finite}, one can compute
exact finite families for all finite-sort trees with arbitrary
edge indices in $\{1,\ldots,n\}$, including agreements, in either
slot convention.
\end{prop}
\begin{proof}
We construct finite approximations satisfying the hypothesis on adjacent
levels. At the indicated indices we enumerate increasing finite lists
of tests exhausting the grammar. For a high comparison with two slots
we use tests on either slot. Both a lower test on the product and its
complement are finite unions of boxes. Their factors are available at
the higher level since it contains the Boolean closure of every lower
level. We can compute the factors by the proof in \sect{laws} or find
them by enumerating boxes and checking equality of regular languages.
Adding these tests at successively higher indices enforces the required
implication. At fixed precision only finitely many additions are needed.

Automata compute the joint cells by erasure and projection.
Use as $L_\sigma$ any regular family of nondecreasing comparisons
with a passing certificate of Lemma~\ref{lemma:finite}. By the regularity argument
of Lemma~\ref{lemma:stop}, $U_s=U$ eventually, so $U_s$ itself
then has such a certificate. Thus Lemma~\ref{lemma:stop}
applies. The proof of the finite checker in \sects{table}{construct}
uses neither this proposition nor the stopping argument.
\end{proof}

For a regular family of unrestricted trees we can now test universal
feasibility by inclusion. A finite certificate records the lists, the
adjacent-level checks on joint cells, a table for their nondecreasing
language and the inclusion for the query.

\begin{example}[Moving a boundary]
The pairs $(a,\varepsilon)$ and $(\varepsilon,a)$ have the same
erasure. A comparison of the individual slots at index at least
two can detect their different supports. More generally, at a
vertex labeled $(m,\mu(\varepsilon))$ we may attach a branch with
all second slots forced empty. This branch tests just the first
slot even at the low indices, since the product with the empty
slot is the first slot. The observation will let us compare a
period at a high index and still impose independent low-index
demands on that same period.
\end{example}

\subsection{A common class after erasing the cut}\label{joint}

Fix $k\ge3$, $j=k-2$ and high indices $k-1,k$. Include emptiness
in the finite labels. For a finite list of
pairs of high profiles we ask for a tuple of realizers, one pair per
name, whose products all have group value one and belong to a common
$\sim_j$ class $e$. We also allow a pair $(R,\mathbf I)$ with $R$
on $1,k$ and $\mathbf I$ the profile with empty-word label and no
branches, realized only by $\varepsilon$. The empty list is vacuous.

For a nonempty list make one two-slot vertex per name and impose
erased agreement at $j$ from the first to every other vertex.
Lead into the first by a comparison at one from
$(\varepsilon,\varepsilon)$. This forces neutrality of every product,
without imposing neutrality on its factors. Attach arbitrary finite
demands of each profile at its vertex. On a high branch keep the
inactive label fixed throughout. We can use a constant inactive word
in one direction and project to the active slot in the other. For
$(R,\mathbf I)$ force the second slot empty throughout every branch.
Erasure on a low edge then reads exactly the active word, and the
higher edges compare that slot separately.

This is a regular family by finite marking of the names and slots.
Proposition~\ref{prop:finitetests} tests it even when indices decrease.
A joint tuple realizes every query. Conversely, the closed sets of
pair roots admitting each finite query have the finite intersection
property by combining demands at every vertex. Compactness gives one
tuple realizing all permissions in a common neutral class. Only the
labels of each query must lift. We need not name $e$ in the certificate.
For $E=e^\omega$, \eqref{eq:powers} gives $eE=Ee=E$ even if $e^2\ne e$.

\section{A finite test for all stream trees}\label{stream}

A state describes a period and the branches above its infinite
repetition. An exit serves one branch. For each finite list we need
one period serving all its requests, even those with repeated exits.

Here profiles use $I=\{k-1,k\}$ for $k\ge2$, with $\ell=k-1$,
and $I=\{1\}$ for $k=1$. Write $H=H_I$, $P^\bullet=\dem_{\{k\}}(P)$
and omit the index on the single list in $\rooted$.

\subsection{The certificate}

A certificate consists of finitely many states $(P,Y)$, with $Y$ a regular language
of $N$-labeled branches with incoming and internal indices $k$. Each state satisfies
\begin{equation}\label{eq:state}
      m_P\text{ nonempty},\qquad P\subseteq PP .
\end{equation}
The inclusion already forces $m_P^2=m_P$. For $k\ge3$ one joint test
of \sect{joint} covers the entire certificate, including $(P,\mathbf I)$
for each state. For $k=1,2$ each $P$ need only have a realizer.

Each state has finitely many exits to child states $(Q,Y')$. Put
$Z_Q=\rooted(\operatorname{Inf}(m_Q),Y')$. The requirements on an exit
and the tree language it serves are as follows.

\begin{itemize}
\item For $k\ge3$ the exit carries profiles $D,U,C,T_1,T_2,T_3,\Delta$ satisfying
\begin{equation}\label{eq:exit}
 D\to_\ell U,\quad C\to_\ell T_1,\quad Q\to_\ell T_2,\qquad
 P\subseteq U T_1 T_2 T_3 \Delta .
\end{equation}
 The pairs $(D,C),(T_3,\Delta)$ enter the joint test. The exit serves
 $\br_k(P) D^\bullet C^\bullet Z_Q$.
\item For $k=2$ the exit carries $D,U,T,\Delta$ with $D\to_1 U$,
$Q\to_1 T$, $P\subseteq U T \Delta$, requiring realizers for
$D,\Delta$. The exit serves $\br_k(P) D^\bullet Z_Q$.
\item For $k=1$ the exit carries a realizable $D$. The exit serves
$\br_k(P) D^\bullet Z_Q$.
\end{itemize}

The language $Y$ must be contained in the union of the exit languages at that state.
A chosen initial state $(P,Y)$ and a realizable stem profile $S$ certify the language
\begin{equation}\label{eq:lower}
           S^\bullet\rooted(\operatorname{Inf}(m_P),Y).
\end{equation}
Profile inclusions, arrows and coverage of $Y$ are regular inclusions.
Attach a finite certificate from \sect{profiles} for each realizability check.

For $k\ge3$ the four factors have the following root positions.
Here $J$ consists of the preceding blocks, $V$ is the common period
and $W'$ the child period.
\[
\begin{array}{c|cccc}
 \text{tree factor}&\br_k(P)&D^\bullet&C^\bullet& Z_Q\\ \hline
 \text{root placement}&\text{above }VJ& b&\alpha&(W')^\infty
\end{array}
\]
Only the first factor retains its incoming comparison. All children
of the last rooted tree must share the same $W'$.

\subsection{Soundness of the common period construction}

\begin{lemma}[One period for a list of exits]\label{lemma:list}
Give each request of index $i\ge2$ a block $L t R$ and write the
nonempty concatenation of the list as $F=J L t R J'$ at that
occurrence. Set $V=F^\omega$ and $Z=R J' F^\infty$. If the request
has a nonempty child idempotent $W'$ and $d\in W$ with
\[
 d\le_{i-1}L,\qquad W'\le_{i-1}t,\qquad Z\le_{i-2}(W')^\infty ,
\]
then at every such occurrence, with the same $V$,
\begin{equation}\label{eq:block}
                V^\infty\le_i VJd(W')^\infty .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:last} at $i-1$ we have $(W')^\infty\le_{i-1}tZ$.
Thus $Jd(W')^\infty\le_{i-1}JLtZ=F^\infty=V^\infty$.
Apply \eqref{eq:last} at $i$ with prefix $V$.
\end{proof}

If $P$ satisfies \eqref{eq:state}, every nonempty product of realizers
still realizes $P$ by \eqref{eq:profiles}, as does its factorial power
by closedness. Thus each such block is nonempty, even if a flank
is empty. With no high requests ($i\ge2$) we take $V$ to be the
factorial power of a state realizer. For a level-one exit and any
stream $y$, \eqref{eq:last} gives $V^\infty\le_1 Vy$ since
$y\le_0 V^\infty$. We use these conventions also in \sect{mixtures}.

Fix a state $(P,Y)$ and a finite list from $Y$. By induction on
maximum branch height we construct one nonempty idempotent $V$
realizing $P$ and serving the list above $V^\infty$. For $k\ge3$ fix a joint tuple
throughout and require $[V]=E=e^\omega$, using the state realizer in
class $e$ for the empty list. For each occurrence choose an exit and a
factorization. Apply induction once to \emph{all} children of its last
factor $Z_Q$. The resulting $W'$ realizes $Q$ and the entire last
factor is realized at $(W')^\infty$.

For $k\ge3$ take $b,\alpha,t_3,r$ from the joint tuple for
$(D,C),(T_3,\Delta)$. The arrows yield realizers $u,t_1,t_2$ of
$U,T_1,T_2$ with $b\le_\ell u$, $\alpha\le_\ell t_1$, $W'\le_\ell t_2$.
Use $(L,t,R,d)=(ut_1,t_2,t_3r,b\alpha)$ in Lemma~\ref{lemma:list}.
The block realizes $P$ by \eqref{eq:exit} and has class $eEe=E$
since each arrow comparison gives agreement at $j=k-2$.
Hence $[F]=[V]=[W']=E$, so $F^\infty\sim_j(W')^\infty$ by
\eqref{eq:powers}. Even for empty $J'$ we have $[J'W']=E$, whence
\[
 Z\sim_j t_3r J'W'(W')^\infty\sim_j(W')^\infty
                 \qquad([t_3r]E=eE=E).
\]
This verifies the tail hypothesis. For $k=2$ take realizers $b,r$
of $D,\Delta$ and use the arrows to obtain $b\le_1 u$, $W'\le_1 t$
with $u,t$ realizing $U,T$. Now $(L,t,R,d)=(u,t,r,b)$ gives a
block realizing $P$ and the tail condition is universal. No equality
of the group values of $b,r$ is needed.

In both cases $VJ$ realizes $P$. Attach the first branch above $VJ$,
realize the rooted demands at the factors of $d$ and multiply by the
last tree. Equation~\eqref{eq:block} and compatibility give the incoming
comparison and all internal ones. For $k=1$ attach the first branch
above $V$ and use the level-one step with $y=b(W')^\infty$ for a
realizer $b$ of $D$. Multiplying by the tree at a single stem realizer
now gives \eqref{eq:lower}.

\subsection{Completeness}

Conversely, let $x=s p^\infty$ be a root in $X$. We start the period in a maximal
class $e$ as in \sect{rotation} if $k\ge3$. Lifting the cut $s\cdot p^\infty$ through
any tree at $x$ gives \eqref{eq:lower} with $S=H(s)$ and initial state
\[
               (H(p),Y(p^\infty)).
\]
We consider all nonempty idempotents $p$ in this fixed class $e$ when $k\ge3$,
and all nonempty idempotents otherwise. The parameter set is compact. By compact
selection, finitely many actual states dominate all the states so obtained. We include
the initial state as well. Equation~\eqref{eq:profiles} gives \eqref{eq:state},
and $e$ remains maximal at every selected period when required.

For a selected period $p$ we lift the cut $p\cdot p^\infty$ down a
requested branch. The first factor belongs to $\br_k(H(p))$.
The first residual stream has the form $b f^\infty$ with $bf=b$
and $f$ a nonempty idempotent. Since $p^\infty\le_k b f^\infty$,
for $k\ge2$ we obtain $b f^\infty\le_\ell p^\infty$.

\begin{itemize}
\item For $k\ge3$, Lemma~\ref{lemma:alignment} gives an exit with the full
profiles of $b,u,\alpha,t_1,t_2,t_3,r$ in \eqref{eq:exit} and child period $g=\beta
\alpha$. Lifting $b f^\infty=b \alpha g^\infty$ down the rest of the
residual tree gives precisely the three remaining tree factors. The product
condition follows from \eqref{eq:profiles} and $u q r=p$. Both pairs have
class $e$ and neutral product since $p$ is idempotent.
\item For $k=2$, \eqref{eq:rotate} gives the full profiles of $b,u,q,r$ and child period
$f$. We obtain the arrows from $b\le_1 u,\ f\le_1 q$, and we have $u q r=p$. Lifting $b\cdot
f^\infty$ gives the remaining factors.
\item For $k=1$ the last cut suffices, with only the profile of $b$ and child period $f$.
\end{itemize}

It remains to show that finitely many exits suffice. For a fixed selected parent we
consider all tuples of words satisfying the displayed factorizations, comparisons,
class conditions and idempotence in the relevant construction, independently of the
requested tree. Since nonemptiness is clopen, these tuples form a closed subset of
a compact product. We can thus select finitely many actual tuples dominating all the
others on the indicated profiles, the child profile and its stream branch language.
A dominating tuple still serves the requested tree, since it preserves all labels
and permits all the tree factors. Its own arrows and product are valid.

We replace the child by a dominating selected state. Enlarging the source of an
arrow preserves the arrow, and enlarging the child language still allows the exit
to serve the tree. This gives a finite certificate for all trees at $x$.

Finally, compact selection applied to $(\nu(x),Y(x))$ for
$x\in X$ yields finitely many such certificates covering
every realizable tree. Their initial phases may differ.

\subsection{Exact tests and pointlike sets}\label{exactstream}

For any finite set of positive stream indices enumerate tests by
\sects{logic}{compact}, adding both polarities of each lower bit
at every higher index. At precision $r$ compute the realized joint
cells by \eqref{eq:linked}. Density gives the same pairs on $X$.
For a single level with list $\mathcal F_r$ these are
\[
 \mathcal V_r=\{(\nu(x),\{\varphi\in\mathcal F_r:x\in\varphi\}):x\in A^\omega\}.
\]
Use \eqref{eq:lower} as the checked languages of Lemma~\ref{lemma:stop}.
The finite selection above supplies their finite cover. This computes
exact tests and all pairs, including for agreement trees, independently
of any particular covering query.

Let $r$ be any successful precision. A nonempty set of labels
$D\subseteq N$ is pointlike for $B_k$ if every finite family of $P_k$
tests admits representatives of all the labels with a common truth
vector. By compactness and density, this means that one $\sim_k$ class
of $X$ meets all their fibers. By exactness, the condition amounts to
\begin{equation}\label{eq:pointlike}
             \exists T\quad \forall a\in D\quad (a,T)\in \mathcal V_r.
\end{equation}
For a positive star the center vector need only be included in each
leaf vector. We use both versions for arbitrary sublists below.

\section{Chains, optimal separators and sufficient coordinates}\label{costs}

Exactness and effective operations on tests suffice for covers,
chains and Boolean input counts. Minimizing group order also requires
deciding admissibility. These arguments apply to all three signatures.

\subsection{The smallest cover}\label{covercost}

We project the exact structure to the joint membership labels
of $K,L_1,\ldots,L_d$. Even a vector attained only outside
$K$ may witness an intersection with an obstacle, so we retain
every realized vector. Let $D(v)$ be the language defined by
the conjunction of the true tests at $v$ in the positive case.
In the Boolean case we include the negations of the false tests
as well. Thus $D(v)$ selects an upper cone or a single cell,
respectively. For every vector attained in $K$ we define
\[
             I(v)=\{i\in\{1,\ldots,d\}:D(v)\cap L_i=\varnothing\}.
\]
We compute this set from the obstacle labels on the cone
or cell. A set $J$ of obstacle indices is a hitting set
if $J\cap I(v)\ne\varnothing$ for every such $v$.

\begin{prop}[Minimum cover size]\label{prop:covercost}
For either class the least cardinality of a cover is the least
size of a hitting set. Both quantities are infinite if some
$I(v)$ is empty, and zero when $K$ is empty. A minimizing cover
can be computed in the original signature.
\end{prop}
\begin{proof}
For every sublist $J$, covering is possible exactly when $J$ hits
every $I(v)$. Indeed, a miss gives a star with center in $K$ over
$v$ and one leaf in each $D(v)\cap L_i$, $i\in J$. Exactness lifts
its labels to $X$, contradicting any cover by Proposition~\ref{prop:star}.
Conversely, assign each such $v$ an index in $J\cap I(v)$ and unite
the languages $D(v)$ assigned to each used index. The unions avoid
their respective obstacles and cover $K$ in at most $|J|$ sentences.

Any cover of size $t$ chooses at most $t$ avoided indices, one per
member, and works for that sublist. Thus enumeration of hitting sets
and the preceding construction give the optimum. We use the original
tests, translating marked products by Proposition~\ref{prop:logic}.
The empty sublist works exactly for empty $K$.
\end{proof}

The bound $d$ on a finite answer is sharp even on a binary alphabet.
For $d\ge2$ let $u_1,\ldots,u_d$ be distinct binary words of length
$\lceil\log_2 d\rceil$. Put $x_i=u_i b a^\infty$,
$K=\{x_1,\ldots,x_d\}$ and $L_i=K\setminus\{x_i\}$. Each cover
member can contain at most one point of $K$. Conversely the scattered
subword test for $u_i b$ selects just $x_i$ within $K$. Its last
marker must be at or before the last $b$, so the markers occupy the
entire prefix $u_i b$ in any match. These $d$ tests work at every
positive level in all signatures of Theorem~\ref{thm:transfer}.

\begin{example}[An exact structure with three labels]\label{ex:threecells}
Return to the cover of the binary space from \sect{intro}.
Label its two constant streams by $A_0,B_0$, respectively, and
every other stream by $C$. With order and any group basis,
the two level-one occurrence tests already give an exact
family for all trees. Their vectors at the three labels are
$10,01,11$. Only the two comparisons towards $C$ can cross
labels. To verify sufficiency we construct representatives
simultaneously for all these comparisons.

In $W$ put $p=a^\omega$, $q=b^\omega$, and in $X$ put
$z=(pq)^\infty$. The group images of $p,q$ are the identity, so
$\varepsilon\le_1 p$ and $\varepsilon\le_1 q$. Multiplication
gives $p\le_1 pq$ and $q\le_1 pq$. The comparison at zero on
streams is universal. Applying Lemma~\ref{lemma:last} twice,
using $pqz=z$, gives
\[
       a^\infty=p^\infty\le_1 z,\qquad
       b^\infty=q^\infty\le_1 z .
\]
Both occurrence tests hold at $z$, so its label is $C$. Assign
these same three points at every vertex of the respective label.
This realizes every tree allowed by the vectors, even if two
occurrences of a label have quite different children. In contrast,
the ordinary candidate $(ab)^\infty$ for $C$ would fail the first
comparison with parity predicates, since it has no $a$ at an odd
position.

Let $K$ be the full space and $L_1,L_2$ the singleton fibers
of $A_0,B_0$. For positive covering the three avoidance sets, in
label order, are $\{2\},\{1\},\{1,2\}$. Both indices are forced.
Assigning $C$ to index two gives the occurrence test for $a$
at that index and the occurrence test for $b$ at index one.
For positive separation of the $C$ fiber from the constants,
the cone of $11$ alone suffices. Reversing that query fails
by either comparison to $z$. Complementing the test for both
letters gives a Boolean separator in the reverse direction.
One positive input is optimal there since neither constant
Boolean function separates two nonempty languages.
\end{example}

\subsection{One automaton for every chain length}

Let $\beta:A^\omega\to D$ be any finite labeling with regular fibers,
possibly coarser than $\nu$. A nonempty string $a_1\cdots a_d$ over
$D$ is a chain if for every finite list of positive tests there
are ordinary words of the corresponding labels whose truth vectors
increase along the string. Equivalently, we require
\[
   \exists x_1,\ldots,x_d\in X\qquad
   \beta(x_i)=a_i\ (1\le i\le d),\qquad
   x_1\le_k\cdots\le_k x_d .
\]
One implication follows by compactness and the other by density in the
finitely specified clopen cells. For the ordinary first-order chains
of~\cite{PPZ}, one may equivalently bound the quantifier rank. Indeed,
at fixed rank over a finite signature there are only finitely many
types, obtained by recording atomic diagrams and the sets of possible
types after the next move. Conversely, every finite list has a common
rank bound. For an infinite predicate signature this particular finite
enumeration requires a bound on the coordinate as well.

A single nondeterministic finite automaton recognizes all these chains.
It has a fresh nonaccepting initial state and an accepting state for
each realized pair of a label and a vector. On the first letter it
may enter any pair carrying that label. On each subsequent letter it
may enter any pair with the new label whose vector contains the old
one. If we refined the labeling to compute the tests, all refinements
are allowed at each step. Exactness for paths proves the assertion
for every length. In the mixed problem, restricting trees to paths
similarly allows an edge index and kind between successive labels.

The alternating-pair test likewise admits a finite description. For
nonempty sets of labels $D_1,\ldots,D_a$ and $b$ chosen test bits, we
repeat a listing of the sets $b+1$ times. If the automaton accepts the
resulting path, the bits are constant throughout one complete listing. For
an exact family, acceptance is therefore equivalent to the existence of
one full agreement class meeting all these regions. To see why repetition
matters, consider two disjoint increasing chains labeled $a,b$ and $b,a$,
respectively. Both $ab$ and $ba$ occur, whereas $aba$ does not.

\subsection{The least number of positive inputs}\label{optimum}

A Boolean separator of $K$ from $L$ has the form
$F(\varphi_1,\ldots,\varphi_m)$ with $\varphi_i\in P_k$ and
$F:\{0,1\}^m\to\{0,1\}$. We count distinct positive inputs,
allowing an arbitrary finite formula for each. Constants cost
zero. The alternation measure we use is related to the difference
hierarchy~\cite{CPP} and to the choice of initial bit in~\cite{L}.

We order the distinct truth vectors of an exact finite structure
by inclusion, retaining all labels over each vector. If both
regions occur over one vector, the agreement obstruction rules out
a Boolean separator. Otherwise we prescribe $1$ on vectors from
$K$ and $0$ on vectors from $L$, leaving the others unconstrained.
For $b\in\{0,1\}$ let $d_b(v)$ be the largest number of changes
in a sequence obtained by starting with $b$ and reading the
prescribed bits along an increasing chain of constrained vectors
at or below $v$. The empty chain contributes zero. We put
$m_b=\max_v d_b(v)$, with the empty maximum equal to zero.
\begin{prop}[Optimal Boolean input count]\label{prop:budget}
For consistent demands the optimum equals $\min(m_0,m_1)$.
There is an optimal list of nested positive languages, with the
separator obtained by toggling the initial bit for each true input.
\end{prop}
\begin{proof}
For the lower bound, let a separator use $m$ positive tests, possibly
outside the computed family, and let $b=F(0,\ldots,0)$. On a chain
contributing to $d_b(v)$ we choose at each constrained vector a label
witnessing its demand. Exactness lifts this \emph{labeled path} to
$X$. The lifted points may have different finite vectors. Nevertheless,
the prescribed output bits are unchanged, since the separator and both
regions extend to clopen sets. Starting at zero, each input bit of the
separator changes at most once along the lifted path. Every change in
the output requires a change in some input, so $m\ge m_b$.

For each $b$ compute $d_b$ in one pass through a linear extension.
Put $t=\max(\{0\}\cup\{d_b(u):u<v\})$. At a free vector set
$d_b(v)=t$. At a constrained vector of bit $c(v)$ set
\[
            d_b(v)=t+[c(v)\ne b\mathbin{\oplus}(t\bmod 2)] .
\]
Every chain with $t$ changes ends at the displayed parity, including
the empty chain when $t=0$. Appending $v$ to a shorter count gains
at most one and cannot improve the result. Thus $d_b$ is increasing
and toggling $b$ exactly $d_b(v)$ times meets every demand.
For $1\le h\le m_b$ express the upset $d_b\ge h$ as the disjunction,
over its minimal vectors, of conjunctions of their true tests.
These nested inputs for the better initial bit attain the bound.
\end{proof}

\begin{example}[Arbitrarily many inputs over any group basis]\label{ex:runs}
For $i\ge1$ let $D_i=(b^+a^+)^{i-1}b^+a^\infty$ and put
$D_0=\{a^\infty\}$. These are regular languages with exactly $i$
runs of $b$'s. For $0\le i\le m$ prescribe acceptance on the even
regions and rejection on the odd ones. Over order with any group
basis the optimum at level one is $m$.

Indeed, let $z=b^\omega a^\omega$ in the finite sort. The compact
points $x_i=z^i a^\infty$ belong to the corresponding clopen $D_i$
by approximation by positive factorial powers. Since $\gamma(z)=1$,
we have $\varepsilon\le_1 z$, whence $x_i\le_1 x_{i+1}$.
The output changes $m$ times. Conversely the scattered tests for
$(ba)^h$, $1\le h\le m$, detect at least $h$ runs on these regions,
so even parity gives a separator.

With the trivial basis one can use the ordinary witnesses
$(ba)^i a^\infty$. One even obtains the same lower bound for
the simpler problem in which $D_i$ is replaced by the singleton
$\{b^i a^\infty\}$ and the positive inputs just count $b$'s up to
each threshold. A single inserted $b$ can change a prefix coordinate.
The use of entire runs in the first construction allows the two
lengths in a pair of runs to grow until the insertion preserves
any prescribed finite list of coordinates.
\end{example}

\subsection{Minimizing the group and the formula bound}\label{mincoord}

For a fixed labeling, signature and collection of permitted
levels as in Theorem~\ref{thm:mixed}, let $U(\mathcal G)$
be the language of all feasible trees, including those with
agreement edges. We compare languages on the \emph{given}
labels throughout, projecting away any refinement introduced
by the algorithm. We call a coordinate $\theta$ sufficient
if the subbasis generated by its fibers yields this same tree
language. Its order is the cardinality of its image.

\begin{prop}[Effective minima]\label{prop:coordinates}
Suppose we have a decision procedure for \eqref{eq:neutral} on
regular languages over $A$, an exact finite structure for the full
problem and an algorithm computing such a structure for each single
admissible coordinate. Then we can compute a sufficient coordinate
of minimum order. For length residues one can compute a least
sufficient modulus. For a fixed coordinate the least common total
quantifier bound per prenex test is computable whenever an exact
family is known.
\end{prop}
\begin{proof}
The order of the product of all coordinates in the exact
families is an upper bound on the minimum. Indeed, the
full comparisons imply those for the product, which in turn
imply those for the finite lists. The same inclusions hold
for agreements. By exactness the two extreme tree languages
coincide, so the intermediate language coincides with both.

We now enumerate group tables in order of increasing size. For
each generating assignment $\theta$, the admissibility test of
\sect{logic} retains it precisely when \eqref{eq:neutral} fails
on $A^*\setminus\theta^{-1}(1)$. For every retained assignment
we compute its regular tree language and compare it with
$U(\mathcal G)$ by mutual inclusion. The first equality gives
the minimum. Whenever equality fails, a tree in the difference
witnesses insufficiency. A coordinate of $\MOD$ factors through
a cyclic length counter, so all letters have the same image.
On a nonempty alphabet this image generates a cyclic group
whose order is the least counting modulus of the coordinate.
Equivalently, we can test positive integers in increasing order
up to the least common multiple of the moduli in the families,
taking the empty least common multiple to be one.

For a fixed coordinate each signature is finite. At budget $r$ we
use canonical variable names and enumerate all permitted quantifier
prefixes of length at most $r$, with one matrix per Boolean truth
table on the available atoms. Tests at different levels must be
evaluated on the same word. We therefore compute the joint cells
by automata. A track for a free variable has exactly one marked
position. Complements are relative to valid assignments, and we
project a quantified track from valid assignments. Finite automata
can read a group state, a successor pair and the first position.
Starting at $r=0$, we increase the budget until the resulting
tree language equals the one computed for the coordinate. The
search stops by the time every sentence of an exact family has
an equivalent prenex representative within budget. By definition,
equality is necessary and sufficient at each budget.
\end{proof}

For the empty alphabet the minimum order and modulus are one and
the quantifier bound is zero. We can also minimize lexicographically
by first minimizing the order and then comparing the optimal
quantifier bounds for all sufficient assignments of that order.
If we seek only a particular separator or cover, sufficiency for
every tree may require a larger coordinate than necessary.

\begin{example}[A sharp modulus for two labels]\label{ex:mod}
Give one label to $x=(a^{t-1}b)^\infty$ and the other to its
complement, for $t\ge2$. At level one with order, a modulus $m$
is sufficient for the full $\MOD$ tree problem exactly when $t\mid m$.
To see necessity take $t\nmid m$ and delete the first $m$ letters
of $x$. The new stream differs from $x$ but has precisely the
same decorated scattered subwords modulo $m$. Its decoration is
a suffix of a purely periodic decoration in which each occurring
symbol recurs infinitely often. A single agreement edge between
the different labels is therefore possible. Modulo $t$ the test
for a letter at a forbidden residue is positive and defines the
complement, so full agreement is impossible.

For sufficiency the violation test rules out every comparison
from the complement to $x$. In $X$ the point $a^\omega x$ belongs
to the complement, and $x\le_1 a^\omega x$ for the full basis by
neutrality. Thus these two representatives realize every remaining
tree simultaneously by using one fixed representative per label.
The violation test is available whenever $t\mid m$. In particular
the smallest sufficient modulus can grow without any increase
in the number of external labels.
\end{example}

The case $t=2$ also explains why Proposition~\ref{prop:coordinates}
needs an admissibility test. For any odd prime $p$, start with
$a\mapsto1,\ b\mapsto-1$ modulo $p$, then consider the larger basis
obtained by adjoining length parity. In both bases the same positive test
detects a violation of the rules that $a$ may occur only at residue
zero and $b$ only at residue one modulo $p$. These rules force
$(ab)^\infty$. As above, $x$ and $a^\omega x$ realize every tree
allowed by this one bit in either basis. Yet the minimum order falls
from $p$ to two. Every nontrivial coordinate in the first basis is
a quotient of the prime cycle and hence has order $p$. Parity suffices
in the second, and the trivial coordinate cannot distinguish $x$ at level one from
$(ba)^\infty$. Thus even identical exact tests and label vectors can
hide arbitrarily different minima.

\subsection{Transfer along a code and proof of the main theorems}\label{conclusion}

\begin{lemma}[Transfer along a code]\label{lemma:code}
Suppose a code sends each labeled stream into its corresponding
regular valid fiber over a finite alphabet. Assume that these fibers
are effectively given and disjoint, and that positive tests pull back
effectively at their own levels. For each finite list $\Phi$ of
original positive tests suppose there is one label-preserving map
$g$ from valid codes to streams and, for each $\varphi\in\Phi$, a
positive test $\widehat\varphi$ of its level such that on every
valid $z$, $z\models\widehat\varphi$ exactly when $g(z)\models\varphi$.
Then exact families for the coded labels pull back to exact families.
\end{lemma}
\begin{proof}
Give invalid codes a separate label. In a solution for the pulled-back
lists, choose one ordinary representative of the joint clopen cell at
each vertex. Coding them gives a finite solution in the valid fibers.
Exactness lifts the coded labels. For any finite original list over
all edge levels, approximate these compact points within their valid
fibers, preserving the translated bits. Applying $g$ realizes
that list on ordinary streams, including all agreements. Compactness
over the vertices gives a full solution. Projection gives the converse.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:transfer} and~\ref{thm:mixed}]
For order take the families of \sect{exactstream} and, for mixtures,
Propositions~\ref{prop:two} and~\ref{prop:three} in \sect{mixtures}.
For either successor signature use the window code of \sect{successor}.
Its projected basis has the original oracle by \eqref{eq:codedneutral}
and is a single finite coordinate whenever the original basis is.
The linked-pair calculation there preserves labels under expansion.
Lemma~\ref{lemma:padding} thus supplies both hypotheses on tests in
Lemma~\ref{lemma:code}, using the same expansion $\gamma_d$ throughout
each finite list. Automata compute all realized pairs after pullback
and projection to the input labels.

Proposition~\ref{prop:covercost} gives minimum covers, hence separators
and definitions. Propositions~\ref{prop:budget} and~\ref{prop:coordinates}
give the other minima. We minimize the prenex budget anew in the original
signature since substitution for tags may increase the number of variables.
\end{proof}

\section{Finite comparison trees with a movable cut}\label{table}

We now prove Lemma~\ref{lemma:finite}. A row describes one word and
all the branches it may serve. When we split $uv$ under several targets,
each target may have its own cut, but the pair of source rows must work
for the entire list. Inserting a middle factor will likewise require
one comparison into the entire old forest.

Several products can give the same row yet differ in group value.
A regular trace over $A$ records these values after erasing the tags.
Proposition~\ref{prop:prescribed} realizes a whole request at any
prescribed value in the closed trace image. Grades make the recursion
in that proof well founded. For existence we bound the corrections
at limits of products independently of the auxiliary monoid
(\sect{enlarge}), encode permissions by templates (\sect{templates})
and choose widths and grades together (\sect{construct}).
The checker needs no prior bounds or tests of convergence.

\subsection{Words, labels and grades}

The space of one-slot words is $W$. For two slots we take the closed subspace of the
profinite monoid over $A\times\{1,2\}$ consisting of words with nondecreasing tags.
Projection and concatenation of tagged words identify this space with $W\times W$,
by continuity and density of ordinary words. A product is valid when its tags remain
nondecreasing. The ambient finite label monoid records validity, the support (the
set of occupied slots) and the two finite labels. Invalid words map to a zero. For
one slot we record nonemptiness. We may guess refinements and then project to the
requested coarser labels. On valid words we denote the group image after erasure
by $\gamma$. Every consecutive subproduct of a valid product is valid.

In the tagged case, low edges of indices $\le j$ compare erasures. By approximation
with ordinary words, any cut of the erasure of a given tagged word lifts to a cut
of the word itself, even with a specified erased letter. On high edges of indices
$>j$ we lift cuts in the two slots separately. Since these indices are at least
two, each split factor preserves emptiness in each slot. We thus obtain a valid
tagged cut with the original support on each side. Comparisons respect products
whenever the products at both endpoints are valid. A positive comparison still
implies agreement one index lower, even at the change of convention.

A tagged word with valid square occupies at most one slot. To apply
\eqref{eq:insertion} at a high index we require the inserted root to have the
same support. At the change of convention this makes comparison on erasures a
comparison in the occupied slot. Above that index we use the slot comparisons
directly. At low indices we apply \eqref{eq:insertion} on erasures. The complete
words at the vertices must be valid. A sandwich of the two source words used
only to prove a low inequality need not be a valid tagged product.

A justification for a row may require another branch in the same table. To
ensure that the recursion descends even when a row cites itself, we annotate
requests with nonnegative integer grades. The recursive definition begins
at $n+1$ and ends with $1$-requests, which describe whole trees.

\begin{itemize}
\item An $(n+1)$-request is a label. For $1\le i\le n$, an $i$-request has a nonempty
rooted skeleton of $i$-edges, a local $(i+1)$-request at each vertex sharing that
vertex as root, and a grade $h_i\in\mathbb N$ at the overall root. An $i$-branch
omits this last grade. A vertex reached by index $i$ therefore carries grades only
above $i$. Realization ignores grades.
\item A transfer preserves shape, labels and edge indices. At $n+1$ it is equality.
At $i$ every local higher request must be transferred recursively. In addition either
all higher grades everywhere agree and $h_i$ does not increase, or the vector $(\max
h_n,\ldots,\max h_{i+1})$ over the entire request decreases strictly in lexicographic
order. In the latter case $h_i$ may be reset. Transfer of an $i$-branch requires only
the local higher transfers.
\item A row $r$ has a valid label $m_r$, root vector $(h_n,\ldots,h_1)$ and a regular
language $L_i(r)$ of graded $i$-branches for each $i$. It supports all requests with
that root data and arbitrary finite lists of permitted children. Each table specifies
a finite alphabet of grades. Write $\odot$ for products on identical shapes, indices
and grades, multiplying labels and rejecting invalid vertex products.
\end{itemize}

\subsection{Trace automata and local rules}

A proposed table has finitely many named rows. Two rows with
identical labels, vectors and branch languages may produce
their group values in different ways. We give each row a
finite, possibly empty, list of generator justifications. Each
justification carries a regular \emph{tag} over $A$. For an atom
$c$, either the empty word or a single possibly tagged letter,
the tag consists of its erasure alone. For a promotion from a
row $s$ with an earlier vector, the tag is the trace $V_s$. For
an insertion from an earlier vector, it is $\{\varepsilon\}$.
We compute the traces in increasing lexicographic order of the
root vectors, starting the comparison at the highest index.

At a fixed vector, the rows with that vector and a fresh initial state
form the state set of an automaton. Each generator with output $b$ gives
an edge bearing its tag from the initial state to $b$. The same tag
labels edges from $x$ to each row $r$ at this vector satisfying
\begin{equation}\label{eq:trace}
       m_r=m_xm_b,\qquad L_i(r)\subseteq L_i(x)\odot L_i(b)
              \quad(1\le i\le n).
\end{equation}
The trace $V_r$ consists of the concatenated tags along paths ending at $r$ and using at
least one edge. Replacing each tag by a fresh copy of its automaton shows that $V_r$ is
regular. A trace word records a group value and need not carry label $m_r$.

Once the traces are known, we call $r$ \emph{neutral} if \eqref{eq:neutral} holds
for $V_r$. Let $U$ be the regular language of $1$-branches supported by a neutral
row after restoring some $h_1$. We can now state the conditions on the generators
and the query. These conditions may refer to any vector in the table.

\paragraph{Atoms.} The label must be that of the atom. Feasibility of each permitted
branch of incoming index $\ge2$ from the atom reduces to the finitely many possible
taggings. On low edges one may retag the same erased atom, on high edges the tagging
is fixed. In one slot it stays fixed. These are finite-state feasibility tests. The
empty atom requires $L_1(r)\subseteq U$. A letter of erasure $a$ requires
\begin{equation}\label{eq:atom}
           L_1(r)\subseteq U\odot C_a\odot U .
\end{equation}
$C_a$ consists of trees labeled by single-letter taggings of $a$, allowed to change
on low edges and fixed on high edges, with any root tagging. For one slot it is the
constant-letter tree. The middle \emph{root} may change tag relative to the
generating atom because its incoming edge has index one.

\paragraph{Promotion.} The new row keeps the earlier label, strictly increases the
root vector lexicographically and takes sublanguages at every index.

\paragraph{Insertion at $i$.} This justification uses a neutral earlier row $s$ with
$m_s^2=m_s$ and
\begin{equation}\label{eq:splitold}
            L_t(s)\subseteq L_t(s)\odot L_t(s)\quad\text{for all }t.
\end{equation}
The label and higher root grades stay fixed, $h_i$ increases strictly and lower root
grades may be reset freely. Outside $i$ the permissions shrink or stay unchanged. At
$i$ a regular language $Z$ of graded $i$-branches must satisfy
\begin{equation}\label{eq:splitnew}
             L_i(r)\subseteq L_i(s)\odot Z\odot L_i(s).
\end{equation}
At a high tagged index every middle root in $Z$ must have the support of $m_s$. For
$i=1$ the condition is $Z\subseteq U$. For $i>1$ the following join must be possible
for \emph{every} $D\in Z$ and every request $R$ supported by $s$.

\begin{itemize}
\item The new root is the root $b$ of $D$. It retains $D$ and receives grades $i$ through $1$.
\item An edge $b\to w$ of index $i-1$ leads to the old root $w$ of $R$. It retains
its grades $\ge i$ and its branches of indices $\ge i-1$, even when this list is
empty.
\item The remaining branches move to $b$, allowing a transfer of each. Some choice of
supplied grades and transfers must make the joined request supported by a neutral
row.
\end{itemize}

\paragraph{Query.} Every input tree must admit a grading supported by a row with
nonempty trace.

\paragraph{Deciding the checks.} The join condition reduces to inclusion of regular tree
languages. A distinguished edge encodes the input pair on the joined shape. At $b$ the indices
$\ge i$ identify the original branches of $D$ and those $<i-1$ identify the moved branches.
The old missing grades are determined by $s$. A tree automaton guesses the output annotations
from the finite table and checks transfer using subtree maxima, equality flags and the local
recursion. Projection removes the guesses, and inclusion tests whether all input pairs are
covered. For the query, the same operations erase grades and test inclusion of the input
family. The remaining checks use the regular operations of \sect{profiles}. Thus the trace
computation never depends on a side condition whose truth in turn depends on the traces.

\section{Soundness of the finite table}\label{sound}

An insertion contributes only the empty word to a trace. We must
realize all its branches at one neutral root even when their middle
factors differ.

\begin{prop}[Prescribed root value]\label{prop:prescribed}
Every request supported by a passing row $r$ is realizable with its root at \emph{any
prescribed} erased group value in $\gamma(\overline{V_r})$. This includes the value
one at every neutral row by \eqref{eq:compactN}.
\end{prop}
\begin{proof}
We assign a weight to each request and argue by induction on this weight. Let
$W_{n+1}=0$. At index $i$ each vertex of the skeleton receives the weight $W_{i+1}$
of its local higher request. Let $A_i$ be the largest multiset of these weights
along any path starting at the skeleton root, including the root. We put
\[
           W_i=(A_i,\max h_n,\ldots,\max h_{i+1},h_i)
\]
and order the tuples lexicographically. We compare finite multisets by multiplicity at the
greatest element where they differ. This gives a well-order, since each multiset represents a
sum of descending ordinal powers of $\omega$ with the order ranks of its entries as exponents.
Replacing one entry by finitely many strictly smaller ones decreases the multiset.

Transfers never increase $W_i$. This follows by induction on the local comparisons
and then by the two grade clauses. Copying sibling branches with identical shape and
grades leaves the maxima unchanged, regardless of labels. Deleting branches cannot
increase them. Reversing a promotion decreases the weight at the highest changed
root grade and hence at every lower index, since each path contains the root. This
explains the use of paths and of separate maxima over the entire request.

In the induction on $W_1$, we first prove the assertion at the current weight
for each generator and the group value of any finite word in its tag.

\smallskip
\noindent\emph{Atoms and promotions.} For an atom the tagging check gives the
higher branches. Each stripped $1$-branch in $U$, with its grade restored, has
smaller weight since every path has lost the original root. By induction it admits
a realization at group value one. In \eqref{eq:atom} we place the middle tree of
tagged single letters between the two realizations and multiply at each vertex. The
output labels ensure validity. The marked-cut characterization of \sect{compact}
gives the incoming comparison on erasures, and the unmarked assertion handles the
empty atom. For a promotion, strict descent allows us to use the earlier row.

\smallskip
\noindent\emph{Powers of a common root.} To handle insertions we first show how to realize
old branches above powers of a single word. By \eqref{eq:splitold}, any old branch splits
on its own shape into any positive number of old factors. For each requested branch
we fix one splitting for every positive exponent. There are only finitely many factor
labelings on its fixed shape and grades, so we can request all of them as siblings at
one old root. A realization at $w$ then gives the branch above $w^a$ for every positive
$a$ by multiplication in order. Taking limits for $a=t!$ or $t!+1$ gives the branches
above $w^\omega$ or $w^{\omega+1}$. The final labels and the idempotent root label ensure
validity of all products. The extra copies leave the relevant maxima unchanged.

\smallskip
\noindent\emph{Insertion at one.} Each new $1$-branch splits according to
\eqref{eq:splitnew}. After restoration of a grade, its middle has smaller weight
because it has lost the root. It can therefore be realized at the identity. We collect
the two flanks of each split and all other branches in one old request, including
the copies needed for powers. The root grade has decreased and the higher data agree
up to copies. Induction thus gives a realization at some $w$ of group value one.
For each middle root $v$ we have $v\le_0 w$ on erasures. By \eqref{eq:insertion} we
can multiply the flank realizations above $w^\omega$ on either side of the middle
and use the common root $w^{\omega+1}$ for these and all other branches.

\smallskip
\noindent\emph{Insertion at $i>1$.} If there are no $i$-branches, we reverse the
vector change as for a promotion and use the old row at the identity. Otherwise,
we number the $i$-branches $1,\ldots,t$ and split branch $a$ over
\[
          L_i(s)^{\odot a}\odot Z\odot
            L_i(s)^{\odot(t-a+1)}.
\]
We arrange the factors in $t$ columns. For branch $a$,
column $a$ contains the middle and its two adjacent flanks.
Each remaining column contains one of the other factors,
in order. For three branches, for instance, we obtain
\[
\begin{array}{c|ccc}
 &1&2&3\\ \hline
 1& LZL&L&L\\
 2& L&LZL&L\\
 3& L&L&LZL
\end{array}
\]
where $L$ denotes an old factor from $L_i(s)$ and $Z$ a middle
factor. Each branch of a different index also splits into $t$ old
factors. In each column we collect all the old factors, with the
copies needed for powers, in a single old request. The join test
attaches this entire request to the designated middle.

We verify that the join decreases the weight. At the new root $b$ the local $i$-weight
is strictly smaller than at the original root, since every path of the middle has
lost that parent. At the retained root $w$ it is strictly smaller as well. Deleting
paths cannot increase their maximum, copies preserve the higher maxima, and $h_i$ has
decreased. At $i-1$ each path replaces the original root entry by these two smaller
entries, or just the first for a truncated path. All its other entries come from an
original path. Thus the weight at $i-1$ decreases. At every lower index the root
entry decreases strictly, while transfers weakly decrease all moved entries.

Induction therefore gives a realization of the joined request at the identity. We
also use $b,w$ for the resulting words in the column. Since $b\le_{i-1}w$, both have
group value one. Agreement at lower levels makes every moved branch available at
$w$. We may restore its original grades since realization ignores them. At a high
tagged index the prescribed support condition permits \eqref{eq:insertion}. At a
low index we apply it on erasures. As before, the designated branch uses the flanks
at $w^\omega$ on either side of $b$, and the other factors use $w^{\omega+1}$, the
column root. Multiplying the columns gives the original request with root label
$m_s^t=m_s$ and group value one, as required by the insertion tag.

\smallskip
\noindent\emph{From generators to paths.} We can now split a supported request
backwards along any finite path by \eqref{eq:trace}. Each generator request
retains the original shape and grades, so the generator assertions just proved at
this weight apply. Multiplying their realizations in order yields a realization
at the group value of the trace. For a prescribed value in the closed image we
pass to a limit on the fixed finite set of vertices. All labels and comparisons
persist. Thus we need no induction hypothesis at equal weight.
\end{proof}

\section{A stage bound independent of the auxiliary monoid}\label{enlarge}

For the converse, suppose every tree in the query is realizable. We
seek a single finite table passing all the checks. Its grades count
the corrections to permissions at limits of products. The size of the
auxiliary finite data will depend on the widths of several trees, so we
need a bound on the number of corrections independent of these data.

Let $B$ be a finite monoid and $D$ a finite compatibly ordered monoid. Let $P$
map the compact space of valid words of \sect{table} into $D$. We assume that
$P$ is multiplicative on valid products and that each condition $d\le P(x)$ is
closed. Preservation of the identity is unnecessary. For a compact family $F$
of pairs $(x,b)$, let $R_0$ be the closed relation generated under nonempty
valid products, limits and decreases in $D$ by the triples
\[
            (x,b,E),\qquad (x,b)\in F,\quad E\le P(x).
\]
We generate $R_{t+1}$ in the same way from $R_t$ together with the elements
\begin{equation}\label{eq:enlarge}
        (p,b,E P(p) E)\quad\text{for }(p,b,E)^2=(p,b,E)\in R_t .
\end{equation}
We may allow decreases in $B$ for a compatible order there. In all these relations $E\le
P(x)$ by monotonicity, closedness and idempotence in \eqref{eq:enlarge}. Since
validity is clopen and multiplication continuous, closed generation amounts
to taking the closure of the decreased finite products.

For an ideal $I\subseteq D$, let $\lambda(I)$ denote the maximum length of
a strict chain of distinct principal two-sided ideals generated by elements
of $I$, counting ideals and setting $\lambda(\varnothing)=0$.

\begin{lemma}[Enlargement]\label{lemma:enlarge}
If $(x,b)$ is in the closed valid semigroup generated by $F$, then $(x,b,P(x))\in
R_{\lambda(D)}$. This includes the corresponding decreases in $B$ if allowed.
\end{lemma}

\begin{example}[Why the extra stage is needed]
Consider one slot, the trivial auxiliary monoid and $D=\{0,1\}$
with maximum as product. Set $P(x)=0$ on ordinary finite words
and $P(x)=1$ at all other points. A factorization of an ordinary
finite word lifts to factorizations of the constant sequence
of that word, so its factors are ordinary. This proves
multiplicativity. The upper condition is closed since finite
words are isolated. With the single generator $a$ the initial
stage contains $(a^\omega,0)$ in the two displayed coordinates
and no color one. Yet $P(a^\omega)=1$, since unbounded factorial
powers cannot converge to an isolated finite word. Formula
\eqref{eq:enlarge} supplies the missing color at the next stage.
The principal ideal drops from $D$ to $\{1\}$.
\end{example}

\subsection{A bounded-height factorization}

We prove the following form of Simon's factorization forest theorem~\cite{S}. A
nonempty list in a monoid of size $m$ admits a tree of height at most $m(3m^2+2)$
with its entries as ordered leaves. Each internal node is binary or has children of
the same idempotent product.

We first recall a property of one-sided ideals. If $s=at$ and $s,t$ generate the same two-sided
ideal, we have $t=bsc$ and hence $t=(ba)^d t c^d$. Taking $(ba)^d$ idempotent gives $(ba)^d t=t$,
so $s,t$ generate the same left ideal. The dual assertion holds for right ideals.

For a list of total product $s$, we successively remove the shortest nonempty initial
block in its two-sided ideal class as long as one exists. Each block without its last
letter and the final remainder, when nonempty, generate strictly larger ideals. Indeed,
they are factors of $s$ and would otherwise have been removed earlier as complete blocks.
We apply the construction recursively to them. Every interval of complete blocks generates
the ideal of $s$, since it is a factor of $s$ and contains a complete block.

We color each internal boundary between complete blocks by the prefix and suffix
products $(P_0,Q_0)$ of the sequence of complete blocks. An interval of value
$t$ between two boundaries of the same color satisfies $P_0t=P_0,\ tQ_0=Q_0$. The
one-sided ideal properties give $t=xP_0=Q_0y$. Thus $t$ is idempotent, and any two
such intervals $t,t'$ at this color satisfy $t't=t'=t$. Splitting at every internal
occurrence of a chosen color leaves intervals with one fewer available color. After
recursion we combine the middle pieces homogeneously and attach the two ends by
binary nodes. This adds at most $3m^2$ levels. Reattaching the last letters and the
remainder adds at most two more. The bound follows by induction on the number of
principal ideals containing the total ideal, including the total ideal itself.

\subsection{Two finite precisions}

\begin{proof}[Proof of Lemma~\ref{lemma:enlarge}]
The proof uses two precisions. Let $(\equiv_d)_d$ be nested finite clopen congruences forming
a neighborhood base in the ambient profinite monoid and recording tag validity and support from
the outset. At precision $(t,d,L)$ a block $x$ is certified with colors $(b,E)$ if
\[
 \exists v\equiv_d x\ (v,b,E)\in R_t,\qquad
 \forall y\equiv_L x\quad P(y)\le E .
\]
The first precision controls one witness. The second controls all nearby words, so
increasing it weakens the requirement. We need three uniformity properties.

\begin{enumerate}
\item For fixed precision and bounded arity, a single finer congruence ensures that
any word near a product splits near its factors at the fixed precision. Indeed, there
are only finitely many products of that many congruence classes, all clopen.
\item For fixed $d$ some $L\ge d$ works for all $(x,b)\in F$ at stage zero with first
color $b$. Otherwise we could find counterexamples at thresholds tending to infinity
and converging along a subsequence to $(p,b)\in F$. Near $p$ every value is $\le P(p)$
by finiteness of $D$ and closedness of the upper conditions. Thus $(p,b,P(p))$
witnesses the assertion for all sufficiently late terms, a contradiction.
\item For given $t,N$ there is $d\ge N$ such that if $x^2\equiv_d x$, $v\equiv_d x$,
$(v,b,E)\in R_t$ and $(b,E)$ is idempotent, then some idempotent $p\equiv_N x$
satisfies $(p,b,E)\in R_t$ and $P(y)\le P(p)$ for all $y\equiv_d x$. Otherwise we
could take counterexamples at increasing $d$ with fixed colors. A common limit of the
two words is idempotent, belongs to the closed stage with those colors and dominates
all nearby values. Its square is valid since the congruences record validity.
\end{enumerate}

We prove the following uniform assertion by induction on the ideal $I$. Given
$t,N$, there exists $d\ge N$ such that \emph{for every} $L\ge d$ there is
a common $L'$ for all nonempty valid lists of blocks certified at $(t,d,L)$
with second colors in $I$. The product of each such list is certified at
$(t+\lambda(I),N,L')$ with first color the ordered product of the first colors.

The assertion is vacuous for the empty ideal. Removing the maximal principal-ideal
classes from $I$ leaves $I'$ with $\lambda(I')\le\lambda(I)-1$. The induction
hypothesis for $I^\prime$ at $t+1,N$ gives an input precision $N_1$. We choose
$d$ by fact~3 at $t,N_1$ and only then fix an arbitrary $L\ge d$. We form the
bounded-height tree above for the list of triples consisting of the two colors
and the word modulo $\equiv_d$. Its height bound $a$ may depend on $B,d$.

We call an interval unchanged if it has a stage-$t$ certificate at precision $d$
with the original product colors and a possibly increased common neighborhood
threshold. At a binary node we combine two unchanged children by fact~1 and
multiplication. At a homogeneous node we consider each maximal run of unchanged
children. For lengths one and two at most a binary product is needed.

For a longer run we write $x=y z w$, separating the two end children. All three pieces
have the same idempotent product color $(b,E,[x]_d)$. By fact~1, one finer threshold
allows every nearby $x'$ to split as $y'z'w'$ with $P(y'),P(w')\le E$ and $z'\equiv_d x$.
If $P(x')\le E$ throughout this neighborhood, the product of the witnesses leaves the
run unchanged. Otherwise, fact~3 gives an idempotent $p$ for that product witness. At
precision $N_1$ we replace the run by the stage-$(t+1)$ certificate with colors
\[
               (b,G),\qquad G=E P(p)E .
\]
The three-piece split bounds all nearby values by this color. From $E\le
P(p)$ and idempotence we get $E\le G$. The inequality is strict since the old bound fails nearby. Also $G=EGE$.

We claim that the principal ideal decreases strictly. If $E\in D G D$,
sandwiching a factorization by $E$ expresses the identity of $E
D E$ as a product with factor $G$. In a finite monoid any right inverse is an inverse by bijectivity
of left multiplication. Hence each factor of a product equal to the identity is a unit. A unit
weakly above the identity equals it, as is seen by taking successive powers until they return
to the identity. This contradicts $E<G$. Thus $D G D$ lies strictly below $D E D$ and $G\in I'$.

We retain the partition of any child that already contains replacements. At height
$s$ the interval either remains unchanged or has at most $s$ unchanged blocks at
each end and $2s$ between consecutive replacements. Indeed, each end gains at most
one processed run, and between two facing ends there is at most one intervening run.
Binary nodes satisfy the same bounds. A single increase of the threshold per height
suffices, since the only operation on an unbounded run used a three-piece split.

At the root we absorb strings of unchanged blocks into adjacent replacements,
assigning each block once. Each resulting group contains at most $4a+1$ blocks.
By fact~1 all these groups have a common threshold at stage $t+1$ and precision
$N_1$, with second colors in $I'$ by the ideal property. We may now invoke the
induction hypothesis at this threshold, increasing it to $N_1$ if necessary. An
unchanged root already suffices. This proves the uniform assertion.

Finally we apply the assertion with $I=D,t=0$ and use fact~2 at its input precision.
We approximate a given $(x,b)$ by a product at the output threshold raised to at least
$N$. Its certificate supplies a witness $N$-close to $x$ whose second color dominates
$P(x)$. We decrease this color to $P(x)$ and let $N\to\infty$ at the fixed stage
$\lambda(D)$. Closedness proves the lemma. Any decreases in $B$ may be made last.
\end{proof}

\section{Templates and bounds on grades}\label{templates}

A row must describe a whole set of branches. Bounding their size
would exclude some of the regular families we need. We therefore
bound the size of a tree, called a template, into which a branch
maps. Several occurrences may have the same image. We first define
a product on these descriptions and then bound the grade needed
at a given word independently of the size of the templates.

\subsection{Finite grids}

A grid specifies widths $K_i\ge1$ and grade caps $G_i\ge0$. Each $K_i$ bounds the
size of a single template. We define colors and templates by descending induction,
starting with $C_{n+1}=M$, the current label monoid ordered by equality.

\begin{itemize}
\item An $i$-template is a rooted tree with at most $K_i$ vertices. Each vertex carries
a nonempty finite set of $C_{i+1}$ colors with valid labels. We compare templates by
weak maps under which each indicated color is dominated by a color at the image vertex.
\item Let $D_i$ consist of all downsets of this preorder, including the
empty set. A color in $C_i$ is a triple $(a,E,h)$ where $a\in C_{i+1}$,
$E\in D_i$ and $0\le h\le G_i$. Its root vector appends $h$ to that
of $a$. We compare two colors only if their vectors agree, using the
order on $a$ and inclusion on $E$. The root label is that of $a$.
\end{itemize}

For a given vector the ambient monoid of colors is $M\times D_n\times\cdots\times D_i$.
We allow invalid labels in this monoid, although they can neither be true nor
occur in a template. A template belongs to $E F$ in $D_i$ if it admits witnesses
in $E$ and $F$ on \emph{its own shape}. More precisely, each color indicated at a
vertex must be dominated by a valid product of two witness colors at that vertex
with the same vector. The pair may depend on the color. Pulling the witnesses back
along a weak map gives witnesses on the smaller shape, whence downward closure.

Associativity follows since either bracketing of three factors amounts to covering
the markings by triples with matching vectors. Indeed, the required intermediate
products of pairs give the markings at each vertex. Conversely, monotonicity allows
us to remove intermediate decreases, and every subproduct of a valid product is valid.
The unit is the downset generated by a single vertex carrying all higher units, one
for each vector. These markings can be copied onto any shape, and decreasing a unit
can only decrease the product. This proves the monoid assertion by induction.

At level $n+1$ a color supports a request if their labels agree. A color $(a,E,h)$ supports
an $i$-request if the request has grade $h$, its higher request at the root is supported by
$a$ and each $i$-child branch belongs to $\mathcal L_i(E)$. A branch belongs to $\mathcal
L_i(E)$ if its skeleton maps weakly into some template in $E$ and each occurrence
has a supporting higher color at its image. This language is regular. An automaton
guesses a template and, for each vertex, its image and a higher color. Along
each $i$-edge the image must remain at the same vertex or descend. The automaton
checks higher permissions recursively. The product rule gives
\begin{equation}\label{eq:branches}
         \mathcal L_i(E F)\subseteq
           \mathcal L_i(E)\odot\mathcal L_i(F).
\end{equation}
Indeed, keeping the same weak map, we may choose a dominating product separately
for each occurrence. Induction then splits the local higher request, since
domination of labels means equality. Including the root in this argument
gives the analogous splitting for requests supported by product colors.

\paragraph{Change of grid.}
For nested grids, we lift templates recursively on their markings. The
lift of a downset is the downward closure of the lifted templates. The
restriction of a large downset consists of the small templates whose lifts it
contains. On the retained outer vectors we denote these maps by $\iota,\pi$,
respectively, acting componentwise on colors. By induction we have
\begin{equation}\label{eq:lift}
           \pi\iota=\mathrm{id},\qquad
           \iota a\le b\ \Longleftrightarrow\ a\le\pi b.
\end{equation}
Indeed, comparing two lifted templates reduces to comparing their
markings vertex by vertex. For a generated downset it suffices to check
the lifted generators. The same argument shows that lifts compose.

Restriction also preserves multiplication. Suppose a large product covers a lifted template.
We retain just the pairs needed to cover its markings. Their vectors fit the smaller grid,
so we can restrict them by \eqref{eq:lift} and preservation of products one level higher.
Conversely, we lift the small pairs. At the higher level the equality $\pi((\iota a)(\iota b))=ab$
implies $\iota(ab)\le(\iota a)(\iota b)$. The unit restricts to the unit.

Thus a color is described by its label, grades and finite lists of generating templates
marked recursively by higher descriptions. Its interpretation in any larger grid is
its lift. Comparison is independent of the common grid in which the descriptions
fit. If a description supports a request, we may prune it to the grades occurring
at the corresponding indices of the request. For each branch we retain the image
of the skeleton, making the nearest retained ancestor the parent of each nonroot
vertex. The image of the root is an ancestor of all the other images. We prune the
colors used at the occurrences recursively for their higher requests, and likewise
for the root color. This decreases the description without increasing any width.

\subsection{Truth at a fixed vector}\label{truth}

We define truth of a color at a word so that at each vector it is closed and stable
under decreases and valid products. We also require splitting. A color true at
$xy$ must be dominated by a product of colors true at $x,y$ with the same vector.
At level $n+1$ the relation is the graph of the label morphism, generated as a
closed valid semigroup by the empty word and the letters with their labels.

Suppose that at each fixed higher vector the truth relation admits splitting and is
generated, with decreases, by a compact family $F$. We define the template profile
$\Pi_i(x)\in D_i$ by assigning $\sim_i$ classes to the vertices of a template. The class
at the root must be weakly above that of $x$ and the assignment must be increasing along
edges. Each marked color must be true at \emph{some} representative of the assigned class.
Even at a single vertex, different markings may have different representatives. This
condition is downward closed and, by compact projection, closed in $x$. We claim that
\begin{equation}\label{eq:mult}
              \Pi_i(xy)=\Pi_i(x)\Pi_i(y)
\end{equation}
for all valid products. For the inclusion from right to left we multiply the
representatives in each pair covering a marking. Their labels ensure validity. Some
unused pairs might give invalid products. Nevertheless all selected products at a
vertex lie in one class, by erasure at low tagged levels and componentwise comparison
at high levels. The same compatibility gives the required order between vertices.

\paragraph{Simultaneous lifting.}
Start each vertex with a cut whose product lies below its assigned
class, initially $x\cdot y$. At $i=1$ the initial erased cut may instead
be $x\cdot a\cdot y$ with a distinguished letter $a$. Cycle through all markings indefinitely, lifting the cut to
each representative in turn by \sect{table} and splitting its higher
color on the resulting factors. In the marked case the middle stays
a letter of erasure $a$ but its tag may vary. Both flanks increase at
$i$, so each truth bit stabilizes. For each marking take a limit along
its occurrences with factor colors and any middle tag fixed. Closedness preserves
truth and the assigned class of the product. The factor colors cover
the marking, and each flank has one limiting class common to all
markings. Start each child with any
such limiting cut. The resulting flank templates have the original
shape. Without a distinguished letter this proves the converse
in \eqref{eq:mult}.

We can now apply \sect{enlarge} with $B$ the higher monoid at the given vector,
$D=D_i$, $P=\Pi_i$ and the higher family $F$. We allow decreases in both
components. The color $(a,E,t)$ is true at $x$ if and only if $(x,a,E)\in R_t$. At
stage zero we attach an arbitrary $E\subseteq\Pi_i(x)$ to each higher generator.
At stage $t+1$ the generators are the elements of the preceding relation and
the enlargements in \eqref{eq:enlarge}, together with their decreases.

These families are compact. Indeed, for a decreased coordinate we can test $G\subseteq
E\Pi_i(p)E$ by a finite union over $D'\subseteq\Pi_i(p)$ with $G\subseteq E D' E$.
Truth projects to higher truth, implies that the label is correct and that
$E\subseteq\Pi_i(x)$, and persists when the last grade increases. In particular,
Lemma~\ref{lemma:enlarge} and the bound $\lambda(D_i)\le |D_i|$ give
\begin{equation}\label{eq:full}
  a\text{ true at }x\ \Longrightarrow\
    (a,\Pi_i(x),t)\text{ true at }x\qquad (|D_i|\le t\le G_i).
\end{equation}
We call a grid \emph{sufficient} if $G_i\ge|D_i|$ at every index.
We may choose each cap after its width and all higher data. At
any index we may consider stages beyond its retained cap.

\paragraph{Generators at a fixed vector.}
At the zero vector the generators are atoms with decreased profiles.
Otherwise let $i$ be the least index with $h_i>0$. Unwinding the
zero stages below $i$ leaves either a true $i$-color at grade $h_i-1$
advanced one grade or its idempotent enlargement as in \eqref{eq:enlarge},
with decreases allowed. In both cases attach arbitrary subprofiles at
grades zero below $i$. These exhaust the generators by the stage definition.

\paragraph{Splitting.} For a finite product compare the cut with successive
boundaries, split the factor it meets and multiply back on either side.
For limits lift the cut and take a subsequence with constant colors.
Decreases preserve domination. An atom splits off the empty word, so
full profiles suffice by \eqref{eq:mult}. For an advance, split the old
color by induction at the preceding stage, advance each factor and attach
full lower profiles separately by \eqref{eq:mult}.

It remains to split an enlargement at $p^2=p$. Before any decrease, let $e$ denote
the old idempotent color at the new vector with full lower profiles and $f$ the
enlarged color there. We have $ef=fe=f$ by \eqref{eq:enlarge} and \eqref{eq:mult}.
For $p=xy=pp$, comparison of cuts gives $x=pz$ or $y=zp$, and therefore $px=x$ or
$yp=y$. We split $e$ as above and multiply by $f$ on the far left in the first case
and on the far right in the second. The words are unchanged and the product dominates
$f$. The induction thus proceeds downwards on the index defining the slice and
upwards on the stage within it. In particular, the splitting used in the proof of
\eqref{eq:mult} is already available when we use that identity at the next index.

\paragraph{Coherence.} At each word and common vector, restriction maps true colors
and generating families onto their smaller counterparts, even for insufficient grids.
We argue again by descending induction and, within each slice, by induction on the
stage. If a small true higher color has a true preimage, its least lift is true
by \eqref{eq:lift} and weakening. Hence profiles restrict exactly, as one sees by
lifting or restricting the witnesses in the assignments. This proves the assertion
for the generators at stage zero. Projection commutes with closed generation by
compactness and preservation of products, and with decreases by \eqref{eq:lift}.

For the successor step, the image of an idempotent is idempotent. Conversely, given
an old idempotent triple at $p$, we may raise any true preimage to an idempotent power
without changing $p$, the projected triple or the old stage. By the identities for
profiles and products, \eqref{eq:enlarge} then projects to the desired enlargement.
This proves coherence. Comparing two grids in a common componentwise larger grid, we
see that the truth of a finite description is independent of the grid in which it fits.

\subsection{Bounded descriptions and their full downsets}

The bound in \eqref{eq:full} depends on the widths. We shall remove this
dependence for data at a fixed word, provided the higher grades are bounded.

For a quasiorder $T$ we denote by $\mathcal D T$ the set of its downsets ordered
by inclusion. Suppose \emph{both} $T$ and $\mathcal D T$ are wqo. This joint
property is preserved by finite products, finite disjoint sums, finite subsets
ordered by domination and finite rooted trees ordered by weak maps. In view
of \sect{profiles}, it remains to prove the assertion for the downsets.

A downset of a product is a finite union of rectangles of downsets. Indeed, we may take a
finite basis of its complement and distribute the complements of the corresponding principal
upsets. Domination of the finite lists of rectangles implies inclusion. For disjoint
sums the argument is componentwise. In the case of finite subsets, a downset is a finite
union of families consisting of all finite subsets of a downset of $T$. Indeed, to avoid
dominating a forbidden set one must miss the upset of some element of it. Each choice of
one missed element per forbidden set gives an intersection of allowed downsets. An empty
forbidden set makes the family empty. The same proof works for nonempty finite subsets.

For trees labeled in $T$, we consider the list of all rooted subtrees of the trees in a
finite forbidden basis for the downset. At each vertex of an allowed tree we record which
trees on the list map into the subtree at that vertex. We order the finitely many records
that occur by reverse inclusion and label each by the downward closure of the labels at
all its occurrences. Each allowed tree thus maps increasingly into the order of records.

Conversely, suppose a listed tree maps into this order with its root at record $s$ and each
label in the designated downset. Then the tree belongs to $s$. Indeed, some occurrence of
$s$ dominates its root label. By induction the child subtrees belong to their image records
and hence to $s$. Their maps can therefore be attached independently below the chosen
occurrence, allowing equality. Thus no forbidden tree maps into the order of records.

For each record we now form the tree of strict chains starting at that record, labeling
a chain by the downset at its endpoint. A step of equality leaves the vertex unchanged.
It follows that the resulting finite family accepts exactly the given downset of trees
by weak maps respecting these labels. Domination between two such families implies
inclusion by composition. The assertion follows from the wqo results of \sect{profiles},
applied first to trees over $\mathcal D T$ and then to finite families.

Starting with finite labels and bounded grades, we obtain descriptions by precisely
these operations. Indeed, one compares finitely generated downsets by comparing their
generating lists under domination. Thus, under fixed grade bounds, descriptions of colors
and templates of arbitrary finite widths are wqo, as are their downsets. This remains
true upon restricting to valid descriptions. A downset of a suborder extends to its
downward closure in the original order, and intersection with the suborder recovers it.

\paragraph{Persistence.} We obtain a neighborhood of each $u$ that works uniformly over fitting
grids. Every color described within the grade bounds and true at some point of this neighborhood
is true at $u$. Indeed, by coherence the descriptions false at $u$ form an upset. It has a finite
basis, which we can exclude from the neighborhood since truth of each description is closed.
Pruning first gives the same assertion for support of bounded-grade requests by true colors.

\subsection{Recognizing one entire template profile}

We fix a word $u$, an index $i$ and bounds $\beta$ on all higher grades, including
nested grades. Let $T$ be the set of $i$-template descriptions of arbitrary widths
satisfying these bounds. Then $D^\infty=\mathcal D T$ is the inverse limit of the
finite $D_i$ over all widths with higher caps exactly $\beta$. Indeed, a downset
determines its finite coordinates by restriction. Conversely, by \eqref{eq:lift} a
compatible tuple determines membership of each description in any coordinate in which
it fits. Since restriction preserves products and units, $D^\infty$ is a compact monoid
with continuous multiplication and coordinate maps $\pi_g$ to the finite grids.

The profiles define a multiplicative map $P^\infty(x)$ by \eqref{eq:mult}
and coherence. Each condition $s\subseteq P^\infty(x)$ is closed,
since it is the intersection of the corresponding finite tests.

Let $U_0=\{s:P^\infty(u)\subseteq s\}$. On $D^\infty$ we define the compatible preorder
\[
 a\sqsubseteq b\quad\Longleftrightarrow\quad
    \forall x,y\quad(xay\in U_0\ \Longrightarrow\ xby\in U_0).
\]
This preorder coarsens inclusion. The triples $(x,a,y)$ whose product lies in the
given upset form an upset in a product of three wqos. For a fixed finite basis, the
set of its middle entries below $a$ determines the answer in every context. Thus the
quotient by mutual implication yields a monotone homomorphism $\phi:D^\infty\to Q$
into a \emph{finite} ordered monoid. Taking the identity context gives
\begin{equation}\label{eq:phi}
         \phi(s)\ge\phi(P^\infty(u))\ \Longrightarrow\
                   s\supseteq P^\infty(u).
\end{equation}
By the wqo property each $\{s:\phi(s)\ge q\}$ is a finite union of principal
upsets, hence closed by the coordinate description. Its inverse image under
$P^\infty$ is closed as well. We do not need $\phi$ to be continuous.

\begin{lemma}[Uniform grade bound]\label{lemma:uniform}
Fix $u,i$ and a bound $\beta$ on all higher grades, including nested ones. There
exists $H=H(u,i,\beta)$ with the following property in any sufficient grid. Suppose
the higher request at the root is supported by a true higher color at $u$, every
$i$-child branch belongs to $\mathcal L_i(\Pi_i(u))$, and all higher grades in these
requests are bounded by $\beta$. Then the combined request is supported by a true
color at $u$ at grade $\min(G_i,H)$ and at every larger allowed grade.
\end{lemma}
\begin{proof}
We first allow arbitrary widths with higher caps exactly $\beta$. For the actual
$B,F$ of the higher slice we form the auxiliary stages of \sect{enlarge} with $Q,\phi
P^\infty$. We claim that for every auxiliary triple $(x,a,q)$ at
stage $t$ there exists $s\in D^\infty$ such that
\begin{equation}\label{eq:auxiliary}
       q\le\phi(s),\qquad (x,a,\pi_g s)\in R_t
\end{equation}
in the actual stages of this grid. This property is closed by compact projection
and the closed upper conditions, and is preserved by products and decreases.
For the initial generators the witness is $P^\infty(x)$. For an idempotent
auxiliary triple $(p,a,q)$ we may replace the witness by its factorial power, by
$q=q^{r!}\le\phi(s^{r!})$ and closedness. The actual triple remains at the same
stage since $p^2=p,\ a^2=a$. Now that $s$ is idempotent, $sP^\infty(p)s$ witnesses
\eqref{eq:enlarge} for the auxiliary enlargement. This proves \eqref{eq:auxiliary}.

At stage $H=\lambda(Q)$ the enlargement lemma gives the auxiliary value $\phi(P^\infty(u))$
over any true higher $a$ at $u$. By \eqref{eq:phi}--\eqref{eq:auxiliary} and
weakening we therefore obtain the full finite template profile. The bound is
independent of the widths, the higher vector and the choice of $B,F$.

Returning to the original grid, we may use \eqref{eq:full} if $G_i<H$. Otherwise we
prune the higher root color and the templates serving the branches to the grades actually
used. By coherence these descriptions still work at the same widths with caps exactly
$\beta$ above $i$, via a common larger grid if necessary. We apply the preceding argument
there, weaken to the downset generated by the pruned witnesses and return by coherence.
This proves the uniform bound. The algorithm need compute neither $Q$ nor $H$.
\end{proof}

\section{Constructing a finite table}\label{construct}

To serve arbitrary ungraded trees and to join an entire old forest
to a new predecessor, we move witnesses to finitely many classes
while preserving their order.

\subsection{Moving a forest to finitely many classes}

Since the children of a root may impose incomparable
requirements, we need a selection lemma for partial orders.

\begin{lemma}[Finite selection in a compact order]\label{lemma:compactorder}
Let $C$ be compact metrizable with a closed partial order and a specified open
neighborhood $O_x$ of each $x$. For every $p\in C$ there is a finite
$F\subseteq{\uparrow}p$ and a neighborhood $V$ of $p$ such that every finite
increasing tree of points rooted in $V$ can be relabeled increasingly in $F$, with
each old point $x$ in $O_y$ for its new point $y$.
\end{lemma}
\begin{proof}
We call a point good if it admits the required data and bad otherwise. We first show that if
there is a bad point, there is a maximal one. Starting at a bad point, we go through a countable
open base, moving at each step to a weakly larger bad point in the current open set whenever
possible. By closedness, a subsequential limit $p$ lies above the entire sequence. If it
were good, its witnessing open neighborhood would contain a term of the sequence and the same
witnesses would work for that term. Any strictly larger bad point would have a basic neighborhood
disjoint from $\downarrow p$, forcing a move into that neighborhood. This proves maximality.

Now let $p$ be maximal among the bad points. We cover $\uparrow p$ by $O_p$ and the
witnessing open neighborhoods of all strictly larger points. Let $U$ be the union of a
finite subcover including $O_p$. Some neighborhood $V\subseteq O_p$ satisfies $\uparrow
x\subseteq U$ for all $x\in V$, by compact projection of the closed set of pairs $x\le
y,\ y\notin U$. We relabel by $p$ until a branch first leaves $O_p$. At each exit one
of the selected good neighborhoods suffices for the entire subtree. The union of the
corresponding finite target sets with $\{p\}$ therefore works for $p$, a contradiction.
\end{proof}

Let $\rho:W_{\mathrm{val}}\to C$ be the quotient map to the space of classes at
index $i$. Suppose each word has a neighborhood from which prescribed data can be
transported to it. The representatives of a class $c$ are covered by finitely many such
open neighborhoods centered in the class. Denoting their union by $U$, we see that
\[
             O_c=C\setminus\rho(W_{\mathrm{val}}\setminus U)
\]
is an open neighborhood of $c$, where $W_{\mathrm{val}}$ denotes the space of valid
words under consideration. Every representative of a class in this neighborhood
lies in $U$. Thus different occurrences may move to different representatives
of the same new class, and we may take the maximum of finitely many bounds.

\subsection{Transfer with unbounded input grades}

\begin{lemma}[Transfer of requests]\label{lemma:transfer}
Say a request is supported at a word if a true color there supports it. Fix $u$, an
index $i$, a cutoff $i-1\le r\le n$ and bounds on grades above $r$. Uniformly over
sufficient grids, every $i$-request supported sufficiently near $u$ with those bounds
admits a transfer supported at $u$ in the same grid, retaining all grades above $r$
and with a common finite bound on all output grades.
\end{lemma}
\begin{proof}
We argue by descending induction, starting with labels, which are locally constant.
Persistence gives the case $r=i-1$. For $r\ge i$ we first establish the assertion for
branches. Every $i$-branch in $\mathcal L_i(\Pi_i(v))$ for $v$ sufficiently near $u$ with
the given bounds transfers into $\mathcal L_i(\Pi_i(u))$ with the prescribed retention
and a common bound on output grades. Indeed, the induction hypothesis at $i+1$ gives class
neighborhoods as above. We apply Lemma~\ref{lemma:compactorder} at $[u]_i$ to the assignment
of a witnessing template, adjoining $[v]_i$ as a temporary root. At each occurrence we can
transfer the local higher request to one of the chosen representatives of its new class.
At each image vertex we collect the resulting true colors and prune unused vertices as
before. This requires no increase in width. We then discard the temporary root. Since
there are only finitely many target classes and chosen centers, we obtain a common bound.

For a whole request we consider the indices in descending order, starting with $a=r$.
As long as $a>i$, we have the result at $i+1$ for the local higher root request and
the branch assertion for the $i$-children, both with cutoff $a$. Let $b$ bound all
these outputs for the fixed bounds above $a$. If the maximum input grade at $a$ exceeds
$b$, we make the transfers. The vector of maxima decreases strictly since all grades
above $a$ agree. Lemma~\ref{lemma:uniform} combines the requests with higher bound
$b$, and the definition of transfer allows us to reset $h_i$. Otherwise we leave the
input unchanged, include $b$ among the input bounds at $a$ and continue with $a-1$.

Once the higher grades have bounds $\beta$, the local and branch assertions at cutoff
$i$ preserve all higher grades. If $h_i>H(u,i,\beta)$, the uniform grade bound allows
us to lower it to $H$. If $h_i\le H$, persistence applies to the entire bounded
request without change. There are only finitely many cases, so we may intersect the
neighborhoods and take the maximum of the output bounds. This proves the assertion and,
in particular, the branch assertion at cutoff $n$ without any initial grade bound.
\end{proof}

\subsection{Rows and the tagged letter}

As rows of a sufficient grid we take all $C_1$ colors true at some word, together with
their support languages. Every request supported by a true color is realizable at the word
in question. Indeed, we choose higher representatives recursively at each occurrence of a
template expansion. The comparisons of their classes give the required edge comparisons.
We call a row semantically neutral if it is true at some word of erased group value
one. We shall prove the side conditions with these rows and, once the generator tags
are defined, compare them with the neutral rows computed by \eqref{eq:neutral}.

\paragraph{Restoring a branch.}
Let $\gamma(x)=1$ and $D\in\mathcal L_i(\Pi_i(x))$. At the image of
the branch root choose a representative $v$ of its supporting higher
color $c$. Then $x\le_i v$, so $v\sim_{i-1}x$ and $\gamma(v)=1$.
The witnessing subtree at that image belongs to $\Pi_i(v)$ and
serves every remaining $i$-child. By \eqref{eq:full},
\begin{equation}\label{eq:restore}
          (c,\Pi_i(v),G_i)\quad\text{is true at }v
          \text{ and supports the restored branch}.
\end{equation}
At $x=\varepsilon$, $i=1$ this gives the empty-atom test.

For an atom of erasure $a$, apply simultaneous lifting from
\sect{truth} to $\varepsilon a\varepsilon$ in $\Pi_1(c_0)$,
where $c_0$ denotes the atom. Both flank templates belong to
$\Pi_1(\varepsilon)$. At each occurrence split the local higher
request using \eqref{eq:branches}. Each middle request is realized
at a tagging of $a$, so its edges of index at least two preserve the
erased letter and the high edges also preserve the tag. Across the
$1$-skeleton the tag is free. Thus the middle lies in $C_a$ and
restoring both flanks gives \eqref{eq:atom}. The same singleton
and tag conditions give the higher atom tests.

\subsection{One predecessor for the entire old forest}

At index $i$ let $p$ be idempotent and let $a_i=(a,E,h_i)$ be an idempotent color
true there with $h_i<G_i$. Attaching full lower profiles at grades $G_t$ for $t<i$
gives an old row $s$. It is true at $p$ by \eqref{eq:full}, semantically neutral, and
idempotent by \eqref{eq:mult}. Thus \eqref{eq:branches} gives \eqref{eq:splitold}.
For the enlargement we set $Z=\mathcal L_i(\Pi_i(p))$. The product $E\Pi_i(p)E$
gives \eqref{eq:splitnew} by \eqref{eq:branches}. We may decrease the lower
permissions from the old full profiles. At a high tagged index the middle has
the required support since comparison preserves emptiness in each slot.

For every $D\in Z$ apply \eqref{eq:restore} at $x=p$, which is
neutral by idempotence. At $i=1$ this proves the middle test.

For $i>1$ we fix the widths and sufficient caps at indices $\ge i$. We claim
that above some threshold on $K_{i-1}$ every join test holds, uniformly in the
sufficient cap at $i-1$ and in all sufficient lower completions. Otherwise there
are failures with $K_{i-1}\to\infty$, middle branches $D_t$, old requests $R_t$ and
witnesses $p_t,v_t$. Passing to a subsequence, we may assume convergence to $p,v$
with $a_i,c$, the upper template for $D_t$ and the root image all fixed, since the
upper grid is fixed. We also pass to limits of the finitely many representative
witnesses of this template, using $v_t$ for the distinguished occurrence.

Upper truth depends only on the fixed upper grid. Hence $a_i$ is
true at $p$ and $v\sim_{i-1}p$. In particular, \eqref{eq:restore}
at $v$ serves every $D_t$ on the subsequence, however large its
expansion. Moreover, $p$ is idempotent, so $\gamma(v)=1$.

We apply Lemma~\ref{lemma:compactorder} at $[p]_{i-1}$ with neighborhoods preserving
all true $C_i$ colors. Such neighborhoods exist by closedness of the finitely many
color conditions and the construction of class neighborhoods. For all sufficiently
large $t$, any forest of $(i-1)$-templates above $p_t$, with $[p_t]_{i-1}$ adjoined as a
temporary root, can be relabeled in a single finite order $F$ above $[p]_{i-1}$ without
losing any marks. When forming templates we omit classes with no available colors.

The new template has root $[p]_{i-1}$ marked by $\{a_i\}$. Below it we put the
trees of strict chains in $F$ with all possible starting points. Each chain
carries all colors true at representatives of its endpoint. This template has
fixed size, so it eventually fits $K_{i-1}$. It is satisfied above $v$ and admits
the retained old root with its higher request and \emph{all} its $(i-1)$-children.
Indeed, each relabeled expansion maps into this unfolding by recording strict
increases and staying at equalities. Different children may reuse any subtree.

For $t'<i-1$ each old branch belongs to $\mathcal L_{t'}(\Pi_{t'}(p_t))$. We
use the branch assertion in the proof of Lemma~\ref{lemma:transfer} at $p$ with
cutoff $n$ for all sufficiently large $t$, each time in the corresponding grid.
The transferred branches are available at $v$ since $\Pi_{t'}(v)=\Pi_{t'}(p)$. By
\eqref{eq:full} we can attach all full lower profiles at $v$ with their cap grades to
\eqref{eq:restore}. The resulting semantically neutral row supports the required join,
contradicting the choice of failures. This proves the uniform threshold assertion.

For instance, a join at $i=3$ retains every old branch of
index at least two below the old root $w$. The new edge is
$b\xrightarrow{\,2\,}w$. We may move the level-one branches
to $b$ since $b\sim_1 w$ in every realization. In the proof
of the threshold assertion we made this last move on the
varying lower grids. Fixing those grids before choosing
the width at level two would make the argument circular.

\subsection{Width choices, traces and completion}

Regularity of the query is used for inclusion in \sect{table}.
For existence we cover \emph{all} feasible ungraded trees. Before choosing
grades, compact selection in \sect{profiles} gives finitely many words,
called anchors, whose ungraded profiles at index one with all higher
indices dominate those of every word.

Given finitely many anchors at $i$, we apply the compact order lemma for each
such $u$ at $[u]_i$, with class neighborhoods preserving feasible ungraded higher
requests. These exist by \sect{profiles}. Upon adjoining $[u]_i$ as a temporary
root to a feasible branch assignment, we can reassign the skeleton classes
increasingly in a fixed finite order above $[u]_i$. Each occurrence may then use
a representative from the finite cover of its new class. We unfold each order into
trees of strict chains with all possible starting points. The minimum for $K_i$ is
the largest size needed, with a lower bound of one. The old anchors and all chosen
representatives serve as anchors at the next index. We continue through $n$.

We now choose $K_n$ meeting its lower bound and $G_n\ge|D_n|$. In descending
order we choose $K_{i-1}$ meeting both its earlier bound and the join
threshold for the upper data already fixed, and then $G_{i-1}\ge|D_{i-1}|$.

At each anchor the label with all full profiles at the cap grades is true by \eqref{eq:full}.
We show by descending induction that this color supports some grading of every ungraded
$i$-request feasible there. For the local higher root we keep the same anchor. For
each child branch we use the finite unfolding just constructed, marking its vertices
with the full higher colors of the chosen representatives. These representatives are
higher anchors, so induction supplies all the local higher requests. Steps of equality
may stay at the same template vertex. Thus all branches attach to a single full color.
At index $1$ the dominating anchors serve every realizable ungraded tree.

Use the generator classification of \sect{truth}. The zero
vector uses the atom tests. At the least positive index $i$, attach
full lower profiles at their \emph{cap} grades to the old color by
\eqref{eq:full}. The earlier row justifies promotion or the insertion
above, with lower grades \emph{zero} and possible decreases in the
new generator. Only finitely many rows, tags, indices and middle
languages arise.

We claim that for each true pair $(x,r)$ the resulting trace automata satisfy
\begin{equation}\label{eq:traceimage}
               \gamma(x)\in\gamma(\overline{V_r}).
\end{equation}
We argue by induction on the vectors. Each generator's group value can be approximated
by images of words in its own tag. This holds exactly for atoms, follows by induction for
promotions and uses $\gamma(p)=1$ for enlargements. In any valid finite product all prefix
product rows are true, and \eqref{eq:branches} supplies the edges of \eqref{eq:trace}.
Concatenating approximating traces from the generator tags along this path approximates
the group value of the product. We may decrease at the last transition or directly at
a single generator. Closedness of the trace image allows us to pass to limits with the
finite row fixed. This proves \eqref{eq:traceimage} without appealing to any side test.

Consequently every semantically neutral row is neutral by \eqref{eq:compactN}.
All earlier witnesses for the side tests remain available when we enlarge
the set of neutral rows. The anchor rows have nonempty traces. Thus the
finite table passes the query test whenever every query tree is realizable.
Proposition~\ref{prop:prescribed} gives the converse. Enumeration of all finite
tables and annotations by length proves Lemma~\ref{lemma:finite}.
No bound on the widths or compact witnesses is required as input.

\section{Several levels on one stream tree}\label{mixtures}

We let edge levels vary under order and the indicated group predicates.
All tests at a vertex must use the same point, as the incompatible
choices of a middle word in \sect{intro} illustrate.

\subsection{Level one and an arbitrary higher level}

Let $k\ge2$. In ordinary first-order logic the alphabet determines
the level-one theory of an idempotent, permitting a change of period
at a low edge~\cite{Order}. With group predicates, even neutral periods
may place the same letter in different prefix states. We must retain
the low branches while constructing the period for the high ones.

In the notation of \sect{profiles} put $I=\{1,k\}$ and
$R^\circ=\dem_I(R)$. We list the two branch languages of $\rooted$
in increasing index order.

\begin{lemma}[Matching a low profile to a high state]\label{lemma:low}
One can augment a checked level-$k$ certificate, at a specified
state $(P,Y)$ of period label $m$, by a profile $R$ on $1,k$
with the following guarantee. For each finite list from $Y$ the
idempotent $V$ realizing the state and serving the list can also
serve every branch of $\br_1(R)$ above $V$ in the finite sort.
In the completeness construction at a given initial period $p$,
$R$ can be its full profile on $1,k$.
\end{lemma}
\begin{proof}
For $k=2$ set $R=P$. The state already uses $1,2$ and $V$
realizes $P$. For $k\ge3$ require $m_R=m$, $R\subseteq RR$ and
add $(R,\mathbf I)$ to the single test of \sect{joint}. Even the
profile with label $m$ and no permissions works, by idempotence
and the state pair $(P,\mathbf I)$.

Choose $w$ for $R$ in the joint tuple used to construct $V$.
By \eqref{eq:profiles} and closedness $w^\omega$ realizes $R$. Thus
\[
             [w^\omega]_j=e^\omega=[V]_j,\qquad
             w^\omega\sim_1 V .
\]
We may therefore keep the entire realization of a branch in
$\br_1(R)$ above $w^\omega$ and replace only its parent by $V$.
The first comparison still holds by transitivity, and all higher
descendants are unchanged. The same $V$ works for all branches.
For completeness we set $w=p$ at the actual initial period. Its
group value is neutral and it belongs to the class chosen for the
whole high certificate. Its full profile satisfies the splitting
condition. Hence adding the pair preserves completeness.
\end{proof}

Across a low edge the two high certificates may have different phases.

\begin{prop}[Two indices]\label{prop:two}
If \eqref{eq:neutral} is decidable,
there are computable exact families on $1,k$ together.
\end{prop}
\begin{proof}
Use the nested joint cells of \sect{exactstream}. For
Lemma~\ref{lemma:stop} guess a regular language $L$ of nondecreasing
comparison trees and finitely many entries. Each gives a realizable
stem profile $S$ on $1,k$ and a checked state $(P,Y)$ augmented
by $R$ as in Lemma~\ref{lemma:low}. Require
\begin{equation}\label{eq:mixed}
   L\ \subseteq\ \bigcup_{\text{entries}}
       S^\circ\,\rooted\bigl(\Inf(m_P),\,\br_1(R)L,\,Y\bigr).
\end{equation}
Here $\br_1(R)L$ denotes pointwise product on a common tree,
and $L$ is the language given in the certificate itself.
Thus the inclusion can be checked on finite automata.

Induct on tree height. After removing the stem factor,
one $V$ from Lemma~\ref{lemma:low} serves all high branches above
$V^\infty$. Each low branch factors as $d\in\br_1(R)$ and a
strictly smaller tree in $L$. Realize $d$ above $V$ and the latter
tree by induction at some $y$. The level-one step
$V^\infty\le_1 Vy$ and compatibility attach their product to the
same parent. Multiplying by the stem tree proves soundness.

For completeness let $L=U$, regular by Lemma~\ref{lemma:stop}.
Compact selection yields finitely many roots covering its demands. For each such $x=s p^\infty$ we choose the phase
for $k$ and a high certificate at $p$. The full profiles of
$s,p$ on $1,k$ give $S,R$, respectively. We lift the stem
cut down the tree. In the remaining factor all high branches
belong to $Y$. At each low edge we lift $p\cdot p^\infty$
down the branch. The two factors are a branch of $\br_1(R)$
and another tree in $L$, as required by \eqref{eq:mixed}.
Thus $L=U$ itself has a certificate, as required in Lemma~\ref{lemma:stop}.
\end{proof}

\subsection{Three indices and a finite coordinate}\label{three}

We begin with the trivial basis and include the alphabet of each
finite block in its label, with union as multiplication. Every
finite word over the alphabet of a nonempty finite-sort idempotent
$p$ occurs in it as a scattered subword. Indeed, reading one
letter per copy requires only a positive power of $p$, which equals
$p$. Conversely, no letter outside that alphabet occurs. This
observation will allow two kinds of high exit to share a period.

\begin{prop}[The first three indices]\label{prop:three}
For the trivial basis and for any explicitly given finite joint
coordinate, one can compute exact families for $1,2,3$ together.
\end{prop}
\begin{proof}
Take $I=\{1,2,3\}$. Each state has a realizable profile $P$
on $I$ satisfying \eqref{eq:state} and regular branch languages
$Y_i$, $i\in I$. For $J_i=I\cap[i,3]$ put $P_+=P|_{J_2}$.
An exit to $(Q,(Y'_a))$ serves the branches
\[
 \br_i(P)\,\dem_{J_i}(D)\,Z_{Q,i},\qquad
 Z_{Q,i}=\rooted\bigl(\Inf(m_Q),(Y'_a)_{a\in J_i}\bigr).
\]
The union over the exits at each index must cover $Y_i$. For
$i=1$ we need only realizability of $D$. For $i=2,3$ we require
\begin{equation}\label{eq:three}
   D\to_{i-1}U,\qquad Q\to_{i-1}T,\qquad P_+\subseteq U T \Delta,
\end{equation}
with $D,Q$ on $I$ and $U,T,\Delta$ on $J_2$. Check realizability
of $D,\Delta$ and the child state. The arrows supply realizers
of $U,T$ for every choice of source realizers. For $i=3$ require
equal alphabets in $m_P,m_Q$. The initial language is
$\dem_I(S)\rooted(\Inf(m_P),(Y_i)_{i\in I})$ for a realizable stem $S$.

For any three finite lists from the $Y_i$ we construct one nonempty
idempotent realizing $P$ and serving all three lists above its
iteration. Induct on maximum branch height.
For \emph{each} occurrence, including a low exit, apply induction
to all children of $Z_{Q,i}$ at once. Thus one idempotent $W'$
realizes $Q$ and serves the entire last factor, even when all
three indices occur. Choose a realizer $b$ of $D$. At a high exit
choose also $r$ realizing $\Delta$ and use the arrows to obtain
$u,t$ realizing $U,T$ with $b\le_{i-1}u$, $W'\le_{i-1}t$.

Use $(L,t,R,d)=(u,t,r,b)$ in Lemma~\ref{lemma:list} for all high
requests. Each block realizes $P_+$ by \eqref{eq:three}. Hence
$V$ and every $VJ$ realize $P_+$ by splitting, using the empty-list
convention of \sect{stream} when necessary. For $i=2$ the tail
condition is universal. For $i=3$, $Z=rJ'F^\infty$ contains only
letters of $F$ and realizes every scattered word over its alphabet.
This is also the alphabet of $W'$ by the state labels. Thus
$Z\sim_1(W')^\infty$. Equation~\eqref{eq:block} attaches the product
with first factor above $VJ$ and remaining roots $b,(W')^\infty$.

An idempotent realizer of $P$ exists by \eqref{eq:state} and has
the alphabet of $V$. It therefore agrees with $V$ at level one.
Replacing just this parent preserves every permitted $1$-branch
and its descendants. At each low exit use that branch above $V$
and the level-one step with $y=b(W')^\infty$. Multiplication by
the stem proves soundness of the initial language.

For completeness start with $x=s p^\infty$, lift the stem cut
and use full profiles on $I$ with the actual branch languages.
At every exit lift $p\cdot p^\infty$ and write the residual root
as $bf^\infty$ with $bf=b$, $f^2=f\ne\varepsilon$. At $i=2,3$,
$p^\infty\le_i bf^\infty$ gives $bf^\infty\le_{i-1}p^\infty$.
Take $D=H_I(b)$, and use $U=H_{J_2}(u)$, $\Delta=H_{J_2}(r)$ from
\eqref{eq:rotate} at $i-1$. With $T=H_{J_2}(q)$ and
child period $f$, the comparisons $b\le_{i-1}u$, $f\le_{i-1}q$
and the identity $u q r=p$ give \eqref{eq:three}. For $i=3$ we
have $f\sim_1 q$, and $q=ru$ has the alphabet of $ur=p$. Thus
the extra alphabet condition holds with the original period.
At every index lift $b\cdot f^\infty$ through the residual tree.
At one this already gives the exit with $D=H_I(b)$ and child $f$.
Compact selection over nonempty idempotents and then over exit tuples
at each selected state applies simultaneously to all three languages.
A dominating child preserves the alphabet and the arrow from $Q$.
Selecting finitely many actual roots as in \sect{stream} covers
all feasible trees. Apply Lemma~\ref{lemma:stop} with the cells of \sect{exactstream}.

For a fixed coordinate $\eta$, valid decorations and the decorated
label fibers are regular by tracking the prefix state. Apply
Lemma~\ref{lemma:code} to $\delta_\eta$. Proposition~\ref{prop:logic}
gives the pullback and translates every original list on valid
decorations using the same label-preserving letter projection.
\end{proof}

\subsection{The limit of alphabet information}

At level four the general construction requires agreement
at level two for an exit. Already over the trivial
basis there are infinitely many rotation classes at
this precision with the same alphabet. To see this, let
$p_n=(a^n b)^\omega$, $n\ge1$. For a normalized rotation
$q=vu$ of $p=uv$, the equations $pu=u$ and $vp=v$ give
\[
                         q=vpu,\qquad p=uqv.
\]
Thus each word is a factor of the other. At level two we can
test for a contiguous factor $ba^t b$ by naming its letters
and universally excluding intervening positions. On $(a^n b)^m$
with $m\ge2$ the test holds exactly when $n=t$. Since the
test is clopen, it has the same value on $p_n$ and on every
normalized rotation of $p_n$. Consequently no finite refinement
of the alphabet determines all these classes. This limits the
preceding construction but leaves open the possibility of a
different algorithm for arbitrary mixtures on streams.

\section{Successor and prefix states}\label{successor}

With $S$, a positive level-one sentence can specify a contiguous
factor. In the absence of $\min$, prepending letters to an ordinary
word preserves these existential tests over the trivial basis. For
instance, $(ab)^\infty$ and $(ba)^\infty$ agree on all such tests
since each is a suffix of the other. A predicate for the first letter
would distinguish them. For this reason our code looks to the right
and records an endpoint only if the input signature names it.

We give the order-only construction of~\cite{Order} and extend it
to group predicates by choosing one expansion for all tests at
all vertices of a tree.

\subsection{Local tags and order-only tests}\label{tags}

We adapt both directions of the transfer of Place and
Zeitoun~\cite[Theorem~7.6 and Propositions~7.10 and~7.12]{Succ}.
A successor test can inspect an interval by naming
consecutive positions. We could record the interval as a
tag on a letter, but its length would depend on the test.
To obtain an alphabet determined by the automata alone, we
expand short factors of idempotent image. Only the number
of copies will depend on the finite family of tests.

For the moment we work over an arbitrary finite alphabet
without additional predicates. Later we shall use a decorated
alphabet. In the games below a move selects a position in the
active word. The reply must select a position in the other
word so as to preserve the entire atomic diagram of the named
positions. A switch exchanges the roles of the two words.

Let \(\rho_d\) tag each position by the length-\(d\) factor starting
there, for \(d\ge1\). Every existential test in \([<,S]\) is the
inverse image of an order-only existential test on \(\rho_d\) for
sufficiently large \(d\). Indeed, a complete atomic diagram of
the witnesses orders their distinct positions and partitions them
into runs of consecutive positions. It prescribes a word on each
run and leaves at least one unused position between successive
runs. The tags at the starts of the runs identify the prescribed
words. With existential variables we can require at least as
many positions between two successive starts as the length of
the earlier run. This gives the prescribed gaps, including all
negative successor atoms. Conversely, we can test a tag by guessing
consecutive positions and its negation by testing the other tags.

In the presence of \(\min\) we shall also need backward
tags. The map \(\tau_d\) tags a letter by the last \(d\)
letters strictly preceding it, or by the entire prefix if
it is shorter. Successor and the first-position predicate
give an existential test for each exact tag. Its negation
is a disjunction of other tags. Hence both polarities also
admit universal descriptions. In the matrix of an order-only
positive test on tagged words we can thus substitute tag
descriptions of the polarity of the last block. The inverse
image is a positive test with \(\min\) at the same level.

Conversely, every positive test with \(\min\) comes from
an order-only test of the same level on \(\tau_d\) for some
\(d\). We adapt the game of~\cite[Proposition~6.10]{Succ}.
There are \(q\) single-position moves and at most \(k-1\)
switches, starting on the left and counting an initial switch.
A winning reply strategy on \(\tau_{2^q}\)-tagged words for
\(q+2^q\) moves with order alone suffices in the game with
successor and \(\min\) for \(q\) moves. For the induction on
\((q,k)\) in lexicographic order we also consider finite words.
In that case we assume equal suffixes up to length \(2^q\)
and require preservation of both endpoints and emptiness. For
\(q=0\) the suffix assumption detects emptiness. An initial
switch reduces \(k\) and reverses the roles of the words.

Suppose the first move is at \(x\) on the left, and let
\(h=2^{q-1}\). In finite words we can cancel a common tagged suffix
of length \(l\le h\) at a cost of \(l\) moves. Indeed, if a reply
to a prefix move entered the suffix, playing the \(l\) suffix
positions in order on the moving side would defeat it without a
switch~\cite[Lemma~6.9]{Succ}. If fewer than \(h\) positions follow
\(x\), we can reply at the same distance from the end. By the
\(2h\)-suffix assumption the terminal pieces from \(x\) onwards
agree even with tags of length \(h\), and the prefixes before \(x\)
have equal suffixes up to length \(h\). Cancelling the terminal
pieces from the words with truncated tags leaves the induction
hypothesis on the prefixes. The right pieces are identical.

Otherwise we play at \(x+h\) in the tagged game, leaving a full window
behind the selected position. The reply and its tag give the decompositions
\[
                u a w b z,\qquad u' a w b z',
                       \qquad |aw|=h ,
\]
where the simulated move matches the two \(b\)'s. We reply to
the original move at the indicated \(a\). The tags give equal
suffixes of \(u,u'\) up to length \(h\). To the left of \(b\)
we truncate the tags to \(h\) and cancel the common tagged
suffix \(aw\) at a cost of \(h\) moves. There remain \(q-1+h\)
moves on \(\tau_h(u),\tau_h(u')\), as required for induction.

To the right of \(b\) we truncate the tags to \(h\) and prepend
the common word \(wb\) with fresh tags. This gives the comparison
of \(\tau_h(wbz),\tau_h(wbz')\) needed for induction on \(q\).
Indeed, \(|wb|=h\), so the tags beyond \(b\) are unaffected.
In the finite case these right pieces have equal suffixes up to
length \(h\). Each interval sees a subsequence of the moves and
uses at most the total number of switches allowed, including any
initial switch. The endpoint and emptiness tests ensure that the
strategies preserve adjacency across the chosen position.

To turn the strategy into a formula we use finite types. For
fixed numbers of remaining moves and switches the diagram, the
set of attainable next types and the type after a switch, when
allowed, form finite data by induction. We show that the upward
cones for the order given by existence of a reply strategy are
definable. With no moves left the diagram suffices. For a move
we form a conjunction over the finitely many possible next types
of the source, asserting existentially for each that a reply of
dominating type exists. A switch reverses the required relation
and leaves one fewer switch. The reverse cone of a fixed type
is downward closed, hence the complement of a finite union of
upward cones for this smaller game. The switch condition thus
has the dual polarity. This induction gives formulas in the
positive lattice with the indicated block bound. The two budgets
may decrease separately, and the initial block may be empty.
For $q$ equal to the number of quantifiers in a given prenex
sentence, the strategy transfers its truth. The union of
the cones of the accepted tagged words therefore gives
the desired order-only test on valid tags. By truncation a
common larger $d$ suffices for any finite family of tests.

\subsection{A bounded window and a variable expansion}

Although the window needed for one test can be arbitrarily
long, a bounded window suffices to locate a factor that we
can repeat. Let \(M_+=\mu(A^+)\) be the image of the nonempty
words and \(E\) its set of idempotents. We compute the least
\(D\) such that every word of length \(D\) contains a nonempty
factor of idempotent image. Until such a factor occurs,
the set \(T\) of images of nonempty suffixes records all
possible beginnings of one. The initial set is \(\varnothing\)
and the transition on \(a\) gives \(\{\mu(a)\}\cup
T\mu(a)\). The computation stops as soon as this set meets \(E\).
The reachable nonstopping states form an acyclic graph. Indeed, a
cycle would yield an infinite word with no such factor, contrary to
the homogeneous cuts of \sect{compact}. Thus \(D\) is one plus the
length of a longest nonstopping path, and \(D\le2^{|M_+|-|E|}\).
Minimality here refers only to the idempotent-factor condition.

We mark a position \(i\) if some factor starting there of length
between \(1\) and \(D\) has idempotent image. We let \(w_i\)
denote the shortest such factor at a mark and \(\varepsilon\) at
an unmarked position. Every interval of \(D\) positions contains
a mark. Our code \(\kappa\) tags each position by its forward
factor of length \(2D\) and, in the presence of \(\min\), by a
bit indicating the first position. Overlap of successive windows
and correctness of the first-position bit, when present, are
regular conditions. Each window retains the current letter,
so the coded image of every original label fiber is regular
as well. By the tag tests above, an order-only positive test
pulls back effectively through \(\kappa\) at the same level.

For \(d\ge1\) the expansion \(\gamma_d\) replaces the
coded letter at position \(i\) of a word \(x\) by
\[
                            w_i^d\,x(i).
\]
This nonerasing substitution generally changes the
word. We shall show that the automata still assign it
the same labels and that order-only tests on the fixed
code can read the longer tags of the expanded word.

The difficulty in proving label preservation is that infinitely
many insertions may cross the boundaries of the blocks used
to evaluate a run. Following~\cite[Lemma~7.15]{Succ}, we color
intervals by the pair of products before and after expansion.
We may space the homogeneous boundaries of \sect{compact}
at least \(D\) apart. Absorbing one interval into the prefix
gives linked pairs \((s,f),(t,g)\) for the two words, with
\(sf=s,\ tg=t\) and \(f^2=f,\ g^2=g\). We claim that
\[
                        tf=s,\qquad gf=f,\qquad fg=g.
\]

In a finite word, insertions whose witnessing factors lie
entirely in the word preserve the product. Indeed, we process
the marks from right to left. The suffix starting at the
next mark still has its plain product, which absorbs the
inserted power on the left. Appending one plain interval
to the prefix makes all witnesses for insertions in the
prefix fit, giving \(tf=s\). Similarly, two intervals
with insertions confined to the first give \(gf=f\).

In a single interval we have \(g=f\) if every witness fits.
Otherwise let \(i\) be the \emph{first} mark whose witness crosses
the right boundary. The plain product \(b\) from this mark to the
boundary is a prefix product of the witness, say \(\mu(w_i)=b r\).
For the expanded product \(a\) preceding this mark in the interval
we still have \(ab=f\), since the finite argument applies to
all earlier insertions. By idempotence of \(b r\) we obtain
\(g=a(b r)^d c=f r c\), where \(c\) is the remaining product.
Thus \(fg=g\), and regrouping the infinite products gives
\[
              t g^\infty=t(fg)^\infty=t f(gf)^\infty=s f^\infty .
\]
Here the products are infinite labels evaluated on arbitrary
representatives of the indicated nonempty blocks.

\subsection{What the expanded word remembers}\label{padding}

Let $\Gamma$ be the full finite window alphabet of $\kappa$,
including the bit when appropriate. The letter projection
$\lambda:\Gamma^*\to A^*$ reads the first letter of a window and
is onto. On $\Gamma$ we consider the basis $\mathcal G^\lambda$
of inverse images of members of $\mathcal G$. Quotients by
coded words are pullbacks of quotients by their projections.
Every coordinate of this basis factors through $\lambda$,
since words with the same projection lie in the same fibers.
By surjectivity the induced coordinate on $A$ has its fibers
in $\mathcal G$, and we compute it by lifting one letter at
a time. Conversely, every coordinate on $A$ pulls back. In
particular, for regular $T\subseteq\Gamma^*$ we have
\begin{equation}\label{eq:codedneutral}
       \mathcal N_{\mathcal G^\lambda}(T)
                     \ \Longleftrightarrow\ \Ntest(\lambda(T)).
\end{equation}
Thus on the coded alphabet we need only the original
decision procedure. Here the basis on $\Gamma$ must be
precisely the projected basis. Arbitrary group assignments
to windows could distinguish a different property.

\begin{lemma}[Two translations]\label{lemma:padding}
An order test over $\Gamma$ with the projected predicates pulls
back effectively through $\kappa$ to a test of the same level
in the specified successor signature over $A$. Conversely, for
any finite family $\Phi$ of positive tests in that signature,
of possibly different levels, some $d$ permits tests
$\widehat\varphi$ over $\Gamma$ with order and the projected
predicates such that on all valid codes $z$
\[
       \gamma_d(z)\models\varphi
              \quad\Longleftrightarrow\quad z\models\widehat\varphi
              \qquad(\varphi\in\Phi).
\]
The level is preserved for each individual test.
\end{lemma}
\begin{proof}
For the first translation, the key observation is that prefix
states on the code read the original letters. A window test
has an existential description listing consecutive letters, and
so does its negation by enumeration of the alternatives. The
first-position bit, when present, is an atom. Complementing the
opposite existential test gives a universal description of either
polarity. Hence we can match the polarity of the last block when
making substitutions in the matrix. Constants require no variables.

For the converse we combine all coordinates occurring in $\Phi$
into a single $\theta:A^*\to H$. Replacing group tests by letter
tests on the decoration gives ordinary successor formulas on
$H\times A$. To preserve every prefix state at block boundaries, we
choose a positive multiple $d$ of the exponent of $H$ at least as
large as every tag length required in \sect{tags}. In particular,
\begin{equation}\label{eq:pad}
          \theta(w_i^d)=1,\qquad
          \theta(w_i^d x(i))=\theta(x(i)).
\end{equation}
The prefix state at the start of each expansion block is therefore
the state of the projected code just before that letter. This follows
by induction on the position, with multiplication on the right, and
requires no commutativity. Inside a block we obtain each state by
multiplying the starting state by the indicated prefix of the block.
The distinction matters even for a group of order two. One extra copy
of a word of odd group parity could change all subsequent states, since
the idempotence test for marks concerned only the input automata.

Let $y=\delta_\theta(\gamma_d(z))$. We claim that on valid
codes $\rho_{d+1}(y)$ is obtained by a nonerasing letter
substitution from $\delta_{\theta\lambda}(z)$. Even for the
last position in the block at $i$ we need only $d$ letters
beyond the block. The next mark strictly after $i$ lies at
most $D$ positions ahead and has a witness of length at most
$D$. Hence the window of length $2D$ starting at $i$ determines
this next mark, the intervening letters and the witness.
The power inserted at the next mark supplies at least $d$
letters. The incoming state and the known letters determine the
corresponding decorations by \eqref{eq:pad}. This proves the
claim, including positions near the end of an inserted copy.

The forward tags suffice for existential tests without $\min$.
For the other cases we use the identity on decorated words
\[
                \tau_d(y)=h_d(y)\,\xi_d(\rho_{d+1}(y)).
\]
Here $h_d(y)$ consists of the first $d$ tagged positions and
$\xi_d$ reads the last letter of a window tagged by the preceding
$d$ letters. The same argument with forward windows, starting
at the initial group state, shows that the first coded letter
determines $h_d(y)$. With the first-position bit, an order-only
existential test on valid codes identifies that letter. Without
the bit the remaining cases have level at least two, so we can
select a position and require universally that no position precede
it. For each possible first letter we take the left quotient
by the corresponding fixed $h_d(y)$, as in \sect{laws}.

Finally, each position after a nonerasing substitution is
given by a source position and a valid offset in its image.
Existential quantification becomes a disjunction over offsets
guarded by validity, and universal quantification a conjunction
of implications. Order, equality, validity and output letters
are quantifier-free conditions on the source labels, indices and
offsets. Merging like blocks preserves the level. Substitution
of the projected group predicates for the decorations gives the
desired tests with a single value of $d$ for the whole family.
\end{proof}

Thus Lemma~\ref{lemma:code} applies with the expansion $\gamma_d$,
which need not invert $\kappa$.

The label monoid determines the window. Only the finite list in
the compactness argument determines the exponent in \eqref{eq:pad}.
No bound on the orders of all admissible groups is used.

\section{Computing the neutral-element test}\label{bases}

All dependence on the basis has now been reduced to \eqref{eq:neutral}.
For finite tables and length predicates the test is elementary.
For classes of finite groups it asks whether the closure of
a rational subset of a free group contains the identity. We
give the reductions and prove the cases of the product theorem
that we need, including the one for solvable groups.

\subsection{Finite tables and length residues}

\paragraph{Explicit finite bases.} If the basis is given by finitely many generating
group coordinates, we form their joint product. Reachability of the identity in the
product with the automaton for $V$ decides \eqref{eq:neutral}, since every other
coordinate factors through the joint one. For a finite list of generating languages
we may use the product of their syntactic morphisms, adjoining all quotients. A finite
group with all assignments of a finite alphabet likewise gives a finite list.

\paragraph{Length congruences.} Projection to length followed by determinization
gives a unary automaton with computable preperiod $b$ and positive period $d$. The
test succeeds if zero is accepted or the periodic tail accepts lengths congruent to
zero modulo $d$. In the latter case sufficiently large multiples of the least common
multiple of $d$ and any prescribed modulus are witnesses. If neither condition holds,
any multiple of $d$ exceeding $b$ is a modulus excluding every witness. This suffices
since each $\MOD$ coordinate factors through a common length modulus for its fibers.

\subsection{From an automaton to products of subgroups}

Let $\mathbf H$ be a pseudovariety of finite groups, that is, a nonempty class
closed under subgroups, quotients and finite products. We allow all assignments
into its groups. Each resulting coordinate has image in $\mathbf H$, as one sees
by taking joint recognizers for its fibers and factoring. On the free group $F(A)$
we take as basic neighborhoods the fibers of maps into groups in $\mathbf H$. Every
assignment of positive letters extends to the free group. Thus \eqref{eq:neutral}
amounts to asking whether $1\in\operatorname{cl}_{\mathbf H}(V)$ in this topology.

From an automaton for $V$ we can compute a finite union of products
\begin{equation}\label{eq:products}
               H_1\cdots H_t b
\end{equation}
of finitely generated subgroups of $F(A)$ followed by a fixed group word, such
that the union has the same image as $V$ in \emph{every} finite group. Indeed,
after removing empty transitions, we enumerate the accepting itineraries through
the strongly connected components, specifying the entry and exit vertices and the
edges between components. The component graph is acyclic, so the list is finite.

In a component with entry $o$ we choose paths $t_x:o\to x$ and $r_x:x\to o$ with
$t_o=\varepsilon$. In every finite image the loops at $o$ form a subgroup. This is
precisely the image of the subgroup generated by $t_x a t_y^{-1}$ for the internal
edges $x\xrightarrow{a}y$. Indeed, each generator maps to the image of the loop $t_x a
r_y$ times the inverse of the image of the loop $t_y r_y$. The converse follows by
telescoping. The images of paths to the exit $z$ form the loop subgroup times the image
of $t_z$, as one sees by appending $r_z$ in one direction and prepending loops in the
other. Moving the constants to the right by $aH=(aHa^{-1})a$ gives \eqref{eq:products}.

\paragraph{All finite abelian groups.} In the abelianization each product
\eqref{eq:products} becomes a lattice coset $b+\Lambda$, where $\Lambda$ is generated
by the exponent vectors of the subgroup generators. Smith normal form decides whether
$-b\in\Lambda$ by integer row and column operations. Indeed, the Euclidean algorithm
clears a pivot row and column. If the pivot fails to divide a remaining entry, adding
the row of that entry to the pivot row and clearing again decreases the positive pivot.
Repetition and induction give the diagonal form with successive divisibility. If one
coset passes, every finite abelian image contains zero. Otherwise the same diagonal
form shows that each nonzero residual class in the finitely generated abelian quotient
survives in some finite quotient. Their product excludes zero on the whole union.

\paragraph{Extension-closed classes.} For the remaining classes we use the
closed-product property of free groups~\cite{RZ,RZp,AS}. We recall the general
statement and prove the cases needed here, beginning with the individual factors.
For a nontrivial extension-closed pseudovariety of finite groups, a finite
product of finitely generated subgroups closed in the corresponding topology on a
finite-rank free group is closed. For all finite groups the original theorem covers
arbitrary finitely generated subgroups. The two other classes for which we shall
use the closed-factor version, finite $p$-groups and finite solvable groups, are
extension-closed. Indeed, orders multiply in an extension. For solvability, the
derived length of the quotient bounds the number of steps before the derived series
enters the kernel. The derived length of the kernel bounds the remaining steps.

Once finite generators of $C_i=\operatorname{cl}_{\mathbf H}(H_i)$
are known, the theorem gives
\begin{equation}\label{eq:closed}
         \operatorname{cl}_{\mathbf H}(H_1\cdots H_t b)
                   =C_1\cdots C_t b.
\end{equation}
One inclusion follows from closedness and the other from continuity of multiplication.
Closure commutes with finite unions. Given generators $S_i$ of $C_i$, we construct an
automaton on signed letters for $(S_1\cup S_1^{-1})^*\cdots(S_t\cup S_t^{-1})^* b$.
Starting with empty loops, we close the empty edges under composition and enclosure by
edges with mutually inverse labels. Since there are finitely many pairs of states, this
process stabilizes. Each new empty edge expands to a path whose label reduces freely to
the identity. Conversely, in any such reduction we can match the first letter with its
cancelling partner and treat the interior and suffix separately. Hence empty reachability
decides membership of the identity. For all finite groups the equality $C_i=H_i$ also
follows by completing partial permutations of the folded subgroup graph, as we now explain.

\subsection{Computing closed factors from finite graph tests}

We use the inverse-graph construction of~\cite{MSW} to give the precise reductions needed in
\eqref{eq:closed}. Let $\mathbf H$ denote the class of all finite groups, finite $p$-groups
or finite solvable groups. In each case free groups are residually in $\mathbf H$.

Indeed, we map the generators to $1+X_i$ in noncommuting power series over $\mathbb
F_p$. In a nontrivial reduced syllable word with exponents $e_j\ne0$ and adjacent
variables distinct, we select degree $p^{v_p(e_j)}$ from each syllable. The
coefficient is $e_j/p^{v_p(e_j)}$ modulo $p$ by the characteristic-$p$ power
identity, even for negative exponents. The resulting monomial has as many runs
as there are syllables, so no term omitting a syllable can contribute to it.
We truncate above its degree. For the nilpotent augmentation ideal of this
finite algebra the group $1+I$ has prime-power order and detects the word.

For a finitely generated subgroup $H$ we construct its based inverse graph
$\Gamma$ by spelling the generators as loops with reverse edges. We repeatedly
fold two edges of the same label out of a vertex, identifying their ends and their
reverses. This preserves the subgroup of loop labels. Indeed, a path crossing an
identification lifts upon insertion of the inverse of one folded edge followed by
the other, a path with trivial group label. The resulting graph is deterministic
in each signed letter. Thus free reductions along paths cancel reverse edges.
A spanning tree gives a free basis of the loop subgroup, with one path out and
back around each non-tree edge per inverse pair. Collapsing the tree reads the
sequence of non-tree edges, and by determinism a nonempty reduced loop cannot
have trivial reduced label. Following the reduced word decides membership.

An extension of a finite inverse graph is an embedding into a permutation
action on a finite superset, with forward generators acting by a group in
$\mathbf H$ and reverse generators by their inverses. Following paths from
the base gives, for every $\eta:F(A)\to G\in\mathbf H$, a graph map to
the cosets $\eta(H)\backslash G$. Conversely, if the basepoint maps to $o$
in a finite action, then $\eta(H)$ fixes $o$. The action map on the graph
therefore factors through the coset map followed by $\eta(H)g\mapsto o g$.

We intersect the vertex kernels of all these maps. Since there are only
finitely many partitions, a finite product attains the intersection. Given
an extension test, we can compute it by retaining precisely those partitions
whose quotient graphs are deterministic inverse graphs admitting extension.

Let $\Delta$ be the resulting quotient and $C$ its loop subgroup. Every coset map
factors through this quotient, whence $H\le C\subseteq\operatorname{cl}_{\mathbf H}(H)$.
Moreover, $\Delta$ embeds in an action and $C$ is a free factor of the
stabilizer $U$ of its base in that action. Indeed, on the orbit of the
base we may extend a spanning tree of $\Delta$ to the full orbit graph.
The corresponding free bases give the free factor assertion.

The topology induced on $U$ is its full pro-$\mathbf H$ topology. For $N\triangleleft
U$ with $U/N\in\mathbf H$, let $U_0\subseteq U$ be the kernel of the finite
action and $N_0$ the intersection of the finitely many conjugates of $N$ in
$F(A)$. Then $U_0/(U_0\cap N_0)$ embeds in a product of conjugates of $U/N$. By
extension closure, $F(A)/(U_0\cap N_0)$ belongs to $\mathbf H$. This gives the
required neighborhood inclusion. The reverse inclusion follows by restriction.

The retraction killing the complementary generators is continuous. In a Hausdorff group
its fixed set, the free factor, is closed, and the same retraction gives the free factor
its full topology. Since $U$ is clopen, $C$ is closed and hence is the required closure.

For all finite groups, any partial injection extends by matching the unused sources
and targets on the same finite set. Thus $\Delta=\Gamma$. For finite $p$-groups we
can compute $C$ without testing extension. As candidates we take the loop subgroups
$D$ of \emph{all} deterministic inverse quotient graphs of $\Gamma$. The preceding
argument shows that one of them is $C$, even before we compute the intersection.
Expressing the generators of $H$ in the spanning-tree basis of each $D$ reduces the
problem to intrinsic density. We ask whether $H$ is dense in the full pro-$\mathbf
H$ topology of $D$. By restriction of maps each passing $D$ lies in the
ambient closure. The closure itself passes since its induced topology
is full. Thus the greatest passing subgroup is $C$. The graph membership
test on generators decides inclusion between candidates.

For the density test at $p$ it suffices that the exponent vectors span modulo
$p$. Failure gives a missing cyclic quotient. Conversely, a proper subgroup of
a finite $p$-group lies in a maximal subgroup, which is normal of index $p$.
Indeed, by the class equation the center is nontrivial, so there is a central
subgroup of order $p$. If the maximal subgroup contains it, induction applies
in the smaller quotient. Otherwise the two subgroups generate the group, and
centrality gives the assertion. The procedure is therefore uniform in $p$.

\subsection{A closed-product argument using signed edge counts}

To prove the product assertion in \eqref{eq:closed} we must preserve
the intermediate endpoints of the paths. The product in the extending
actions alone does not determine them. We therefore record also the
signed number of traversals of each edge in a Cayley graph.

We fix a finite collection of inverse graphs admitting embeddings in finite
$\mathbf H$ actions, allowing every vertex as an endpoint. Let $p$ be a
prime with $C_p\in\mathbf H$ and $\pi_1:F(A)\to Q_1$ the joint image of the
extending actions. These choices are possible for each of the three classes.
Inductively, the next quotient $Q_{s+1}$ is the image of $F(A)$ under
\[
 a\ \longmapsto\ \big(\delta_{(1,a)},\pi_s(a)\big)
    \quad\text{in}\quad
    \mathbb F_p^{Q_s\times A}\rtimes Q_s .
\]
The basis vector at $(q,a)$ is sent to the one at $(gq,a)$ by $g$. We denote the
map onto its image by $\pi_{s+1}$. Each quotient projects onto its predecessor
and belongs to $\mathbf H$ by closure under extensions and subgroups. For a word
read from the identity in the right Cayley graph of $Q_s$, the vector records the
signed counts of the directed edges $(q,a):q\to q\pi_s(a)$, with backward traversals
counted negatively. This follows from multiplication in the semidirect product,
also for the inverse of a generator. Parallel edges keep their separate names.

\begin{lemma}[Simultaneous path cancellation]\label{lemma:paths}
Consider a list of at most $s$ path requirements in these graphs, each with specified
start and end. If paths can be chosen whose label product is one under $\pi_s$, then
paths with the same endpoint requirements can be chosen whose product is one \emph{in
the free group}.
\end{lemma}
\begin{proof}
We argue by induction on $s$. For $s=1$ the extending action
forces the two endpoints to coincide, so the empty path suffices.

For the induction step let $k=s\ge2$. It suffices to treat a list of length $k$
witnessed in $Q_k$, since shorter lists are covered by projection. The concatenated
labels give a closed walk in $Q_{k-1}$ with all signed edge counts zero modulo
$p$. Let $T_i$ be the subgraph traced by segment $i$, including its vertices and
allowing both orientations. Each vertex $q$ of $T_i$ determines a unique vertex of
the $i$th inverse graph along the chosen segment. Indeed, given the starting Cayley
vertex $q_0$ of the segment and the prescribed start in the graph, the value of
$q_0^{-1}q$ in the extending action determines that vertex. By the inverse-edge
property any walk in $T_i$ thus lifts between the corresponding vertices.

For $k=2$ the signed edge vector of the first segment is supported on the
edges shared with the second. Its boundary is the difference of the endpoints
of the first segment. If these vertices are distinct, they are connected in
the intersection, since a boundary sums to zero on each connected component.
If they coincide, the empty walk suffices. A connecting walk lifts in the
first graph and its reverse lifts in the second, so the two labels cancel.

For $k\ge3$ we view the segments cyclically. If a vertex occurs in three
distinct segments, we mark one occurrence in each of the three. If a vertex
occurs in two nonconsecutive segments, we may instead mark one occurrence
in each of those two. In either case the arcs between consecutive marks
start and end at the same Cayley vertex. Each arc has at most $k-1$ path
requirements, since it uses the terminal part of its first segment and
the initial part of its last and omits at least one whole segment.

Each mark fixes the endpoint in the corresponding inverse graph. Since
the projected arc has product one in $Q_{k-1}$, induction applies
to each arc. We reassemble the paths by joining the pieces of each
split segment at its prescribed vertex. The product is one, since
a cyclic shift of a product equal to one is again equal to one.

It remains to show that one of these configurations must occur. Otherwise the
intersections of $T_i$ with its predecessor and successor have disjoint vertex
sets. The first contains the start of the segment and the second its end. Since
the total counts vanish, the signed vector of the segment can be nonzero only on
shared edges. Each such edge lies entirely in one of the two intersections. Hence
the boundary sums to zero over the first intersection, although that set contains
exactly one endpoint of the segment. This contradiction completes the induction.
\end{proof}

We return to \eqref{eq:closed}. The factors $C_i$ obtained above are loop groups
of embedded inverse graphs. To test a fixed free word $w$ against $C_1\cdots C_t b$
we append a path spelling the freely reduced form of $b w^{-1}$ on a line with
reverse edges. The line embeds in a finite $\mathbf H$ action. Indeed, its distinct
prefixes are distinct free words, so residual finiteness in $\mathbf H$ and a
finite product separate them in a regular action. Every walk between the prescribed
endpoints reads the same group element. If $w$ belongs to the closure, there are
paths satisfying the finite test for $Q_{t+1}$. Lemma~\ref{lemma:paths} now yields
an actual product for $w$. This proves closedness and hence \eqref{eq:closed}.
Only the construction of the first quotient $Q_1$ requires extensions of the
individual graphs. The iteration needs no further hypothesis on their product.

Together with the graph computation of the closed factors,
this proves the assertions for $\Gp$ and $\Gall$. For
solvable groups it shows that computability of subgroup
closures implies decidability of \eqref{eq:neutral}.

\subsection{Finite nilpotent images}\label{nil}

Uniformity in the prime allows us to treat the nilpotent
basis by the product criterion of Almeida, Shahzamanian and
Steinberg~\cite[Proposition~2.2 and Theorem~2.7]{Nil}. We
give the argument for the precise input \eqref{eq:neutral},
since one of the choices must be independent of the prime.

\begin{prop}[Prime decomposition]\label{prop:nil}
For one product $T=H_1\cdots H_t b$ of the form
\eqref{eq:products},
\[
       1\in\operatorname{cl}_{\Gnil}(T)
       \quad\Longleftrightarrow\quad
       1\in\operatorname{cl}_{\Gp}(T)
                        \quad\text{for every prime }p .
\]
The condition on the right is decidable by finitely many prime
tests, with the finite list computed from the subgroup generators.
\end{prop}
\begin{proof}
The equivalence rests on the decomposition of a finite nilpotent group
as the direct product of its Sylow subgroups. Indeed, every proper
subgroup of a nilpotent group is properly contained in its normalizer,
as one sees from the first term of the upper central series escaping
the subgroup. A Sylow normalizer is self-normalizing, since its
designated Sylow subgroup is unique there and hence characteristic.
Thus the Sylow subgroups are normal and commute pairwise by their
coprime orders. Conversely, finite $p$-groups are nilpotent by the
center argument, and direct products preserve nilpotence.

For a given map to this product, each subgroup image is the
product of its projections. Indeed, raising an element to
an exponent congruent to one modulo the order of one Sylow
factor and zero modulo the orders of the others isolates that
component. This applies separately to each $H_i$. Thus we
can combine the witnesses for the projected products in the
original order of the factors to obtain a witness for the given
map. The converse follows by taking a $p$-group as target.

To make the test effective, we list the candidate quotient graphs
for every $H_i$ as in the computation of the closed factors. For
a candidate of rank $r$ the intrinsic density condition is full
row rank modulo $p$ of the $r$-row matrix of exponent vectors.
For $r=0$ the condition always holds. For positive $r$, if there are
fewer than $r$ columns or every $r\times r$ minor vanishes over the
integers, this candidate fails at every prime. Otherwise
the exceptional primes divide the greatest common divisor of
the absolute values of the $r$-rowed square minors. These tests
depend only on the original graph and its quotient. Outside the
finite union of exceptional sets the list of passing candidates
is constant for each $H_i$. So too are the greatest passing
subgroup and the product of the closures in \eqref{eq:closed}.
It therefore suffices to test all exceptional primes and one
other prime. Free cancellation then decides the condition.
\end{proof}

Since closure commutes with finite unions, for the union
in \eqref{eq:products} \emph{one itinerary must pass at
every prime}. For example, in the additive free group
$\mathbb Z$, the union of the cosets $1+2\mathbb Z$ and
$1+3\mathbb Z$ has zero in its $p$-closure for every $p$.
Indeed, for each prime at least one step is a unit modulo
every power of that prime. Yet reduction modulo six excludes
zero from both cosets. Thus allowing the itinerary to
depend on the prime would give an incorrect algorithm.

For a specified finite set of allowed primes the same proof
requires only the tests for those primes. For a specified
infinite decidable set we test the allowed exceptions and find
one allowed prime outside them. Here we use the promise of
infinitude. We need no uniform test for infinitude of the set
accepted by a program. Together with Proposition~\ref{prop:nil}
this completes the proof of Corollary~\ref{cor:effective}.

\section{The solvable basis and prosolvable closure}\label{solvable}

In this section and the next two we return to order with group predicates
and no successor. For any full group basis as above, \eqref{eq:neutral}
reduces uniformly in the alphabet to positive stream separation at
level one. Indeed, for a fresh letter $\#$ we consider the languages
\begin{equation}\label{eq:sentinel}
             \{\#^\infty\},\qquad V\#^\infty .
\end{equation}
If \eqref{eq:neutral} fails, we extend a witnessing coordinate by mapping $\#$ to one.
The occurrence of a marker $\#$ with prefix value one then separates the two languages.
Conversely, suppose \eqref{eq:neutral} holds. Restricting any joint coordinate of a
proposed separator to $A$, we obtain a word of $V$ mapping to one. Prepending this
word to the first stream preserves every true level-one product, since we can shift
the same markers to the right. Thus the pair in \eqref{eq:sentinel} is inseparable
precisely when \eqref{eq:neutral} holds. For a selected family of coordinates the
same argument applies if we extend the basis by pullback under erasure of $\#$.

\begin{lemma}[Legal continuations]\label{lemma:continuations}
In a finite strongly connected graph of partial injections based at $o$,
suppose legality of streams from $o$ is defined in $B_1$ using a
coordinate $\eta$ and at most $h$ markers per product. Let $J$ be the
image of the legal loops at $o$. Vertices with equal path cosets
modulo $J$ admit exactly the same legal infinite continuations.
\end{lemma}
\begin{proof}
By the loop calculation of \sect{bases}, $J$ is a subgroup and
the paths to each vertex have images filling one right coset of $J$.
Prepending loops, choose paths $u,v$ to the two vertices with
$\eta(u)=\eta(v)$. Complete each to a loop. Append a loop of inverse
image to each completion and concatenate the results to obtain a
loop $s$ of image one. Thus $s$ contains every prefix-annotated
letter of $u,v$. For any stream $z$,
\[
                   s^{h+1}u z,\qquad s^{h+1}v z
\]
agree on annotated scattered subwords of length at most $h$. The
common prefix supplies any required sequence from before $z$,
one letter per copy, and the decorated tails agree. By \sect{logic} the two
streams have the same legality, as claimed.
\end{proof}

\begin{theorem}[The solvable basis]\label{thm:solvable}
For the basis $\Gsol$, the following seven problems are algorithmically equivalent,
allowing finite changes of alphabet.

\begin{enumerate}
\item Deciding \eqref{eq:neutral} on arbitrary regular languages.
\item Deciding covering uniformly in $k\ge1$ for both $P_k$ and $B_k$ on streams.
\item Deciding positive level-one separation on streams.
\item Deciding Boolean level-one membership on streams.
\item Deciding positive level-one membership on streams.
\item Deciding whether a finite list of partial injections on a finite set extends to
permutations of a common finite superset generating a solvable group.
\item Computing generators for the prosolvable closure of a finitely generated
subgroup of a finite-rank free group from a finite generating list.
\end{enumerate}

In items 4 and 5 it suffices to allow, respectively, binary deterministic
safety languages and their complements.
\end{theorem}

\begin{proof}
We first relate the stream problems to the neutral-element test. By Theorem~\ref{thm:transfer},
1 implies 2, which in turn implies 3, 4 and 5. The pair in \eqref{eq:sentinel} gives 1
from 3 by reversing the answer. The quotient graphs in \sect{bases} give 7 from 6, and
\eqref{eq:products}--\eqref{eq:closed} give 1 from 7. It remains to derive 6 from each of 4 and 5.

\paragraph{A path language.}
To relate extensions to membership, we view the partial injections as labeled edges
and add inverse edges with fresh reverse letters. It suffices to treat each connected
component separately. A common extension embeds each component, and the disjoint union
of extensions gives a group contained in a product. In one component we fix a vertex
$o$ and add a letter $\#$ defined only as a loop at $o$. Let $K$ be the regular safety
language of streams following defined paths from $o$. Its deterministic automaton
enters a permanent rejecting sink at the first undefined instruction. We claim that
\begin{equation}\label{eq:safety}
 \text{extension exists}\quad\Longleftrightarrow\quad K\in B_1
       \quad\Longleftrightarrow\quad A_{\mathrm{ext}}^\omega\setminus K\in P_1,
\end{equation}
where $A_{\mathrm{ext}}$ consists of the forward, reverse and new letters.
Given an extension, we let reverse letters act by the inverse permutations
and $\#$ by the identity. A violation occurs when the prefix preceding a
letter sends $o$ to a vertex where the letter is undefined. We regard every
instruction as undefined outside the original graph. This detects the first
violation and accepts no legal run. Thus the complement is a finite union of
one-marker products. Complementation gives the middle assertion from the last.

Conversely, if $K\in B_1$, take a defining joint coordinate $\eta$
with a finite marker bound. Reverse letters may have independent
images. The cosets of Lemma~\ref{lemma:continuations} distinguish
the vertices. Indeed, follow a return path from the second vertex by
$\#^\infty$. From a distinct first vertex that path is undefined or,
by injectivity, ends away from $o$. Right multiplication by the forward
letter images on $J\backslash\eta(A_{\mathrm{ext}}^*)$ therefore extends
the prescribed edges and generates a solvable group, proving \eqref{eq:safety}.

So far the argument works for any pseudovariety of finite groups, since it
uses only subgroups, quotients and finite products. For the binary restriction
we shall also use solvability of a cyclic extension of a direct power.

\smallskip
\noindent\emph{Two letters suffice.} The idea is to assign each partial
instruction its own layer. The extra instruction must detect a failed return
and still allow a legal infinite continuation after a successful one.

We index the forward and reverse letter types and the extra test letter $\#$ by
$0,\ldots,m-1$, with $\#$ at $j_*$. The binary graph has vertices $(v,j)$, with $j$
taken modulo $m$, and letters $x,y$. The letter $x$ advances the layer cyclically.
The partial injection $y$ at layer $j$ executes the corresponding old instruction
within that layer. From the initial vertex $(o,0)$ we obtain the safety language
$K'$ of paths in this graph. All vertices communicate, since we can cycle to each
required forward or reverse instruction. Let $w_j=x^j y x^{m-j}$. On layer zero
this word executes instruction $j$ and returns to layer zero whenever defined.

A finite solvable extension on a set $T$ with group $G$ yields an extension of the binary graph
on $T\times\mathbb Z/m$. We use the chosen permutations and their inverses on the instruction
layers and the identity on the test layer. The resulting group is contained in $G^m\rtimes C_m$
and hence solvable. The first-violation test again defines the complement of $K'$ in $P_1$.

Conversely, for $K'\in B_1$ apply Lemma~\ref{lemma:continuations}
at $(o,0)$ with a defining coordinate $\eta$. We need injectivity
only on layer zero. A return path from the second vertex there has
layer displacement zero. Follow it by $w_{j_*}x^\infty$. From any
other vertex on that layer the return is undefined or ends in layer
zero away from $o$, so the test fails. Thus the cosets distinguish
layer zero and right multiplication by the images of the forward
$w_j$ extends the original instructions in a solvable group.
No independence of the coded images is required.
\end{proof}

Computing the derived series decides solvability for a given
multiplication table but leaves the quantifier over all finite
solvable images untouched. Thus Theorem~\ref{thm:solvable}
identifies the problem posed in~\cite{MO} without resolving it.

\section{Density, abelian refinements and derived length}\label{density}

The quotient graphs give another way to approach the closure problem. It
would suffice to decide whether a finitely generated subgroup is dense in a
finite-rank free group. Indeed, the closure is the greatest loop subgroup of
a quotient graph in which the input is intrinsically dense. Conversely, given
a closure algorithm we can decide density by testing whether the closure
contains the free generators. The trivial free group requires no test.

\subsection{An integral criterion for density}

Let $F_r$ be free on $a_1,\ldots,a_r$, $r>0$, and let
$H=\langle h_1,\ldots,h_m\rangle$. If $H$ has proper image in a finite
solvable quotient, there is a nontrivial affine action in which $H$ fixes
a point. For each fixed linear quotient, the matrix below will allow us
to dispense with the choice of translation module and characteristic.

Given an epimorphism $\pi:F_r\to D$ onto a finite
solvable group, let $R_d f(x)=f(xd)$ on integer-valued
functions on $D$. Then $R_d R_e=R_{de}$. In the affine
calculations we use left actions and compose functions.
For unknown vectors $v_i\in\mathbb Z^D$ we set
\[
 c(a_i)=v_i,\qquad c(a_i^{-1})=-R_{\pi(a_i)^{-1}}v_i,\qquad
 c(uv)=c(u)+R_{\pi(u)}c(v).
\]
Cancellation of inverses makes this map well defined. The integer matrix
$J_\pi$ taking $(v_i)_i$ to $(c(h_j))_j$ has size $m|D|$ by $r|D|$. We compute
it by reading the words and adding a signed permutation matrix at each step.

\begin{prop}[Integral criterion]\label{prop:integral}
The subgroup $H$ is prosolvably dense if and only if every such $J_\pi$ has an
integral left inverse.
\end{prop}
\begin{proof}
We first interpret failure of the matrix condition for a fixed $\pi$. By Smith normal form,
an integral left inverse fails to exist precisely when the kernel is nonzero modulo some prime
$p$. If the rational column rank is deficient, $p=2$ suffices. Otherwise a prime dividing
a nonunit Smith factor divides every maximal minor and is at most $\max(2,L^{r|D|})$, where
$L=\max(1,|h_1|,\ldots,|h_m|)$. Indeed, the row norms are at most $L$ and the volume of
the parallelepiped of any square submatrix is bounded by the product of its row norms.

A nonzero kernel vector gives a homomorphism into the finite solvable semidirect
product $\mathbb F_p^D\rtimes D$ by $w\mapsto(c(w),\pi(w))$. In the associated
affine action $H$ fixes zero and some generator moves it. Thus density fails.

Conversely, choose a smallest finite solvable image $G$ in which
the image $S$ of $H$ is proper. Inside the last nontrivial derived
term choose a minimal nontrivial normal subgroup $V$ of $G$. It is
abelian. For a prime $p$ dividing the order of a nonzero element,
the $p$-torsion in $V$ is nonzero and characteristic, hence all of
$V$. Thus $V$ is a vector space over $\mathbb F_p$.
Minimality of $|G|$ gives $SV=G$. Since $V$ is abelian, $S\cap V$
is normal in $SV$ and hence trivial by minimality of $V$ and $S<G$.
Thus $G=V\rtimes S$. Project to $D=S$ by $\pi$. The translation
cocycle $c_0$ vanishes on $H$ but some $c_0(a_i)\ne0$, since the
generators map onto $G$. Choose a linear functional $\lambda$ nonzero
on that vector. Then $\Psi(z)(d)=\lambda(dz)$ satisfies
$\Psi(gz)(d)=\Psi(z)(dg)$ even if the action has a kernel.
Thus $(\Psi(c_0(a_i)))_i$ is a nonzero kernel vector of $J_\pi$
modulo $p$.
\end{proof}

\begin{example}[What exponent sums miss]
$H=\langle a,b^2ab^{-1}\rangle$ has full integral abelianization. It is dense for
every finite $p$-group basis. In the affine action over $\mathbb F_3$ given by
$a(x)=-x,\ b(x)=x+1$ with function composition, both generators of $H$ fix zero, and
$b$ does not. The linear group here is $C_2$. The trivial $D$ gives a unimodular
matrix, whereas for $\pi(a)$ the swap, $\pi(b)=1$, the two block rows of $J_\pi$ are
$(I,0)$ and $(I,2I-R_{\pi(a)})$. Its determinant is three. Thus a single nontrivial
linear quotient detects a failure invisible in the exponent sums.
\end{example}

\subsection{Testing all abelian refinements at once}

\begin{theorem}[Abelian refinements]\label{theorem:refinement}
Given generators $h_1,\ldots,h_m$ in $F_r$ and an epimorphism
$\sigma:F_r\to Q$ onto a finite solvable group, one can decide
whether $J_\pi$ has an integral left inverse for every epimorphism $\pi:F_r\to D$
onto a finite group with $\sigma=\rho\pi$ and $\ker(\rho:D\to Q)$ abelian. Neither
the order nor the exponent of the abelian kernel is prescribed.
\end{theorem}
\begin{proof}
To treat all the refinements at once, we set $K=\ker\sigma$, $T=K/[K,K]$ and
$E=F_r/[K,K]$. A spanning-tree basis of the finite Cayley graph of $Q$ identifies
$T$ with a free abelian group and gives its coordinates effectively. For each
$q\in Q$ we choose a representative word $s_q$. Every element of $E$ has a unique
expression $t s_q$ with $t\in T$. In $E$, right multiplication by a word $w$ acts by
\[
         t s_q\longmapsto (t+\tau(q,w))s_{q\sigma(w)},
 \qquad \tau(q,w)=[s_q w s_{q\sigma(w)}^{-1}]\in T.
\]
Here the brackets denote abelianization in $K$. By the identity
$\tau(q,uv)=\tau(q,u)+\tau(q\sigma(u),v)$ we can replace the regular
operators in the matrix construction by the $|Q|\times|Q|$ monomial matrices
\[
         (R_w f)(q)=X^{\tau(q,w)}f(q\sigma(w))
\]
over the Laurent ring $\mathbb Z[T]$. We obtain a finite rectangular
matrix $J$ with $r|Q|$ columns. We claim that all refinements pass
if and only if the minors of size $r|Q|$ generate the unit ideal.

Suppose the minors generate the unit ideal. As $S$ ranges over the row selectors giving
square matrices $SJ$, there are coefficients $b_S$ with $\sum_S b_S\det(SJ)=1$. Then $\sum_S
b_S\operatorname{adj}(SJ)S$ is a left inverse over the ring.

In each of the indicated refinements the image of $K$ is abelian, so
$[K,K]\subseteq\ker\pi$. Hence $D$ is a quotient of $E$ by a finite-index
subgroup of $T$ normal in $E$. We substitute for each monomial the translation
of functions on this finite abelian quotient of $T$, translating the argument by
the exponent of the monomial. This recovers $J_\pi$ and an integral left inverse.

Conversely, if the ideal is proper, there is a homomorphism to a finite field
annihilating it. Indeed, the quotient by a maximal ideal containing it is a field
finitely generated as a ring over $\mathbb Z$. Among its generators we choose a
maximal algebraically independent subset over the prime field. In the polynomial
ring on these elements over $\mathbb Z$ in characteristic zero or $\mathbb
F_p$ otherwise, we invert one nonzero element clearing the denominators in
the remaining monic equations. The field is integral over this localization.
A subring over which a field is integral must itself be a field, as one sees
by applying a monic equation to the inverse of any nonzero element.

In characteristic zero any prime that does not divide all coefficients of
the inverted polynomial remains a nonunit. In positive characteristic, if a
variable is present, any irreducible in that variable not dividing the inverted
polynomial remains a nonunit. There are infinitely many such irreducibles, by
factoring one plus the product of any proposed complete list. Thus the field
must be a finite extension of a prime field of positive characteristic.

The specialization gives a character $\chi:T\to k^\times$ into this finite
field and a nonzero null vector of the evaluated matrix. Let $m=|k^\times|$.
Then $E/mT$ is an allowed finite refinement. A vector $f$ in one input block
over $Q$ lifts to the function $t s_q\mapsto\chi(t)f(q)$ on this quotient.
By the displayed multiplication law this lift intertwines the specialized
operators with the regular ones. We thus obtain a nonzero kernel vector
over $k$ for this refinement, which precludes an integral left inverse.

The ideal test therefore terminates. We interleave enumeration of Laurent combinations
equal to one with enumeration of finite fields and nonzero values of the variables
annihilating all minors. If there are fewer rows than columns, the ideal is zero.
\end{proof}

The case $Q=1$ treats all abelian linear images at once.
For either search, density is decidable exactly when a computable
function of the input words bounds the order of some failing group
on every nondense input. Indeed, failure at $D$ gives failure at
$Q=D$ with trivial kernel, and failure at a fixed $Q$ yields a
finite refinement $D$. A bound permits finite enumeration of tables
and generating tuples, using Proposition~\ref{prop:integral} or
Theorem~\ref{theorem:refinement}. Conversely, decide density first,
return one on dense inputs and enumerate the chosen witnesses on
negative inputs until one fails. By Theorem~\ref{thm:solvable} and
the density reduction, either bound would suffice for all seven problems.

\subsection{No absolute bound on derived length}

A fixed bound on derived length might be imposed either on the
groups used to test density or on the groups supplying predicates
for a language. We consider these questions separately.

\begin{prop}[First failure at a prescribed derived length]\label{prop:depth}
For every $d\ge1$ there exists a two-generator subgroup of $F_2$ mapping onto the
image of $F_2$ under every map to a group of derived length at most $d$, yet failing
in a finite group of derived length $d+1$. Write $G^{(0)}=G$,
$G^{(i+1)}=[G^{(i)},G^{(i)}]$.
\end{prop}
\begin{proof}
We begin by constructing a finite $2$-group $D$ generated by two elements and
of derived length $d$. The free group on $a,b$ contains a free pair in its
commutator subgroup. Indeed, a reduced word argument shows that the elements
$b_i=a^i b a^{-i}$ for $0\le i\le3$ freely generate, so $b_0 b_1^{-1},b_2 b_3^{-1}$
give such a pair. Iteration and the power-series construction above give a
finite $2$-group image with nontrivial $(d-1)$st derived subgroup. The quotient
by its $d$th derived subgroup has the required length. Indeed, a nontrivial
finite $2$-group has nontrivial center, so induction on the order gives
solvability and the $d$th term is strictly smaller than its predecessor.

The regular module over $\mathbb F_3$ has an irreducible summand $V$ on which
$D^{(d-1)}$ acts nontrivially. Indeed, averaging a projection onto any invariant
subspace over $D$ gives an invariant complement, and the regular action is
faithful. We claim that in $G=V\rtimes D$ we have $G^{(d)}=V$. At each of
the first $d$ steps the commutators of $V$ with the current derived subgroup
of $D$ span a nonzero $D$-invariant subspace of $V$, hence all of $V$.

We can lift the two generators $x,y$ of $D$ to elements of $G$ whose
affine actions on $V$ have no common fixed point. Indeed, for each $z\in V$
exactly one pair of translations, $(z-xz,z-yz)$, fixes $z$. Thus at most
$|V|$ of the $|V|^2$ pairs are excluded. The subgroup generated by the
lifts projects onto $D$, so its intersection with $V$ is an invariant
subspace. If the intersection is $V$, the lifts generate $G$. Otherwise the
intersection is zero by irreducibility. The subgroup would then have order
$|D|$ and would fix the average of the orbit of zero, a contradiction.

We multiply each of the two free generators on the left by a word in
$F_2^{(d)}$ whose image cancels its translation. Such words exist by
surjectivity onto $G$. The two modified words generate the required subgroup.
Their images in $G$ fix zero, while modulo $F_2^{(d)}$ they are the original
generators. Thus the correcting words vanish in every group of derived
length at most $d$. In particular, restricting the combined Laurent test to
$Q$ of derived length at most $d-2$ misses this failure for $d\ge2$, since
the abelian refinement and the affine witness add at most two layers.
\end{proof}

\begin{example}[A metabelian test and a quotient of order $24$]
For $d=2$ put $c=[[a,b],[a,b^{-1}]]$, using $[x,y]=xyx^{-1}y^{-1}$. The words $a,cb$
still generate the full image in every metabelian quotient. On $\{0,1,2,3\}$ use
right actions $a=(0\ 1)$ and $b=(0\ 1\ 2\ 3)$, which generate $S_4$ by conjugating
the transposition around the cycle. Here $c=(0\ 3)(1\ 2)$ and $cb=(1\ 3)$, so $a,cb$
generate the stabilizer of $2$. The normal chain through $A_4$ and the Klein four
group has abelian factors. The Klein four group acts regularly on the four points. Identifying
it with $\mathbb F_2^2$ and taking $2$ as origin, the stabilizer acts
faithfully by permuting the three nonzero vectors. The resulting linear
quotient is $S_3$, equivalently the action on the three partitions into
two pairs. It gives a failure of the integral criterion in characteristic
two.
\end{example}

\begin{prop}[No fixed cutoff for binary streams]\label{prop:streamdepth}
For every $d\ge1$ there is a binary safety language in $B_1(\Gsol)$ whose complement
is in $P_1(\Gsol)$, neither definable at \emph{any} finite level over the groups of
derived length at most $d$.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:depth} there is a finite solvable group
$G$ of derived length $d+1$. In its right regular action each
group element has its own instruction, and we add a test defined
only at the identity. The binary layer construction following
\eqref{eq:safety} gives a safety language with the stated
positive and Boolean properties by the first-violation test.

A putative definition at any finite level (complemented if necessary)
uses one joint coordinate $\theta$ of derived length at most $d$.
On words $u$ of complete instructions let $\alpha(u)$ be the product in
$G$, $c(u)$ the binary code and $\delta(u)=\theta(c(u))$.
If $\delta(u)=1$, apply \eqref{eq:powers} in the basis of $\theta$ alone
to $w=c(u)$. The limits $w^\omega,w^\omega w$ agree at the level of
the definition. Appending $w_{j_*}x^\infty$ preserves agreement.
By clopenness, for all sufficiently large $r$ the definition gives
the same answer on
\[
 w^{r!} w_{j_*}x^\infty,\qquad w^{r!+1} w_{j_*}x^\infty .
\]
Yet $\operatorname{ord}(\alpha(u))\mid r!$ eventually, so if $\alpha(u)\ne1$
only the first stream reaches the identity for the test instruction.
Thus $\ker\delta\subseteq\ker\alpha$ and $G$ is a quotient of the
image of $\delta$ by \sect{logic}, a contradiction.
\end{proof}

\section{When membership in the basis is decidable}\label{negative}

\begin{theorem}[Limits of a membership oracle]\label{thm:negative}
On a two-letter alphabet there is a fixed quotient-closed Boolean
group basis generated by selected prime-cyclic coordinates.
On a fixed five-letter alphabet there is a full group basis given by
all assignments into a decidable pseudovariety of metabelian groups.
In each example finite-word basis membership is decidable, whereas
membership, separation and covering on streams are undecidable
for each of $P_1$ and $B_1$.
\end{theorem}

We give separate reductions for the two alphabets. Both use the
undecidability of halting on empty input. Indeed, a decision
procedure for this problem would also decide whether a program
halts on its own code, since the input can be built into the
program. A program that runs forever precisely when the procedure
predicts a halt then gives a contradiction on its own code.

\subsection{Selected prime cycles}

We work over $A=\{a,b\}$ and number the machines by $i\ge0$. At stage $s$
we let $k_s$ be the least positive integer strictly larger than all earlier
choices and distinct from $k_i$ modulo each prime $p_i$ already issued. Such
integers exist by the Chinese remainder theorem, since we can choose an allowed
residue for each prime. We now consider, in increasing order, the unserved
machines $i\le s$ seen to halt within $s$ steps. To each such machine $i$
we assign the least unused prime $p_i>\max(2,s,k_s)$ and the coordinate
\[
        \eta_i(a)=1,\qquad \eta_i(b)=-k_i
               \quad\text{in }\mathbb Z/p_i\mathbb Z.
\]
Our basis consists of the languages recognized by finite products of the issued
coordinates, including the empty product. It is quotient-closed and Boolean. To
decide membership for a language of syntactic monoid size $m$, we simulate through
stage $m$ and test recognition by the joint coordinate issued so far. The transition
monoid of the minimal complete automaton gives the syntactic monoid. Recognition
amounts to constancy of acceptance on each fiber, which we can check in a product
automaton. This finite simulation suffices because $a$ generates the full product
for every finite subfamily by coprimality. A syntactic quotient of size $m$ kills
all factors of prime order greater than $m$, including every factor issued later.

We can compute $k_e$ by finite simulation. Let $x_e=(a^{k_e}b)^\infty$. If machine
$e$ halts, its coordinate detects every deviation from this stream. Indeed, we allow
$a$ only at prefix residues $0,\ldots,k_e-1$ and $b$ only at $k_e$. These rules
force the stream by induction, and the language of violations belongs to $P_1$.

If the machine never halts, $k_e-k_i$ is nonzero modulo each issued prime. For
earlier issues this follows from the choice of residues, and for issues from stage
$e$ onwards from the strict bound on the prime. Thus $a^{k_e}b$ generates every
finite joint image. Every letter occurs infinitely often at every group value in
the annotated stream, and likewise on $a x_e$. The two distinct streams therefore
have the same annotated scattered subwords at every finite budget. We conclude that
\begin{equation}\label{eq:cycles}
 \{x_e\}\in B_1\quad\Longleftrightarrow\quad
 A^\omega\setminus\{x_e\}\in P_1\quad\Longleftrightarrow\quad
          \text{machine }e\text{ halts}.
\end{equation}
We have thus obtained a single fixed basis with decidable membership. The
choice of letter assignments matters here, since allowing all assignments to
all finite abelian groups gives the decidable case of \sect{bases}. Either
separation or covering would decide membership by the complement query.

\paragraph{A finite basis presented by a program.}
A promise that the algebra is finite still leaves a uniformity problem if only a membership
program is given. To a machine that never halts we associate the trivial basis. If it halts,
we use the coordinate $a\mapsto1,\ b\mapsto-1$ modulo the first prime greater than both two
and the halting time. On a language of syntactic size $m$ the program simulates the machine
through time $m$. A later prime cannot recognize a nonconstant language of that size. If the
machine halts within this time, the program tests recognition by the specified coordinate.

This gives a total membership program uniformly in the machine. In the
halting case the prefix rules put the singleton $(ab)^\infty$ in $B_1$ and
its complement in $P_1$. In the trivial case $(ab)^\infty$ and $a(ab)^\infty$
have the same scattered subwords. Thus the finiteness promise alone does
not give the uniformity available for an explicitly tabulated basis.

\subsection{A decidable pseudovariety of metabelian groups}

We now allow all assignments of letters to group elements. In 2003
Auinger and Steinberg~\cite{AS03} constructed a metabelian pseudovariety
with decidable group membership and an undecidable extension problem
for partial permutations. Here we give explicit words $a,w_i$ whose
subgroup detects the missing factor and use them to reduce halting
to level-one membership on streams.

\paragraph{The generating groups.}
Let $p_i$ enumerate in increasing order the primes congruent to $3$ modulo $4$. There
are infinitely many, since four times the product of any proposed complete list minus
one has a prime divisor congruent to $3$ modulo $4$ outside the list. We include every
cyclic group of order $2p_i$. If machine $i$ halts at step $t$, we also include
\[
         G_i=\mathbb F_{q_i}\rtimes C_{2p_i},
\]
where the cyclic factor acts by a scalar of order $2p_i$ and $q_i>t$ is a
prime congruent to $1$ modulo $4p_i$. We can make this choice effectively. For
$p=p_i$ let $u$ be the product of $2p$ and all primes $\le t$. A prime divisor
$q$ of $(u^{2p}+1)/(u^2+1)$ divides neither $u$ nor $2p$. If $u^2=-1\bmod q$,
the alternating quotient evaluates to $p\bmod q$, a contradiction. Hence
$u\bmod q$ has order $4p$, so its square is the required scalar. We take
the least such prime divisor. In particular, no $q_i$ is a $p_j$.

We denote by $\mathbf U$ the class of quotients of subgroups of finite products
of these groups. It is a pseudovariety, since a subgroup of a quotient lifts
to a subgroup. Every group in the class has abelian derived subgroup.

To decide membership for a group of order $m$, we first bound the types of
factors needed in a presentation of the group as such a quotient. We may project
away the translation factors with $q_i>m$. The kernel on the presenting subgroup
has order divisible only by primes greater than $m$, so it maps trivially. We
can split the remaining cyclic factors of order $2p_i$ into factors of orders
$2,p_i$ and again discard those of order greater than $m$. Only finitely many
types remain. We can compute them by simulating the machines with $p_i<m$
through time $m$ (since $q_i>p_i$) and including the available cyclic factors.

We can also bound the number of factors of each type in a finite list. Indeed,
we need only lift each of the $m$ quotient elements and restrict to the subgroup
generated by these lifts. Coordinates of the same type with identical tuples of
generators need occur only once, leaving at most $|G|^m$ copies of type $G$. We can
enumerate the subgroups and homomorphisms for the remaining finite possibilities.
Membership in the full basis is therefore decidable by computing the syntactic
monoid, since recognition by a group implies that the syntactic monoid divides it.

\paragraph{Two words detecting a missing factor.}
For each $i$ we consider the polynomials
\[
 F_i(X)=\frac{X^{p_i}+1}{X+1},\qquad C_i(X)=\frac{F_i(X)-1}{X-1}.
\]
Both are integral since $p_i$ is odd. Let $z=aba^{-1}b^{-1}$. In a
metabelian group we denote by $X$ conjugation by $a$ on the abelian
derived subgroup. A polynomial acting on $z$ stands for a product
of the corresponding conjugates with signed integer powers. Thus
\[
     w_i=(C_i(X)z)b,\qquad [a,w_i]=F_i(X)z
\]
are expressed by ordinary signed words. The second identity follows
by commuting $a$ past the initial factor in the derived subgroup.

Suppose machine $i$ never halts. In every image in $\mathbf U$ the elements
$a,w_i$ generate the same subgroup as $a,b$. Indeed, we lift the pair to a
presenting subgroup of a product. In each noncyclic factor $G_j$ we have $j\ne i$,
and conjugation on the translation line is a scalar $\lambda$ of order dividing
$2p_j$. The scalar $F_i(\lambda)$ is nonzero. A root other than $-1$ would have
order $2p_i$ in this odd characteristic, and at $-1$ the value is $p_i\ne0$.

Thus $F_i(X)$ is injective on the derived subgroup of the product and
acts as an automorphism on the finite additive subgroup generated by
all $X^k z$. Consequently the conjugates of $[a,w_i]$ by powers of $a$
generate that same additive subgroup. We recover $C_i(X)z$ and hence
$b$ in $\langle a,w_i\rangle$. The assertion passes to the quotient.

If machine $i$ halts, we work in $G_i$ with $a$ the prescribed scalar $\lambda$
and $b$ translation by one. Then $z$ translates by $\lambda-1$ and $w_i$
translates by $F_i(\lambda)=0$. Thus $a,w_i$ fix zero and $b$ moves it.

To pass back to streams, we draw loops reading $a,w_i$ at a basepoint and a path
reading $b$ from there to a distinct point, interpreting inverses by reverse
edges. We enumerate the finitely many vertex identifications that keep the two
points distinct and yield deterministic inverse graphs. Some such graph extends
in $\mathbf U$ if and only if machine $i$ halts. Indeed, in the halting case
we use the affine action as a right action $x\cdot g=g^{-1}(x)$ and identify
coincident vertices along the paths. Inversion preserves the stabilizer of
zero, so the two loops return to zero and $b$ does not. In the other case the
generation assertion forces $b$ to fix the basepoint in any extension.

The argument for \eqref{eq:safety} applies to $\mathbf U$ without
the binary encoding. The finite list of quotient graphs thus
gives a reduction to $B_1$ membership of safety languages or
$P_1$ membership of their complements over the fixed alphabet
$\{a,b,\bar a,\bar b,\#\}$. Each barred letter is a separate
instruction for traversing an edge in reverse, and $\#$ tests return
to the basepoint. The complement query again rules out algorithms for
separation and covering. This proves Theorem~\ref{thm:negative}. The
pseudovariety in this example is a proper subclass of the solvable
groups. The case of all finite solvable groups remains open.

\section{Scope of the algorithm and finite checks}\label{checks}

For a given level and labeling, Theorem~\ref{thm:transfer} yields
a single finite structure. Its size is determined by the successful
search of Lemma~\ref{lemma:stop}, for which we give no explicit running time
bound. For $\Gsol$ the remaining problem can be stated entirely in
terms of the Laurent matrices of Theorem~\ref{theorem:refinement}.
Is there a total computable function of the input words bounding
the order of a failing $Q$ for every nondense subgroup? Propositions
\ref{prop:depth} and~\ref{prop:streamdepth} exclude a fixed derived
length cutoff for density and for binary streams, respectively.
An input-dependent bound remains open.

A second question concerns the shape of comparison trees.
Proposition~\ref{prop:finitetests} allows arbitrary mixtures
of positive indices. On streams, \sect{three} treats the first
three indices together for a finite coordinate. The proof uses
the alphabets to align different high exits. For arbitrary
mixtures one would have to account for the different lower
comparisons required at a common period. The failure of the
alphabet argument at level four leaves this question open.

\subsection{What is checked on finite inputs}

The finite calculations in \texttt{verify.py} use two representations
of bounded tests. We first give quantitative bounds complementary to
Lemma~\ref{lemma:power}.
Fix a coordinate $\theta$ and a marker bound $h$. The raw type at
depth zero is $\theta$ on finite words and constant on streams. At
depth $a>0$ we record the set of tuples of at most $h$ markers and depth-$(a-1)$ gap types,
including the zero-marker tuple. By induction the cells of these types belong to $B_a$.
Every finite list of $B_i$ tests is determined by a type of depth $i$ for a sufficiently
large $h$ and a suitable joint coordinate. Refining the coordinate or increasing $h$
preserves all earlier information. The types of the factors determine the product type
by recursive splitting of the crossing gap. These assertions extend by continuity.

First, infinite repetitions of nonempty blocks of the same type have
the same type. At depth zero this holds by definition. For ordinary
blocks at positive depth we match the entire tuple in each marked block,
use the zero-marker data on intervening blocks and apply induction to
the infinite remainder. Combining gap types gives both inclusions.
Approximation within the clopen type cells extends this to limit blocks.

Second, the powers of a block of $\theta$-value one
have constant depth-$a$ type for all exponents at least $T_a$, where $T_0=0$ and
$T_a=h+(h+1)T_{a-1}$. At depth zero all products are one. For $a>0$
at most $h$ distinct blocks carry markers. We match these
blocks and each intervening count of unmarked blocks, keeping the count exact below
$T_{a-1}$ and allowing any count at least $T_{a-1}$ otherwise. Indeed, if $b\le h$
blocks carry markers, truncating each of the $b+1$ counts at $T_{a-1}$ leaves at most
$b+(b+1)T_{a-1}\le T_a$ blocks. Some count must be at least $T_{a-1}$, since otherwise
the original exponent would be below $T_a$. We can put any excess in the new exponent
into one such gap. The gap types agree by induction, and approximation within the
identity fiber extends the argument to limit blocks.

In this representation, inclusion of rows requires a match with
\emph{equal} lower types and thus tests finite unions of products of
the exact lower cells at that precision.
In the bounded game each row of the first word must have a
matching row of the second with the same marker letters, but
the gaps are compared in the \emph{reverse} direction one
round down. The base comparison is equality of finite products
or the constant stream type. For a fixed initial state the
marker letters and the products on finite gaps determine the
decorated markers. On finite words the terminal states must
also be compared. The script checks this recursive comparison
against an independent order game on decorated words. It uses
both constructions only at the specified finite budgets.

\begin{center}
\small
\begin{tabular}{@{}L{.37\linewidth}r L{.43\linewidth}@{}}
\toprule
Calculation & Cases & Range or comparison\\
\midrule
Game and atomic diagrams & 648 & Binary lassos, two blocks, 1024 columns for one variable per block\\
Decorated versus gap games & 6588 & Trivial group, parity and $S_3$\\
Acceptance from a state & 9216 & Two triple layouts and a direct lasso graph\\
Minimum cover size & 43152 & All 29 three-point preorders, both classes\\
Boolean input minimum & 3451 & All partial bit demands through four points\\
Neutral period comparisons & 23373 & Two markers on finite powers and on periodic streams\\
Periodic modulus example & 84 & $2\le t\le8$, $1\le m\le12$\\
Relocated tree edges & 101250 & Four vertices, three indices and five possible points\\
Successor expansion & 1428 & Prefix states in $S_3$ for $D=2$, $d=6,12$\\
Prime decomposition & 9600 & Products in $D_8\times C_3$ with a translate\\
\bottomrule
\end{tabular}
\end{center}
Both triple layouts, $(q,b,q')$ and $(q,q',b)$, record visits on
arrival. The direct calculation instead looks for a reachable
accepting cycle in the product of the lasso and the automaton.
Here $D_8$ is the dihedral group of order eight. The cover
calculation ranges over all choices of source and up to three
distinct obstacles. It compares the hitting set computation
with the least number of permitted upsets or unions of
agreement classes found by forming all possible unions. For each
assignment the tree calculation compares feasibility for every choice
of comparison and agreement edges. Relocation changes $57$ of the
$162$ indexed trees. The separate window test uses
$D=3$ in $840$ expansions with overlapping witnesses. Stream games
always have an infinite last gap.

The period calculation compares pairs of neutral blocks of
length at most six in a common coordinate, taken from the
trivial group, parity or $S_3$. Two copies of a block realize
every pair of its decorated letters, since the second copy
starts again at the identity. The script compares inclusion
of decorated alphabets with inclusion of the two-marker
types. It checks recombination at $1437$ cuts, including empty slots.
For $2822$ ordered pairs the ordinary alphabets agree but decorated
inclusion fails.
This is the distinction used in Lemma~\ref{lemma:low}.

For the order-only cutoff, the ordinary rank game on $m$ and $m+1$
identical blocks stabilizes by $m=2^r$ at rank $r$. The strategy maintains
the following invariant with $d$ moves left. Corresponding gaps of
block indices have equal size or both have size at least $2^d-1$. Near
a boundary the reply copies the distance to that boundary. Elsewhere it
leaves at least $2^{d-1}-1$ indices on either side. Within matched blocks
the offsets agree. The script also computes small types without this
cutoff by exploring the finite graph of possible markers on a lasso.

The simultaneous exits include nonneutral factors and a neutral
lower class with $e^2\ne e$. The finite monoid tests find $6$
nonunique fibers, so the aperiodic uniqueness check cannot replace
the ordered lift. The template tests check slot restrictions and
$387$ strict ideal decreases. Group calculations compare signed
counts with free cancellation and follow coset collisions and binary
instructions. They give determinants $1$ and $3$, check $54400$
Laurent rows over $64$ characters of a translation group above a
two-element quotient, and give rank $10$ out of $12$ modulo $2$ in
the $S_4$ example. Both undecidability constructions have finite tests.

These finite calculations do not implement unrestricted certificate
enumeration, give sufficient budgets for general inputs or decide
prosolvable closure. The arguments for compact selection, the uniform grade
bounds, termination and the halting reductions are given in the text.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}